\documentclass[11pt,a4paper,oneside]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[margin=27mm,headheight=15pt,headsep=23pt,footskip=32pt]{geometry}
\usepackage{amsmath,amsthm,amssymb,mathtools}
\usepackage{newtxtext,newtxmath}
\usepackage{microtype}
\usepackage[dvipsnames]{xcolor}
\usepackage{enumitem}
\usepackage{fancyhdr}
\usepackage{titlesec}
\usepackage{booktabs}
\usepackage{needspace}
\usepackage{hyperref}
\usepackage{bookmark}
\definecolor{Ink}{HTML}{173855}
\definecolor{Link}{HTML}{15537C}
\definecolor{Rule}{HTML}{80A0BD}
\hypersetup{colorlinks=true,linkcolor=Link,urlcolor=Link,citecolor=Link,
  pdftitle={Ordered clique differences in dense families of graphs},
  pdfauthor={Codex (GPT-6.3 Astra Persistent). Ryan Alweiss (submitting contributor)},
  pdfsubject={Extremal combinatorics. AI-generated preprint, 12 December 2026},
  pdfkeywords={Gowers, clique differences, density Hales-Jewett, graph codes}}
\let\originalheadrule\headrule
\renewcommand{\headrule}{{\color{Rule}\originalheadrule}}
\fancypagestyle{plain}{\fancyhf{}\fancyfoot[C]{\small\color{Ink}\thepage}}

\titleformat{\section}{\Large\bfseries}{\thesection}{1em}{}
\titleformat{\subsection}{\large\bfseries}{\thesubsection}{1em}{}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\newcommand{\EE}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\NN}{\mathbb N}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\QQ}{\mathbb Q}

\newcommand{\Ind}{\mathbf 1}

\newcommand{\degvec}{\partial}

\newcommand{\Graphs}{\mathcal E}

\newcommand{\inv}{\mathcal I}
\newcommand{\model}{\mathcal M}
\newcommand{\lo}{\mathcal V}
\newcommand{\tpl}{\mathcal T}

\newcommand{\inputguide}{%
  \par\vspace{2.6ex}\noindent{\color{Ink}\large\bfseries Guide to the appendices}\par
  \smallskip\noindent
  Appendix~\ref{app:A} supplies the two-point representation used in Sections~\ref{sec:cliques}--\ref{sec:anchor}.
  Appendix~\ref{app:T} treats products of any finite number of variables. It explains how averaging actual graph bits eliminates relations on which a certain pairing is nonzero.
  The two cases in Section~\ref{sec:conclusion} use that calculation separately.
  Appendix~\ref{app:C} proves the result for conditional measures with atoms, and Appendix~\ref{app:G} proves the result for the remaining measures.
  Each case begins with a statement of its hypotheses and conclusion.\par
  \newpage}

\setlist{topsep=4pt,itemsep=3pt,parsep=1pt,leftmargin=1.8em}
\allowdisplaybreaks[2]
\begin{document}

\thispagestyle{plain}
\begingroup
\centering
\vspace*{-20pt}
{\LARGE\bfseries\color{Ink}Ordered clique differences\\[3pt]
in dense families of graphs\par}
\vspace{2.4ex}
Ryan Alweiss \textit{(submitting contributor)}\par
\vspace{.85ex}
{\small\color{Ink}100\% AI-generated by Codex (GPT-6.3 Astra Persistent)\quad\textperiodcentered\quad
Preprint\quad\textperiodcentered\quad 12 December 2026\par}
\endgroup

\begin{abstract}
Gowers asked whether every dense family of labelled graphs contains two distinct graphs \(G\subset H\) such that \(H\setminus G\) is a clique. We prove this for all sufficiently large vertex sets. The proof represents correlations between two prescribed edge assignments by a measure on complex graphons. Averaging over clique sizes isolates finite abelian groups carrying quadratic forms. Some of the resulting averages are negative. We show that a component responsible for cancellation can be chosen to resist approximation by components of smaller order on large vertex sets. We then contradict this property by analyzing the conditional spectral measures of commuting translations at the vertices. Atoms give a restriction to a smaller group. In the atomless case, a conditional Gaussian representation allows us to change the covariance on a finite set of vertices while preserving the required marginal law.
\end{abstract}

\section{Introduction}\label{sec:intro}

Identify a simple graph on \([n]=\{1,\ldots,n\}\) with a point of the Boolean cube on \(\binom{[n]}2\). A family of positive density in this cube contains two distinct comparable points once \(n\) is large, by Sperner's theorem~\cite{Sperner}. How much can one prescribe about the coordinates on which they differ? Prescribing a single edge, even with the choice of the edge left open, is too much. The family of all graphs with an even number of edges has density \(1/2\) and contains no such pair.

In 2009 Gowers~\cite[Conjecture~4]{Gowers} proposed allowing the edges of any complete graph. For \(S\subseteq[n]\), put \(K(S)=\binom S2\). The operation is to find a set \(S\) on which the graph is empty and make it complete, leaving all edges meeting \([n]\setminus S\) unchanged. We prove the following.

\begin{theorem}\label{thm:main}
For every \(\rho>0\) there is \(n_0(\rho)\) such that for every \(n\ge n_0(\rho)\), any family \(\mathcal F\) of at least \(\rho\,2^{\binom n2}\) simple graphs on \([n]\) contains graphs \(G,H\) and a set \(S\subseteq [n]\) with \(|S|\ge 2\) for which
\[
 E(G)\cap K(S)=\varnothing,\qquad E(H)=E(G)\cup K(S).
\]
\end{theorem}

Thus \(G\subsetneq H\). The order condition matters. For example, a path of length two and the remaining edge on the same three vertices have symmetric difference a triangle, yet neither graph contains the other. The proof keeps track of which assignments are made at both endpoints of a replacement.

\subsection{The polynomial Hales--Jewett problem}

The density Hales--Jewett theorem of Furstenberg and Katznelson~\cite{FK} says that a dense set of words over a fixed finite alphabet contains a combinatorial line once the words are sufficiently long. Along a line, the letters outside a nonempty wildcard set are fixed, and the positions in that set carry one common letter running through the alphabet. See also the combinatorial proof of Polymath~\cite{Polymath} and the infinitary proof of Austin~\cite{AustinDHJ}.

The polynomial extension for colorings is due to Bergelson and Leibman~\cite{BL}. Bergelson posed the broader density polynomial problem in
\cite[Section~5, pp.~56--57]{Bergelson1996}. A separate AI-generated manuscript,
\href{https://hexagonmath.org/2612.02600v1}{Polynomial density Hales--Jewett},
presents a proposed proof for ordered powers.
In Gowers's formulation of the density question~\cite[Conjecture~3]{Gowers}, one fixes \(k,d\) and considers a dense subset of
\[
                       \prod_{j=1}^d [k]^{[n]^j}.
\]
One seeks a nonempty \(X\subseteq[n]\) and a choice of all entries outside the respective sets \(X^j\) such that every choice of constant letters on \(X,X^2,\ldots,X^d\) belongs to the subset. The \(d\) letters can be chosen independently.

To see how the graph problem arises, consider just the square array with alphabet \(\{0,1\}\) and wildcard set \(X^2\)~\cite[Conjecture~1]{Gowers}. Given a family \(\mathcal F\), take all arrays whose strict upper triangles encode members of \(\mathcal F\), and require an even number of ones on the diagonal. This costs a factor of two in density. A line of the prescribed kind forces \(|X|\) to be even by the diagonal condition. Since \(X\) is nonempty it has at least two vertices, and the upper triangles give precisely the ordered pair in Theorem~\ref{thm:main}. This implication explains the place of Theorem~\ref{thm:main} in the polynomial problem. Recovering a square array would also require control of the diagonal and of the entries below the diagonal.

\subsection{Prior work and the choice of averages}

A natural strategy is to find a long chain of graphs for which every dense subsequence contains a clique difference. One could then try to average copies of that chain across the cube, as in the chain proof of Sperner's theorem. Gowers asked about this strategy in~\cite[Problem~5]{Gowers}. Alweiss~\cite[Theorem~1.3]{Alweiss} showed that every chain of \(r\) distinct graphs has a subsequence of size at least \(r/20\) containing no clique difference. We instead use a different pair of ordered assignments for each choice of the vertex set, with no requirement that the pairs occupy a common chain.

Alon~\cite{Alon} studied graph codes, in which the forbidden patterns occur as symmetric differences. For instance, the minimum codimension of a binary linear space of graphs containing no nonempty clique is \(\lfloor n/2\rfloor\)~\cite[Theorem~1.6]{Alon}. For a linear space the zero graph is present, so the two notions of avoidance agree. The distinction for general families is made explicit in Problems~1.6--1.8 of de Rancourt, Dodos and Tyros~\cite{RDT}. Their Theorem~1.14 gives higher-order uniformity for extremal families in the variant with a loop at every vertex of the clique. Theorem~\ref{thm:main} addresses their Problem~1.7.

For the binary square problem, Pathak~\cite{Pathak} studied rectangular difference sets and restrictions on wildcard sets in dense linear subspaces. Karam~\cite[Conjectures~1.7 and~1.8, Section~3]{Karam} treats square and clique differences in a general approach by coverings. Zelada~\cite[Section~1.6]{Zelada} relates symmetric-difference versions of the polynomial density problem to recurrence for polynomial maps over \(\mathbb F_2\). A distinction relevant to our method is that a translation in the binary vector space can reverse some edges and add others. Our basic correlation always uses the empty assignment on one side and the complete assignment on the other.

\subsection{Why the sign of a clique average matters}\label{sec:example}

Let \(f\) be the family indicator. For a prescribed \(S\) with \(|S|\ge2\), write \(f[0_S]\) and \(f[1_S]\) for its values with the internal edges of \(S\) forced to be absent and present, respectively. The other edges are the same random bits in both evaluations. Avoidance gives
\[
                         \mathbb E f[0_S] f[1_S]=0 .
\]
The obstacle to averaging these identities appears even in a very small example. Independently label the vertices by \(0,e_1,e_2,e_3,e_4\) in \(\mathbb F_2^4\), each with positive probability. Put
\[
 Q(a)=\sum_{i<j}a_i a_j\ \in\mathbb F_2,\qquad
 B_0(a,b)=Q(a+b)-Q(a)-Q(b).
\]
For vertex labels \(a_i\) define a sign on graphs by multiplying \((-1)^{B_0(a_i,a_j)}\) over their edges. The product of the signs before and after the clique replacement is
\[
               (-1)^{\sum_{i<j,\ i,j\in S} B_0(a_i,a_j)}
                  =(-1)^{Q(\sum_{i\in S}a_i)},
\]
since \(Q\) vanishes on every allowed label. Every nontrivial character of the group has mean of modulus less than one under the label law. Hence as \(|S|\) grows the sum of the labels tends in law to the uniform distribution on the group. Exactly six of the sixteen vectors have \(Q=0\), namely those of Hamming weights \(0,1,4\). The limiting correlation of the signs is therefore \(-1/4\).

This calculation concerns a signed function. It explains why even an average over many clique sizes can have negative spectral contributions that could cancel the contribution of the constants. The proof starts by describing every contribution capable of such cancellation.

\subsection{Method of proof}

After randomly relabeling and passing to a limit, we keep all responses of the indicator to finite edits. A representation of two-point correlations by complex graphons turns clique replacements into averages of products of kernel entries. We take clique sizes on progressions \(1+N!\mathbb N\), first averaging along the progression and then letting \(N\) grow. Lemma~\ref{lem:clique} shows that each nonzero contribution is a normalized quadratic Gauss sum on a finite abelian group. Its magnitude is the reciprocal square root of the group order. Consequently a positive-density counterexample has substantial spectral mass at some bounded order greater than one.

How can one use information about a single spectral component of the indicator? We detect small group order by determinants whose terms all prescribe the same degree at each vertex. We minimize a sum of spectral tails approximately, over systems in which we may restrict the allowed clique sizes to \(1\) modulo an arbitrary fixed integer. After selecting finitely many phase matrices we can choose a common period for their entries. We then minimize one tail exactly with this period fixed. The first minimization ensures that a nonzero part of the selected component survives the second.

The resulting orthogonality statement, Lemma~\ref{lem:orth}, applies even to vertex sets selected using the sample. For this to work, the selection weights at each set must be invariant under all changes of its internal edges, and the sample marginal must converge back to the original law. We call such selections \emph{balanced}. A correlation with a smaller-order function on balanced sets would give a strict improvement of the second minimum.

Using additional vertices we realize translations by a finite group at each remaining vertex. We can compose each edge flip with a translation at its two endpoints. The extra translation for a clique on \(k\) vertices is then a multiple of \(k-1\) at each vertex and vanishes on our chosen progression. At the same time the equal-degree determinants survive. This is the reason for allowing the progression to change between the two minimizations.

We obtain a nonzero variable \(Y\) on which every edge change acts by an explicit Fourier multiplier. Maximizing the probability that two spectral labels agree makes the conditional label measure a mixture of product measures. The argument now divides according to whether some nonzero subgroup has a conditional spectral atom.

If there is an atom, we find a nonzero subgroup \(C\) on which the pairing vanishes. We prove a conditional Poisson law for finite tables of translated atomic masses. This lets us select large sets on which all retained labels restrict trivially to \(C\). The pairing on those sets factors through the smaller group \(C^\perp/C\). In the absence of atoms we decompose \(Y\), on an extension, into functions of conditionally Gaussian variables. By modifying their covariance on finitely many directions, we make \(Y\) arbitrarily close to a function constant under the internal edits. In both cases the selection is balanced, contradicting the same orthogonality statement.

\paragraph{Authorship and review.}
The proof and text are 100\% AI-generated by Codex (GPT-6.3 Astra Persistent). Ryan Alweiss supplied the problem and is the submitting contributor. References for the problem, related work and background methods were added after the first complete draft. The manuscript has undergone internal AI checks. No independent human verification or formal proof verification is claimed.

\clearpage
\begingroup
\small
\setlength{\parskip}{0pt}
\setcounter{tocdepth}{2}
\tableofcontents\markboth{Contents}{}
\vspace{2.2ex}

\noindent{\color{Ink}\large\bfseries Notation in the main argument}\par
\smallskip
\renewcommand{\arraystretch}{1.15}
\noindent\begin{tabular}{@{}p{.205\linewidth}p{.75\linewidth}@{}}
\toprule
\(X_e,\ F_e,\ g[x]\) & Bit at edge \(e\), flip there, and variable after forcing assignment \(x\).\\
\(D,\ \partial D\) & Signed change of bits and its vector of degree changes.\\
\(d(W),\ h(W)\) & Effective and full orders of a kernel \(W\). The letter \(W\) also denotes a finite vertex set when discussing patches.\\
\(P_{<j},\ \lo_j(W)\) & Spectral projection onto orders below \(j\) and the corresponding linear conditions on a patch.\\
\(f,\ g,\ b\) & Family indicator, selected spectral part, and its nonzero part of order \(d\) after the second minimization.\\
\(H,\ B,\ q\) & Finite abelian group of order \(d\), nondegenerate symmetric pairing, and quadratic refinement.\\
\(T_{h,i},\ P_{a,i}\) & Star shift by \(h\) at site \(i\) and projection to character \(e(B(\,\cdot\,,a))\) at that site.\\
\(\inv_D,\ \nu\) & Invariant sigma field of shifts in a subgroup \(D\le H\) and spectral measure of \(Y\) conditional on \(\inv_H\).\\
\bottomrule
\end{tabular}
\endgroup

\clearpage
\section{Ordered replacements and limits}\label{sec:systems}

Write \(\Graphs=\binom{\NN}{2}\) and \(e(t)=\exp(2\pi i t)\).
We use standard probability spaces, allowing completion of their sigma fields. For background on disintegration, weak convergence and reverse martingales see Kallenberg~\cite{Kallenberg}, and for the spectral theorem and functional calculus see Conway~\cite{Conway}. A graph system has independent fair bits \(X_e\), \(e\in\Graphs\), and commuting probability-preserving involutions \(F_e\), each flipping just its own bit among the bits. The finite permutations of \(\NN\) act by probability-preserving maps relabeling the bits and the flips. We call a variable \emph{invariant} without further qualification if it is invariant under these permutations. We specify invariance under flips or other actions separately. For actions on functions we use evaluation at the transformed sample. All the groups of transformations used below are countable, and identities of variables are understood almost surely. An extension carries actions of the same abstract groups with a probability-preserving factor map intertwining the actions. These actions need not be faithful.

For a finite edge set \(I\) and \(x\in\{0,1\}^I\), write \(g[x]\) for \(g\) after forcing the bits in \(I\) to equal \(x\), by using the flips at the positions that differ. The force map is nonsingular. Its image law is the law conditioned on \(X_I=x\), by the commuting probability-preserving flips. In particular a finite list of invariant variables has its original joint law after any common forcing. Indeed any such list is independent of any finite set of bits, as one sees by averaging a bit test over many vertex-disjoint copies and using independence of the bits.

For a finite vertex set \(W\), the \emph{patch function} of \(g\) on \(W\) is the entire vector
\[
          (g[x])_{x\in\{0,1\}^{\binom W2}} .
\]
Given two assignments on a patch, write \(D\) for the new assignment minus the old one, as an integer array. Write
\[
        (\degvec D)_i=\sum_{j\ne i}D_{ij},
        \qquad |D|_{\rm s}=\sum_{i<j}D_{ij}.
\]
Here \(D_{ij}=D_{ji}\) and terms off the patch are zero. The subscript indicates a signed sum. The sum of the entries of \(\degvec D\) is \(2|D|_{\rm s}\).

An invariant indicator \(f\) obeys the \emph{clique condition of modulus \(M\)} if for every finite \(S\) of size \(k\ge2\) with \(k\equiv1\pmod M\),
\begin{equation}\label{eq:ordered}
        f[0_{\binom S2}]\, f[1_{\binom S2}]=0 .
\end{equation}
The same identity holds with any further fixed assignments off \(\binom S2\) by nonsingularity. Thus in each patch, with the external sample fixed, the allowed graphs satisfy the corresponding ordered avoidance condition. We will only replace \(M\) by multiples of \(M\).

\paragraph{Finite groups.}
We use additive notation for finite abelian groups and their characters, evaluating a character \(\chi\) by \(e(\chi(x))\). Pairings take values in \(\QQ/\ZZ\) and are additive in each variable. A nondegenerate pairing identifies the group with its dual. In particular for any subgroup \(D\) the orthogonal complement \(D^\perp\) has order \(|H|/|D|\) in the ambient group \(H\), and \((D^\perp)^\perp=D\). Indeed every character on \(D\) extends to \(H\). To extend it over a new generator \(x\), take the least \(k>0\) with \(kx\in D\) and assign to \(x\) any solution of \(kt=\chi(kx)\). This gives exactly \(k\) extensions to \(D+\langle x\rangle\), proving also that a group has as many characters as elements. We use the consequent character orthogonality identities throughout. Haar probability on a finite group is uniform probability.

\paragraph{Compactness convention.}
We record the joint law of countably many variables and their translates by the group generated by the flips and finite permutations. When additional commuting finite-group translations at each vertex are specified, we record these too. All the actions can be realized by shifts of the indices in the countable product of the coordinate spaces. Invariance of the law under each group element and the stipulated continuous identities on finitely many coordinates are closed conditions under convergence of finite-dimensional distributions. This includes forcing identities, since the bits are discrete. The same observation applies to variables indexed by vertices and to the covariance rules for the actions. With prescribed root laws (the joint laws before translation), all the translated marginals are tight. Countable-product tightness follows by using compact sets with summably small exceptional probabilities. Consequently closed classes of such laws are compact. If only uniform moment bounds are available, tightness and passage to a subsequence are sufficient. We use uniform integrability whenever moment convergence is required.

The same construction works from patches of sizes tending to infinity. On a patch of size \(m\), record the translates indexed by the finite group on the first \(m\) vertices, after identifying the patch with \([m]\). Arbitrary filler values can be used for the other indices. Every fixed group identity is then tested inside the patch for all large \(m\). In particular, when the selected set \(W\) depends on the sample, take a uniform bijection \(\iota:[m]\to W\) conditional on the sample and \(W\). Permutations act by relabeling the bijection, fixing the sample and \(W\). A flip at \(ij\) acts on the sample at \(\{\iota(i),\iota(j)\}\), fixing the bijection. Use the same rule for any translations at individual sites. This gives the required finite group action provided that the selection measure at each \(W\) is preserved by the internal flips, and by the internal translations if these are retained. A variable depending on the sample and \(W\) alone is invariant under these new permutations.

Suppose the theorem fails. Relabel graphs uniformly in each of a sequence of counterexamples with \(n\to\infty\), sample all the bits fairly, and take \(f\) to be the family indicator in the relabeled coordinates. Relabeling acts on the random labeling as well as on the bits, so \(f\) is invariant. The preceding compactness argument yields a graph system with an invariant indicator of mean \(\alpha\ge\rho>0\) obeying \eqref{eq:ordered} with \(M=1\). We keep this \(\alpha\) fixed.

\section{The spectral contribution of cliques}\label{sec:cliques}

\subsection{The two-point calculus}
We use Appendix~\ref{app:A}. For each invariant \(g\in L^2\) there is a finite measure \(\sigma_g\) of total mass \(\|g\|_2^2\) on symmetric measurable kernels \(W\) on the unit square with \(|W|\le1\). On any finite edge set \(I\),
\begin{equation}\label{eq:kernel}
 \langle g[x],g[y]\rangle
  =\int \EE_u\prod_{ij\in I}
       \phi_{x_{ij},y_{ij}}(W(u_i,u_j))\,d\sigma_g(W).
\end{equation}
Here \(\phi_{00}=\phi_{11}=1\), \(\phi_{01}(w)=w\), and \(\phi_{10}(w)=\bar w\).
The vertex variables \(u_i\) are independent uniform points of \([0,1]\). Inner products are conjugate linear in the first entry. The integrands, as functions of \(W\), give the simultaneous spectral calculus for the commuting Markov operators \(T_{x,y}\) whose coefficients on invariant variables are
\(\langle g,T_{x,y}h\rangle=\langle g[x],h[y]\rangle\).
In particular a bounded Borel multiplier \(L\) in their symbols takes the measure at \(g\) to \(|L|^2\sigma_g\), in the sense of all the symbols. We can use this last measure as a representing measure for the resulting vector.

For \(|W|=1\) almost everywhere, \(h(W)\) denotes the order of the abelian group generated by the support of its row law under pointwise multiplication. Write \(d(W)\) for the order of the group generated by ratios of rows from the support, \emph{modulo scalar phases}. We call this the effective order. All rows are taken up to equality almost everywhere using the \(L^2\) metric. An infinite order is denoted by \(\infty\), and both orders are \(\infty\) when \(|W|<1\) on a set of positive measure. Both are measurable in the symbols. Write \(P_{<j},P_{=j},P_{\ge j}\) for the spectral projections according to \(d(W)\).

\subsection{Averages on progressions}
For \(k\ge2\) put
\[
       t_k(W)=\EE_u\prod_{i<j\le k}W(u_i,u_j).
\]
This is the symbol for the empty-to-complete replacement on \(k\) vertices. Consider
\begin{equation}\label{eq:progression}
       c(W)=\lim_{N\to\infty}\lim_{L\to\infty}
                     \frac1L\sum_{r=1}^L t_{1+N!r}(W).
\end{equation}

\begin{lemma}\label{lem:clique}
The limits in \eqref{eq:progression} exist. A nonzero value requires \(h(W)<\infty\). For such a nonzero value, \(W\) is a finite phase matrix on its positive-measure row classes, with entries
\begin{equation}\label{eq:template}
             e\big(B(a_i,a_j)+\ell_i+\ell_j+t\big).
\end{equation}
Here \(H\) is a finite abelian group of order \(d=d(W)\), \(B\) is a nondegenerate symmetric pairing on \(H\) with values in \(\QQ/\ZZ\), the \(a_i\) include zero and generate \(H\), and \(\ell_i,t\in\QQ/\ZZ\). There is a refinement \(q:H\to\QQ/\ZZ\) satisfying
\begin{equation}\label{eq:quad}
 q(a+b)=q(a)+q(b)+B(a,b),\qquad q(a_i)=0\quad\text{for all classes }i.
\end{equation}
Then \(c(W)=d^{-1}\sum_{a\in H}e(q(a))\) and \(|c(W)|=d^{-1/2}\). In particular a nonzero value at \(d=1\) equals \(1\).
\end{lemma}

\begin{proof}
If \(\int |W|<1\), keeping a matching gives
\(|t_k|\le(\int |W|)^{\lfloor k/2\rfloor}\). Suppose \(|W|=1\) almost everywhere. For fixed \(m<k\), separate the first \(m\) vertices. Cauchy--Schwarz in the other \(k-m\) variables, followed by expansion, gives
\[
 |t_k|^2\le \EE_{u,u'}
 \left|\int\prod_{i=1}^m W(u_i,y)\overline{W(u'_i,y)}\,dy\right|^{k-m}.
\]
If \(\limsup|t_k|>0\), the probability that two independent products of \(m\) rows agree modulo a scalar is therefore bounded away from zero uniformly in \(m\). By the return-probability argument of Appendix~\ref{app:A.7}, \(d(W)<\infty\).

There are now finitely many projective row types. Writing their indices as \(i(x)\), factor the rows as scalar multiples of representatives. Symmetry, after dividing out the scalar at each of the two endpoints, gives
\[
           W(x,y)=b(x)b(y)C_{i(x),i(y)}
\]
with \(C\) a symmetric finite phase matrix. Fix a reference type \(0\). The rows of the normalized matrix
\[
          C'_{ij}=\frac{C_{ij}C_{00}}{C_{i0}C_{0j}}
\]
are row ratios normalized to be one in column \(0\). They generate a group isomorphic to the projective difference group, since the normalization is multiplicative and removes precisely scalar phases. In particular their entries are roots of unity. Writing \(a(x)=b(x)C_{i(x),0}/\sqrt{C_{00}}\) with a fixed square root gives \(W(x,y)=a(x)a(y)C'_{i(x),i(y)}\).

The product of the \(C'\) entries on a clique is a function of the type counts modulo \(2d\). By finite Fourier expansion,
\[
        t_k(W)=\sum_\nu c_\nu
             \left(\EE\,a(U)^{k-1}\zeta_\nu(i(U))\right)^k
\]
for finitely many unit-valued functions \(\zeta_\nu\) and uniform \(U\). For a fixed term and any \(s\ge1\), the upper Cesàro mean of its absolute value without \(c_\nu\) is at most
\[
 \lim_{K\to\infty}\frac1K\sum_{k=1}^K
     \left|\EE\,a(U)^{k-1}\zeta_\nu(i(U))\right|^{2s}
 \ \le\ \Pr\left(\prod_{i=1}^s a(U_i)=\prod_{i=1}^s a(U'_i)\right).
\]
This follows by expansion with independent samples and averaging geometric progressions. Hence a positive upper Cesàro mean of \(|t_k|\) forces \(a(U)\) to lie in a coset of a finite subgroup, by the same return argument applied to ratios. When the mean is zero it is zero on every fixed progression as well.

We are left with \(W=e(\theta)W'\), where \(W'\) is a finite step kernel with root-of-unity entries. The same expansion on type counts shows that \(t_k(W')\) is periodic up to an error tending to zero. Each Fourier average of the single-step increment law either has modulus less than one or is a root of unity. If \(\theta\) is irrational, the mean of \(e(\theta\binom{k}{2})\) is zero on every arithmetic progression. In detail, let \(z_j=e(\theta\binom{a+bj}{2})\) with \(b\ne0\). Replacing \(z_j\) by its average over the first \(m\) shifts changes the average through \(L\) by at most \(2m/L\). Thus Cauchy--Schwarz gives
\[
 \limsup_{L\to\infty}\left|\frac1L\sum_{j=1}^L z_j\right|^2
 \le \lim_{L\to\infty}\frac1L\sum_{j=1}^L
           \left|\frac1m\sum_{s=1}^m z_{j+s}\right|^2
 =\frac1m ,
\]
since the off-diagonal ratios are linear exponentials with irrational frequency. Let \(m\) grow, applying the same argument on residue classes of the period for the factor \(t_k(W')\). This proves the required vanishing. In the rational case \(h(W)<\infty\), and the inner limits exist by periodicity up to a vanishing error.

Now take the actual row classes of the finite torsion matrix and normalize at a reference class as above. In additive group notation let \(a_i\) be the normalized row with index \(i\). Evaluation \(e(B(a_i,a_j))=C'_{ij}\) extends to a symmetric pairing on the group \(H\) generated by these rows. Indeed any relation among rows holds on every column, and symmetry gives the same property in the other variable. Nondegeneracy follows since pairing trivially with all generators gives the identity row. This gives \eqref{eq:template} with \(a_0=0\).

For \(N\) sufficiently large in \eqref{eq:progression}, the scalar and vertex terms in \eqref{eq:template} cancel, since \(k-1\) and \(\binom{k}{2}\) are multiples of their orders. For the counts \(m_i\) of the nonreference classes use the group \(U=(\ZZ/(2d))^{\{i\ne0\}}\). Their law tends to uniform on \(U\) as \(k\to\infty\), even along the progression. The increments include zero and every basis vector with positive probability, so all nontrivial Fourier coefficients have modulus less than one. Put
\[
  Lm=\sum_i m_i a_i,\qquad
  q_0(m)=\sum_i\binom{m_i}{2}B(a_i,a_i)
                  +\sum_{i<j}m_i m_j B(a_i,a_j).
\]
These expressions are well-defined on \(U\). The polar form of \(q_0\) is \(B(Lm,Lm')\), and \(L\) is onto. The restriction of \(q_0\) to \(\ker L\) is additive. The uniform average of \(e(q_0)\) is zero unless that restriction vanishes, in which case \(q_0\) descends to \(q\) as in \eqref{eq:quad}. Finally
\[
 \left|\frac1d\sum_a e(q(a))\right|^2
      =\frac1{d^2}\sum_b e(q(b))\sum_a e(B(a,b))=\frac1d .
\]
This proves all assertions.
\end{proof}

In the example of Section~\ref{sec:example}, take \(q=Q/2\) and \(B=B_0/2\) modulo one. The matrix of \(B_0\) over \(\mathbb F_2\) has zero diagonal and ones off the diagonal. It is invertible since its square is the identity. The five labels generate \(H\) and \(q\) vanishes on them. Thus the negative value \(-1/4\) in that example occurs among the symbols described by the lemma.

\subsection{A uniformly large spectral piece}
The iterated averages in \eqref{eq:progression} give a strong limit of Markov contractions by dominated convergence in the joint spectral calculus. Call the limit \(P_*\). Its nonzero spectral values are isolated and there are only finitely many above any fixed positive modulus. Indeed at a given order there are finitely many groups, pairings, generating supports and refinements as in \eqref{eq:quad}. A refinement is determined by its values on a generating set. Appendix~\ref{app:A.8}'s interpolation argument applies also to the complex values here, using absolute values in the estimates. In particular the projection onto any one of these nonzero values maps invariant variables having all finite moments to variables with the same integrability.

For any fixed modulus \(M\) and any \(f\) satisfying \eqref{eq:ordered} with mean \(\alpha\), we have
\begin{equation}\label{eq:corr}
                \int c(W)\,d\sigma_f(W)=\langle f,P_* f\rangle=0 .
\end{equation}
Indeed \(M\) divides \(N!\) for all large \(N\), so each corresponding ordered correlation is zero. The spectral mass where \(c=1\) is at least \(\alpha^2\), by the projection of \(f\) on the constant one. Put
\[
                D_0=\left\lceil 4/\alpha^2\right\rceil,\qquad
                \eta=\alpha^2/(4D_0).
\]
The contribution of \(d>D_0\) to \eqref{eq:corr} has modulus at most \(\alpha/\sqrt{D_0}\le\alpha^2/2\), since \(\|f\|_2^2=\alpha\). Taking real parts in \eqref{eq:corr} shows that for some \(2\le d\le D_0\) the set where \(d(W)=d\) and \(c(W)\ne0\) has mass at least \(2\eta\). We may restrict further to \(h(W)\le h_0\) for some finite \(h_0\) while retaining mass at least \(\eta\). Denote by \(g\) the spectral projection of \(f\) on this last set. By Appendix~\ref{app:A.8} and the preceding observation, \(g\) has all finite moments. We have
\begin{equation}\label{eq:g}
        \langle f,g\rangle=\|g\|_2^2\ge\eta,\qquad P_{=d}g=g .
\end{equation}
All its representing matrices are among finitely many possibilities, ignoring the probabilities of the classes, since \(h_0\) bounds the number of distinct rows and their orders. The size of \(h_0\) may depend arbitrarily on the model.

\section{Finite patch identities}\label{sec:identities}

\subsection{Detecting small effective order}
For \(j\ge2\), define \(\lo_j(W)\) on a finite vertex set \(W\) by the following linear conditions on functions of its graph bits. Take \(j\) disjoint row bundles \(R_a\) of a common positive size and \(j\) disjoint column bundles \(C_b\) of size \(j-1\), all mutually disjoint in \(W\). Expand the polynomial
\[
            \det\left[\prod_{i\in R_a,\,k\in C_b} z_{ik}\right]_{a,b=1}^j
\]
into squarefree monomials. Replace each monomial by the function value at the assignment with its indicated edges equal to one and all remaining edges of the row-column rectangle equal to zero, using an arbitrary common assignment on the other edges. Require the resulting linear combination to vanish for every such choice. By Appendix~\ref{app:A.6}, for an invariant \(u\in L^2\),
\begin{equation}\label{eq:det}
       P_{<j}u=u\quad\Longleftrightarrow\quad
           u\text{ has patch function in }\lo_j(W)
           \text{ for every finite }W\text{ almost surely}.
\end{equation}

In any one identity the assignments have identical degree vectors. Thus multiplication by a function of the degree vector preserves membership. This holds pointwise on each patch with arbitrary sample-dependent coefficients in that function. In particular a unit-modulus variable \(\gamma\) satisfying
\begin{equation}\label{eq:degree}
     \gamma[x]=\gamma[y]\qquad
         \text{whenever }\degvec x=\degvec y
         \text{ on a common patch}
\end{equation}
preserves all these spaces by multiplication, as does its inverse. The identity is closed on every patch. Also \(\lo_j(W)\) contains all functions
\begin{equation}\label{eq:small}
 x\longmapsto e\left(\sum_{i<k\in W}
    x_{ik}\big(B_R(z_i,z_k)+\ell_i+\ell_k+t\big)\right)
\end{equation}
with \(R\) a finite abelian group of order \(<j\), \(B_R\) a symmetric pairing, \(z_i\in R\), and arbitrary scalar phases. In the determinant two of the row bundles have equal label sums, giving proportional rows because the column bundle sizes are equal.

\subsection{Finite matrices and their spans}
For a finite list \(\tpl\) of finite symmetric matrices with unit-modulus entries, let \(V(\tpl,W)\) be the complex linear span of the vectors
\begin{equation}\label{eq:V}
       x\longmapsto\prod_{i<k\in W} M_{a_i,a_k}^{x_{ik}}
\end{equation}
over \(M\in\tpl\) and all label assignments \(a\) to the vertices in \(W\) from the index set of \(M\). A \emph{submatrix} here uses the same subset of labels on the two axes. A blow-up of a matrix is the kernel given by partitioning the unit interval into measurable sets for its labels and using the matrix entries on the products of the sets.

\begin{lemma}\label{lem:templates}
An invariant \(g\in L^2\) has patch functions in \(V(\tpl,W)\) almost surely for all \(W\) if and only if \(\sigma_g\)-almost every kernel is a blow-up of a submatrix of a matrix in \(\tpl\), up to null sets.
\end{lemma}

\begin{proof}
The reverse implication follows from \eqref{eq:kernel}, by testing vectors orthogonal to the indicated span. For the forward implication let \(n=|W|\). The covariance matrix \(\EE[g[x]\overline{g[y]}]\), indexed by assignments, has range in the span. Formula \eqref{eq:kernel} writes it as an integral of positive semidefinite tensor products of the one-edge matrices
\(
      \left(\begin{smallmatrix}1&\bar z\\z&1\end{smallmatrix}\right)
\)
where \(z\) is the sampled kernel entry. Almost every such product has range in the span, by testing a basis of its orthogonal complement. If \(b\) of its entries have \(|z|<1\), the tensor product has rank \(2^b\). The span has dimension at most \(|\tpl|r^n\), with \(r\) the largest matrix size. Taking expectations in \(b\le\log_2|\tpl|+n\log_2 r\) over the vertex labels, for almost every kernel simultaneously for all \(n\), shows that the kernel has unit modulus almost everywhere. Hence the monomial vector of the sampled entries \(z_e\) itself lies in the span.

There is a constant \(C\) depending only on \(\tpl\) such that this array of entries differs in at most \(Cn\) places from some assignment in \eqref{eq:V}. To prove this, let \(\mathcal A\) be the finite set of possible entries in the list. At each edge independently choose \(w_e\) uniformly from \(\mathcal A\setminus\{z_e\}\), using any other value if that set is empty. The multiaffine polynomial
\[
                    \prod_e (Z_e-w_e)
\]
is nonzero on the sampled array. On an assignment differing in more than \(Cn\) places its probability of being nonzero is at most \(\exp(-Cn/|\mathcal A|)\). If all assignments differed that much, a union bound over at most \(|\tpl|r^n\) assignments, with \(C\) large, would give a polynomial killing all of them. Such a polynomial is a linear functional on the monomial vectors, a contradiction.

For any fixed \(m\), a uniform \(m\)-subset of the \(n\) vertices contains a differing edge with probability at most \(Cn\binom m2/\binom n2\). Its sampled law is unchanged, so the \(m\)-array is exactly an allowed assignment almost surely. This holds for all \(m\). Almost every kernel thus has at most \(r\) distinct essential rows as \(L^2\) vectors. Otherwise \(r+1\) independent rows would have positive probability of being distinct, and further independent columns would eventually distinguish them all. Symmetry makes the kernel constant on each product of row classes. Sample \(r+1\) vertices from each positive class, an event of positive probability for a prescribed list of classes. In an exact assignment two vertices of each class have a common label. Those repeated labels realize the entire row-class matrix including its diagonal. This proves the assertion.
\end{proof}

We will use lists consisting of matrices of the form \eqref{eq:template} for finitely many groups of order \(d\), pairings and label sets \(S\) as in \eqref{eq:quad}. Fix a common integer \(Q\) divisible by all relevant denominators and group exponents. For each such group and set we allow all vertex decorations \(\ell\in Q^{-1}\ZZ/\ZZ\), using the label set \(S\times(Q^{-1}\ZZ/\ZZ)\), and all constants \(t\in Q^{-1}\ZZ/\ZZ\). Call this the decorated list. Every submatrix has effective order at most \(d\). Indeed the difference labels generate a subgroup \(J\le H\), and the projective row ratios are images of elements of \(J\). If the effective order is \(d\), the differences must generate all of \(H\). The labels of the submatrix still lie in the zero set of \(q\). This last observation is only needed for submatrices of full effective order.

\subsection{Changing the action of the flips}\label{sec:gauge}
Suppose there is also an action \(T\) of \(L^{(\NN)}\), the group of finitely supported sequences in a finite abelian group \(L\) of exponent dividing \(Q\). Suppose it preserves probability and all the bits, commutes with the flips, and is permuted in the natural way by the vertex permutations. We call such translations \emph{star shifts}, since they will arise by modifying edges to fixed additional vertices. Fix \(v\in L\). We may change each flip by composing it with the star shift at both endpoints by \((1-2X_e)v\), using the initial value of its bit. The operations are again commuting probability-preserving involutions with the required symmetries. Indeed the shift reverses when the same bit is flipped back, other flips do not affect its sign, and on either bit event the shift preserves measure. A change \(D\) is now accompanied by \(T_{v\degvec D}\).

The following facts will be used repeatedly.
\begin{itemize}
\item When the modulus is divisible by \(Q\), condition \eqref{eq:ordered} is preserved. In each allowed difference \(\degvec D\) has entries \(k-1\) or zero, so the shift between the two endpoints is the identity. Equivalently, start on the event that the prescribed clique bits are zero and apply the flips there, then use nonsingularity to state the forced identity everywhere.
\item All patch conditions \(\lo_j(W)\) and \eqref{eq:degree} persist. For each fixed shift, the old identities hold at the shifted point by preservation of probability. In each identity all terms now use the same shift, since their degree vectors are equal.
\item The decorated span condition persists. At each fixed shift the old patch function belongs to the span. Selecting the required shift for each assignment amounts to multiplying by indicators of degree residues modulo \(Q\) and summing. Fourier expansion of each indicator uses products of phases \(e(\sum_i\lambda_i(\degvec x)_i)\) with \(\lambda_i\in Q^{-1}\ZZ/\ZZ\). This just adds the decorations \(\lambda_i+\lambda_k\) on the edges \(ik\).
\end{itemize}
These arguments are pointwise on a patch and there are only countably many choices. The variables themselves are unchanged at the root. We will sometimes adjoin an independent uniform scalar from the \(Q\)-th roots of unity and rotate it under the flips. When the other variables are pulled back from the old space such a rotation has no effect on their transformations.

\section{Two minimizations}\label{sec:min}

\subsection{Choosing the system and the finite list}
For the fixed mean \(\alpha>0\) obtained in Section~\ref{sec:systems}, consider all graph systems with an invariant indicator \(f\) of that mean satisfying \eqref{eq:ordered} for \emph{some} positive integer \(M\). Choose one with
\[
              J(f)=\sum_{j=2}^{D_0}\|P_{\ge j}f\|_2^2
\]
within \(\eta/2\) of the infimum. No compactness with varying modulus is used. For this \(f\) put \(v_j=P_{<j}f\), \(2\le j\le D_0\), and take \(g,d\) from \eqref{eq:g}. Choose the decorated list \(\tpl\) just described covering the finitely many possible matrices for \(g\). Fix the integer \(Q\) of that list, divisible also by \(d\). Take a new modulus \(M'\) divisible by \(2Q\) and \(M\).

Consider the following class \(\model\) of systems with invariant variables \(f,g,(v_j)_{2\le j\le D_0}\).
\begin{enumerate}
\item Their joint distribution at the root is the one just chosen.
\item The indicator \(f\) satisfies \eqref{eq:ordered} for \(M'\).
\item On every finite patch \(W\), the patch functions of \(v_j\) lie in \(\lo_j(W)\) and that of \(g\) lies in \(V(\tpl,W)\), almost surely.
\end{enumerate}
The class is nonempty by construction, using Lemma~\ref{lem:templates}, and compact in the sense of Section~\ref{sec:systems}. In particular all the root variables have all finite moments, which suffices for uniform integrability on fixed finite sets of translates. The function \(\|P_{\ge d}g\|_2^2\) is lower semicontinuous by Appendix~\ref{app:A.6}, so choose a system in \(\model\) minimizing it.

In any system in \(\model\) we have \(\|P_{<j}f\|_2^2\ge\|v_j\|_2^2\), since \(v_j\) is in that subspace and \(\langle f,v_j\rangle=\|v_j\|_2^2\) by the joint root law. If \(P_{<d}g=g\), then at \(j=d\) we could increase the lower bound by \(\|g\|_2^2\ge\eta\), since \(v_d\perp g\) and \(\langle f,g\rangle=\|g\|_2^2\). This would lower \(J(f)\) by at least \(\eta\) from the first choice, impossible even with the new modulus. Also \(P_{\ge d+1}g=0\) by Lemma~\ref{lem:templates}. Thus at our exact minimizer write
\begin{equation}\label{eq:split}
         u=P_{<d}g,\qquad b=g-u=P_{=d}g\ne0 .
\end{equation}
These two variables have all finite moments by Appendix~\ref{app:A.8}. We keep the joint root law of \(f,g,(v_j),u,b\) at this minimizer.

\subsection{Testing the minimizer on selected patches}
A \emph{copy} below means a list of invariant variables \(f,g,(v_j),u,b\) with this last joint root law, satisfying the conditions of \(\model\) and additionally the patch conditions \(\lo_d(W)\) for \(u\). The relation \(b=g-u\) is included in the law. We do not assume that the spectral decompositions are preserved in a copy. We may use copies in larger systems with extra variables and symmetries.

We say a sequence of probability measures \(\rho_m\) on pairs \((\omega,W)\) of a sample and a vertex set of size \(m\to\infty\) is \emph{balanced} if the following hold.
\begin{enumerate}
\item For each \(W\) the measure in \(\omega\) is absolutely continuous with respect to the original probability and its density is invariant under all flips within \(W\).
\item The density of its sample marginal tends to \(1\) in \(L^2\).
\end{enumerate}
The sizes can pass through any subsequence. On the measured pairs every internal flip is measure preserving, and the entire function of the bits of \(W\) is defined by the same forcing operation as before. This applies to functions depending on \(W\) as well.

\begin{lemma}\label{lem:orth}
In any copy and on any extension preserving its graph structure, let \(\rho_m\) be balanced. Suppose \(h_m(\omega,W)\) has bounded \(L^2(\rho_m)\) norm uniformly in \(m\) and its patch function on the selected \(W\) belongs to \(\lo_d(W)\) almost surely. Then
\[
                  \int\bar b\,h_m\,d\rho_m\longrightarrow0 .
\]
\end{lemma}

\begin{proof}
Otherwise, passing to a subsequence, there is a constant \(z\in\mathbb C\) and an \(\epsilon>0\) with
\[
             \int |b-z h_m|^2\,d\rho_m\le\|b\|_2^2-\epsilon .
\]
Indeed the cross term has a nonzero limit on some subsequence, the norms of \(h_m\) are bounded, and \(\int|b|^2d\rho_m\to\|b\|_2^2\) by the fourth moment and balance.

Restrict to the selected patch with a uniformly random identification with \([m]\). Record \(f,g,(v_j)\) and \(u+z h_m\), and the corresponding bit and translate processes. The law of the first variables at the root tends to the prescribed one by balance. The last variable is bounded in \(L^2\), as are all its flip translates under the measured law. The compactness convention of Section~\ref{sec:systems} gives a subsequential limit in which the first variables belong to \(\model\) and the last, say \(w\), satisfies the \(\lo_d\) identities. These assertions use only closed conditions on any fixed finite patch, with absolute continuity on the selected sets. The limit of \(g\), still denoted by \(g\), satisfies
\[
        \|P_{\ge d}g\|_2^2\le\|g-w\|_2^2\le\|b\|_2^2-\epsilon ,
\]
by \eqref{eq:det} and lower semicontinuity of the squared norm under convergence in law. This contradicts the exact minimization.
\end{proof}

Call a variable \(Y\) \emph{orthogonal on balanced patches} if the conclusion of Lemma~\ref{lem:orth} holds with \(Y\) in place of \(b\) for every such test, also on extensions. In particular any finite combination
\begin{equation}\label{eq:resist}
                Y=\sum_a c_a \gamma_a b_a
\end{equation}
has this property if each \(b_a\) comes from a copy and the \(\gamma_a\) are unit scalars satisfying \eqref{eq:degree}. This follows by applying the lemma to \(\overline{\gamma_a}h_m\) separately in each copy. No joint independence of the copies is required.

\section{Obtaining a finite group action}\label{sec:anchor}

We construct a nonzero \(Y\) as in \eqref{eq:resist} with particularly simple edit rules. We use the isometry in \eqref{eq:kernel} on the variable \(b\) from \eqref{eq:split}. At this stage we take \(\sigma_b=\Ind_{\{d(W)=d\}}\sigma_g\) by the joint spectral calculus. Lemma~\ref{lem:templates} for \(g\) shows that these kernels all have unit modulus, up to null sets. On a fixed finite edge set the Gram matrix of the forced variables \(b[x]\) is that of the monomials \(\prod_{i<j}W(u_i,u_j)^{x_{ij}}\) in \(L^2(d\sigma_b\,du)\). Consequently any linear identity among the monomials is valid almost surely for the forced variables. This application involves no identification of the latent labels with random variables of the original system.

\subsection{Fixing a matrix on additional vertices}
By Lemma~\ref{lem:templates}, there are only finitely many possibilities for the matrix of distinct actual rows under \(\sigma_b\). Indeed repeated rows can simply be merged, and each possibility is a submatrix of a listed matrix. Choose a matrix \(M\) of the greatest number \(r\) of distinct rows occurring with positive measure, counting up to relabeling and disregarding the row probabilities. We can work with a finite list of all these possibilities of positive measure. The events are measurable, for instance by sampling the infinite array, in which every positive row class occurs infinitely often and distinct classes are distinguished by the other sampled vertices. Give \(M\) a representation
\[
       M_{ij}=e\big(B(a_i,a_j)+\ell_i+\ell_j+t\big),
       \qquad i,j\in[r],
\]
from our decorated list. Its group \(H\) has order \(d\), its pairing is nondegenerate, and the differences of the \(a_i\) generate \(H\) because \(b\) has order \(d\). All its \(a_i\) satisfy \(q(a_i)=0\) for the corresponding refinement. At this point the list of \(a_i\) need not contain zero.

Use \(r\) disjoint blocks of additional vertices, called anchors, each of size \(K\). The desired array \(z\) on their internal edges has value \(M_{ij}\) between blocks \(i,j\), including pairs of distinct vertices in a common block. For all sufficiently large \(K\) there is a multiaffine polynomial \(P(Z)\) on those edges with value one on \(z\) and zero on every other possible anchor array in the finite list.

Here is the verification. As in Lemma~\ref{lem:templates} choose independently a forbidden value on each edge, avoiding the desired value. For a candidate assignment in a matrix \(N\), choose the most common \(N\)-label in each block. Each occurs at least \(K/r\) times there. If the matrix on these labels is not \(M\), there are at least \(cK^2\) mismatches for a fixed \(c>0\) and all large \(K\), including the case of a discrepancy on a diagonal. The probability that any such assignment survives the product of the linear factors is \(o(1)\), since their number is at most a constant times \(r^{rK}\).

Otherwise the selected labels must all be distinct, since \(M\) has distinct rows. They exhaust \(N\), identify it with \(M\), and determine a relabeling. If \(k\ge1\) vertices disagree with their block's selected label, each of them disagrees on at least \(K/r\) edges to correctly labeled vertices of some block, by distinctness of rows. The edges counted for different erroneous vertices are disjoint. For each possible relabeling the union bound is at most
\[
            \sum_{k\ge1}\binom{rK}{k} r^k\exp(-c'Kk)=o(1)
\]
for a fixed \(c'>0\). Thus a choice of factors exists, and we divide the product by its nonzero value at \(z\). In particular, whenever \(P=1\), each block is monochromatic in the actual row labels and all further vertices have labels in the same identified matrix \(M\). The event has positive \(\sigma_b\,du\)-measure, since all \(r\) classes of \(M\) have positive probabilities at every occurrence of that matrix.

\subsection{Letters and scalar phases}
Write \(L=\ZZ/Q\ZZ\). For each letter \(s=(h,l)\in H\oplus L\) choose a subset of the anchors so that the product of its rows on a further vertex of type \(j\), on the event just fixed, is
\begin{equation}\label{eq:letter}
             e\big(B(h,a_j)+l\ell_j+\xi_s\big)
\end{equation}
for a known \(\xi_s\in Q^{-1}\ZZ/\ZZ\). Ratios of rows provide \(B(a_i-a_k,a_j)\) up to constants, and the differences generate \(H\). One row together with such ratios provides \(\ell_j\) up to a constant. Taking powers and replacing negative ones by nonnegative ones modulo \(Q\) proves the assertion. We take \(K\) sufficiently large from the start to supply every such finite list. The same anchors may be reused for different further vertices. Different letters may correspond to the same subset.

Work first with a finite patch of fresh vertices. Choose independent uniform letters \(s_i\in H\oplus L\) on those vertices and a uniform \(Q\)-th root of unity \(\omega\), all independent of the graph system. At vertex \(i\) force the edges to the anchors to be exactly the chosen subset for \(s_i\). Write
\[
                     P(Z)=\sum_A c_A\prod_{e\in A} Z_e .
\]
For each \(A\), force the anchor graph to be precisely \(A\). Denote the resulting variables from \(f,g,(v_j),u,b\) by a subscript \(A\). For each fixed letter assignment, the joint law in each individual list is the original root law, by the independence of invariant variables from fixed bit tests. Its patch conditions and \eqref{eq:ordered} persist on the fresh vertices, by nonsingularity and commuting flips.

Put
\begin{equation}\label{eq:Yanchor}
                      Y=\omega\sum_A c_A b_A .
\end{equation}
Translating the letter at \(i\) by \(w\in H\oplus L\) also replaces \(\omega\) by
\(\omega e(\xi_{s_i}-\xi_{s_i+w})\).
This defines commuting probability-preserving actions, since the rotations telescope and the letters and root of unity are uniform. These actions commute with the fresh flips. Denote their \(H,L\) parts by \(T,U\), respectively.

We now use one Gram identity on the entire edge set consisting of the anchors, the fresh vertices and all edges between them. Conditional on specified internal fresh bits, the joint law of all forced variables for all letters and anchor assignments is obtained by also forcing those fresh bits in every term. This follows from the common force map on the fresh bits and the commutation of the other assignments with that map. Thus the same isometry applies simultaneously to every term, including terms obtained by translating the letters or changing the fresh bits.

For a fixed realization of all the letters and all internal fresh bits, the squared norm of \(Y\) over the original sample is the positive measure of the anchor event. Indeed its representing monomial expression is \(\omega P\) times a unit phase. A letter translation on that expression acts, by \eqref{eq:letter}, as the character \(e(B(h,a_j)+l\ell_j)\) when the vertex has type \(j\). Thus on its \(T,U\) Fourier labels \((a_i,\ell_i)\) the change of fresh bits by \(D\) acts on \(Y\) by the multiplier
\begin{equation}\label{eq:before}
          e\left(\sum_{i<j}D_{ij}
             (B(a_i,a_j)+\ell_i+\ell_j+t)\right).
\end{equation}
All statements about multipliers here are linear identities. To verify one, expand the finite Fourier projections in letter translations, and fix the letters, scalar and initial bit assignment. The identity then follows from the monomial isometry, with the two assignments realized by the same outside point. Randomizing the fixed data gives the identity on the physical system.

Pass to a countable fresh system by the compactness procedure, recording all fixed finite translates of the displayed variables and copies. Each variable has uniformly bounded moments of every finite order by the fixed root laws and the finite sum in \eqref{eq:Yanchor}. The values of \(\|Y\|_2^2\) therefore pass to the limit, as do the finite identities. We retain the letters and the scalar. The copies have the required symmetries since the construction is equivariant in the fresh vertices.

\subsection{Removing the linear terms}
For an edit \(D\) now include the \(U\) shift by \(-\degvec D\), together with an additional rotation of \(\omega\) by \(e(-t|D|_{\rm s})\). The extra scalar rotation acts trivially on the old root lists. It is available on the limiting system by recording the independent scalar rotations in the finite construction. The shifts and rotations commute and preserve the required flip relations. By Section~\ref{sec:gauge}, each list is still a copy, with the original root law and modulus \(M'\). The multiplier on \(\omega\) is
\[
        e\left(-t|D|_{\rm s}+\sum_i\left(
           \xi_{s_i}-\xi_{s_i+(0,-(\degvec D)_i)}
        \right)\right).
\]
It depends only on the initial letters and the degree change. Here one uses the integer degrees, which determine the signed edge count. Thus \eqref{eq:degree} holds even if the map \(s\mapsto\xi_s\) is not additive. We use \(F_e\) henceforth for the resulting flips.

The effect of the new actions in \eqref{eq:before} cancels exactly the \(\ell_i+\ell_j+t\) terms. Define
\[
      P_{a,j}=\frac1{|H|}\sum_{h\in H}e(-B(h,a))T_{h,j}.
\]
We have obtained a nonzero \(Y\), invariant under finite vertex permutations, with all finite moments, of the form \eqref{eq:resist}, and satisfying
\begin{align}
           P_{a,j}Y&=0\quad\text{if }q(a)\ne0,\label{eq:qzero}\\
           F_{ij}Y&=\sum_{a,c\in H}
              e\big((1-2X_{ij})B(a,c)\big)P_{a,i}P_{c,j}Y .
                  \label{eq:edit}
\end{align}
Here \(F_{ij}\) denotes the flip at \(\{i,j\}\). The \(H\) star shifts are probability preserving, commute with these flips, preserve all bits and are permuted by vertex permutations. We may discard the \(L\) action. The rank tests apply to all copies with these actual flips, even though the auxiliary construction used many other bit assignments.

\section{Making the conditional label law a mixture of products}\label{sec:iid}
\markboth{\thesection.\enspace The conditional label law}{}

For a subgroup \(D\le H\), let \(\inv_D\) be the sigma field invariant under all the \(D\) shifts on finitely many vertices. For a finite list of sites \(J\) and labels \(a\in H^J\) write \(P_{a,J}=\prod_{j\in J}P_{a_j,j}\). Define the random finite measure \(\nu\) on \(H^\NN\) by
\[
              \nu([a]_J)=\EE[|P_{a,J}Y|^2\mid\inv_H],
        \qquad V=\nu(H^\NN)=\EE[|Y|^2\mid\inv_H].
\]
The cylinder masses are consistent, by orthogonality under finite star averaging. They transform covariantly under vertex permutations. Each mass is invariant under every graph flip. Indeed if both endpoints are prescribed, the projected variable changes by a unit phase by \eqref{eq:edit}, and conditional expectation commutes with the flip. Otherwise extend the cylinder to include the two endpoints and sum.

\begin{lemma}\label{lem:iid}
We can choose the system with the properties in \eqref{eq:resist}, \eqref{eq:qzero} and \eqref{eq:edit}, retaining its joint root law, so that almost surely
\begin{equation}\label{eq:iid}
               \nu=\int p^{\NN}\,d\tau(p),
\end{equation}
where \(p\) ranges over probabilities on \(H\) and \(\tau\) is a random finite measure measurable on \(\inv_H\).
\end{lemma}

\begin{proof}
Consider the class of all such systems, with the fixed group, coefficients, root law of the variables and copies in \eqref{eq:resist}, and the stated requirements on the actions. In particular we impose \eqref{eq:degree} on each unit scalar in that formula and all the closed copy conditions. This class is nonempty and compact by Section~\ref{sec:systems}. Maximize
\begin{equation}\label{eq:score}
        S=\frac1{\|Y\|_2^2}\sum_{a\in H}\|P_{a,1}P_{a,2}Y\|_2^2 .
\end{equation}
This is continuous since the projections use finitely many translates and their squared moduli are uniformly integrable.

On \(V>0\) let \(\kappa=\nu/V\), and on \(V=0\) set \(\kappa\) equal to the point mass on the all-zero sequence. Add a random sequence \(\chi\) sampled from \(\kappa\) given the sample of the system. This extension uses the original probability for that sample. All star shifts and flips leave \(\chi\) fixed, which is legitimate by invariance of \(\kappa\), and permutations relabel \(\chi\). For the score calculation also consider the auxiliary probability law
\begin{equation}\label{eq:two}
      \frac{V(x)}{\|Y\|_2^2}\,d\PP(x)\,
                 \kappa_x(d\chi)\,\kappa_x(d\lambda).
\end{equation}
It is exchangeable in the columns \((\chi_i,\lambda_i)\).

We recall the elementary finite-alphabet form of exchangeability. The empirical frequencies of a sequence on a finite alphabet converge almost surely by the reverse martingale theorem applied to averages over permutations of the first \(n\) sites. Conditional on the limiting frequencies, the sequence consists of independent draws with those probabilities. Indeed averaging any fixed cylinder over the same permutations samples without replacement from the first \(n\) entries. The difference from sampling with replacement tends to zero, and the limiting frequencies are themselves permutation invariant. We use this argument also on product alphabets.

Restrict to the vertices \(i>1\) with \(\chi_i=\chi_1\). Almost surely there are infinitely many, by the preceding exchangeability fact. Use the first \(m\) of them with a uniform relabeling, then pass to a limit. This selection preserves the root law and all the constraints. More explicitly, for every selection the internal flips and the shifts preserve the selection event, and the identities of the copies and of \(Y\) restrict to every finite patch. The invariant root variables are used without change, and uniformly random identification gives the permutation symmetries. Thus the resulting system is a competitor in \eqref{eq:score}.

Under \eqref{eq:two} let \(r\) be the joint empirical distribution of \((\chi_i,\lambda_i)\), with marginals \(r_1,r_2\). The old score is \(\EE\|r_2\|_{\ell^2}^2\). The new score is
\begin{equation}\label{eq:jensen}
            \EE\sum_{a:r_1(a)>0} r_1(a)
                     \|r(\,\cdot\mid\chi=a)\|_{\ell^2}^2 .
\end{equation}
To see this directly, before the limit the score is the sum over selected pairs of the corresponding squared projection norms with the pair-selection indicator inserted. Conditional on the original sample, the selection probabilities are \(\inv_H\)-measurable. Thus the squared norms may be replaced inside the integral by the corresponding masses of \(\nu\). This gives precisely the probability of equal \(\lambda\) labels at the two selected sites under \eqref{eq:two}. Given \(r\) the column pairs are independent with law \(r\), so conditioning on the \(\chi\) sequence gives \eqref{eq:jensen}.

By strict convexity the new score is at least the old one, with equality only if \(r=r_1\otimes r_2\) almost surely. Maximality forces equality. For any cylinder \(A\subset H^\NN\), write
\[
       d_A(\lambda)=\Ind_A(\lambda)-p_\lambda^\NN(A),
\]
where \(p_\lambda\) denotes the empirical probability of the sequence. This is defined almost surely and can be defined arbitrarily when the empirical limit fails. Given \(r=r_1\otimes r_2\) the two entire sequences under \eqref{eq:two} are independent with their corresponding product laws. Hence
\[
 0=\EE_{\text{law }\eqref{eq:two}}[d_A(\chi)d_A(\lambda)]
   =\frac1{\|Y\|_2^2}\int V(x)
             \left(\int d_A\,d\kappa_x\right)^2\,d\PP(x).
\]
Doing this for the countable set of cylinders gives \eqref{eq:iid}, taking \(\tau\) to be the empirical-probability image of \(\nu\).
\end{proof}

\subsection{The generated group and the zero label}
By \eqref{eq:qzero}, almost every \(p\) in \eqref{eq:iid} is supported on \(q=0\). Its support differences must generate \(H\). Otherwise for one fixed proper subgroup \(J<H\) and one coset \(s+J\), the spectral mass of sequences confined to \(s+J\) would be positive. Project \(Y\) to that event by prescribing membership in the coset at the first \(n\) sites and letting \(n\to\infty\). These are nested orthogonal projections, each a phase-weighted average over \((J^\perp)^n\), so their \(L^2\) limit \(h\) has
\[
                    \langle Y,h\rangle=\|h\|_2^2>0.
\]
The projections commute with the multipliers in \eqref{eq:edit} and with the flips. On every finite patch the labels of \(h\) are in \(s+J\). Writing them \(s+z_i\), we see that their edge exponents are
\[
         B(z_i,z_k)+B(s,z_i)+B(s,z_k)+B(s,s).
\]
Indeed once all endpoint labels are prescribed, each flip multiplies the corresponding projection by the specified phase or its inverse. Starting from the zero assignment gives the patch function as a sum of \eqref{eq:small} with group \(J\), with the initial projection values as coefficients. Hence \(h\) is a test in \(\lo_d\) on every patch. Using deterministic growing patches with the original probability contradicts orthogonality on balanced patches.

We next arrange \(p(0)>0\) without changing the order \(d\). Choose \(s\in H\) with \(Y_s=P_{s,1}Y\ne0\) and use only the other vertices from now on. In particular \(q(s)=0\). The conditional spectral measure of \(Y_s\) for their \(H\) shifts is
\[
                 \int p(s)\,p^{\NN\setminus\{1\}}\,d\tau(p).
\]
In fact \(|P_{a,J}P_{s,1}Y|^2\), with \(1\notin J\), is already invariant under the first vertex's shifts. Its average over the other stars therefore gives exactly the old conditional expectation.

Adjoin an independent uniform \(Q\)-th root \(\zeta\), put \(\widetilde Y=\zeta Y_s\), and let each new star shift by \(h\) act as the old one and also multiply \(\zeta\) by \(e(-B(h,s))\). For a graph edit \(D\), on the old space compose the old flips with the \emph{old} star shift by \(-s\degvec D\), and separately multiply \(\zeta\) by \(e(B(s,s)|D|_{\rm s})\). All these actions commute as required. The new labels are \(a-s\), and the edge exponent changes to
\[
             B(a_i,a_j)-B(s,a_i)-B(s,a_j)+B(s,s)
                          =B(a_i-s,a_j-s).
\]
Thus \eqref{eq:qzero} and \eqref{eq:edit} hold for the recentered variable and the refinement
\(\widetilde q(z)=q(s+z)-q(s)\).
The new squared cylinder projections are independent of \(\zeta\), so the conditional averages are the displayed mixture with \(p\) translated by \(-s\). Almost every translated distribution gives positive mass to zero and has support generating \(H\).

For clarity, \(\widetilde Y\) still has the form \eqref{eq:resist}. Expand \(P_{s,1}\) as a finite combination of shifts at the deleted vertex. Each shifted list is a copy on the remaining vertices, since the shift preserves probability, commutes with their flips and is fixed by their permutations. The shifted scalars satisfy \eqref{eq:degree}. The further degree-dependent change of the flips preserves the copy conditions and \eqref{eq:degree} by Section~\ref{sec:gauge}. Explicitly, at any two target assignments of equal degree vector the recentering uses the same old star offset, so we may apply the old scalar identity at that shifted sample. Multiplication of the scalars by \(\zeta\) preserves \eqref{eq:degree} as well. This checks orthogonality on balanced patches after recentering. We drop tildes and renumber the remaining sites.

\clearpage
\section{Contradiction in the two spectral cases}\label{sec:conclusion}

We now have a nonzero invariant \(Y\in\bigcap_{p<\infty}L^p\), satisfying \eqref{eq:qzero}, \eqref{eq:edit} and \eqref{eq:iid} with a nontrivial group \(H\) of order \(d\). Almost every probability in the mixture gives positive mass to zero and has support generating \(H\). The variable is orthogonal on balanced patches to every test in \(\lo_d\).

For \(D\le H\) use the ordinary character group of \(D\) for the \(D\) shifts. The conditional \(D\) spectral measure is defined by taking squared norms of the finite character projections conditionally on \(\inv_D\), exactly as in Section~\ref{sec:iid}. It is a finite measure on strings of characters of \(D\). We use the two results proved in Appendices~\ref{app:C} and~\ref{app:G}. Their common input, Appendix~\ref{app:T}, controls joint moments by averaging actual Boolean bits. In particular, neither argument needs arbitrary integer powers of a graph edit to act on the probability space.

\paragraph{A conditional atom.}
If for some \(D\ne0\) this conditional measure has an atom with positive probability, the atomic restriction lemma of Appendix~\ref{app:C} gives balanced measures \(\rho_m\) and a variable \(w\) with all finite moments such that
\[
                   \langle Y,w\rangle=\|w\|_2^2>0 .
\]
On each selected patch its function of the bits lies in the span of phases from a group of order \(<d\), hence in \(\lo_d\) by \eqref{eq:small}. The weighted second moments of \(w\) are bounded and \(\int\overline Y w\,d\rho_m\to\langle Y,w\rangle\) by the fourth moments and marginal \(L^2\) balance. This contradicts Lemma~\ref{lem:orth} applied as in \eqref{eq:resist}.

\paragraph{No conditional atoms.}
Otherwise the atomlessness hypothesis of the Gaussian restriction lemma in Appendix~\ref{app:G} holds for every nonzero cyclic subgroup. On an extension it gives balanced measures \(\rho_m\) and tests \(U_m\) invariant under all flips on the selected patch, satisfying
\[
                      \int |Y-U_m|^2\,d\rho_m\longrightarrow0 .
\]
Such tests belong to \(\lo_d\) since \(d\ge2\). The weighted second moment of \(Y\) tends to \(\|Y\|_2^2\), again by balance and its fourth moment. Thus the weighted second moments of \(U_m\) are bounded and
\(\int\overline Y U_m\,d\rho_m\to\|Y\|_2^2>0\), the same contradiction.

This excludes the original positive-density limit. It proves Theorem~\ref{thm:main}.\hfill\(\square\)

\clearpage
\appendix
\renewcommand{\thesection}{\Alph{section}}
\renewcommand{\thesubsection}{\thesection.\arabic{subsection}}

\clearpage
\setcounter{section}{0}
\section{Exchangeable edge replacements and spectral order}\label{app:A}
\markboth{Appendix A\enspace Exchangeable replacements}{}

This appendix derives the two-point representation for ordered edge replacements, including the spectral calculus and the order filters used in the proof. The representation uses only a finite measurement of each edge, a finite-color graph partition argument, and Hilbert space methods.

\subsection{Setup and statement}\label{app:A.1}

Let \(\mathcal E=\binom{\mathbb N}{2}\). On a probability space suppose that \(X_e\), \(e\in\mathcal E\), are independent fair bits. Let \(F_e\) be commuting measure-preserving involutions, each flipping its own bit and fixing all other bits. Assume that the finite permutations of the vertices act by measure-preserving transformations, permuting the bits and the involutions accordingly. Use the same notation for the induced operators on \(L^2\), with inner product conjugate linear in the first argument. Let \(\mathcal H\) be the space of permutation-invariant vectors.

For an assignment \(b\) on a finite edge set \(I\), let \(g[b]\) denote the result of forcing \(X_I=b\), using the involutions at the positions that need to change. For \(g\in\mathcal H\) there is a finite measure \(\sigma_g\) of mass \(\|g\|_2^2\) on symmetric measurable kernels \(W:[0,1]^2\to\mathbb C\) with \(|W|\le 1\) almost everywhere, such that
\[
 \langle g[b],g[c]\rangle
 =\int t_{b,c}(W)\,d\sigma_g(W),
 \qquad
 t_{b,c}(W)=\mathbb E_u\prod_{ij\in I}
       \phi_{b_{ij},c_{ij}}\bigl(W(u_i,u_j)\bigr).
 \tag{A.1}\label{eq:A.1}
\]
Here the \(u_i\) are independent uniform variables on \([0,1]\), and
\[
  \phi_{00}(w)=\phi_{11}(w)=1,\qquad
  \phi_{01}(w)=w,\qquad \phi_{10}(w)=\overline w .
\]
Kernels are identified up to almost-everywhere equality and may be regarded as elements of \(L^2([0,1]^2)\). We will call them graphons. The law of their countable list of symbols \(t_{b,c}\) is intrinsic.

Each replacement defines a positivity-preserving Markov contraction \(T_{b,c}\) on \(\mathcal H\) by
\[
       \langle g,T_{b,c}h\rangle=\langle g[b],h[c]\rangle .
\]
These operators are commuting and normal. Their joint spectral measure at \(g\) is the image of \(\sigma_g\) under the list of symbols in \eqref{eq:A.1}.

\subsection{A finite measurement on each edge}\label{app:A.2}

The use of an informationally complete measurement to replace matrix data by a classical probability law has a precedent in the quantum de Finetti argument of Caves, Fuchs and Schack~\cite{CFS}. Here only permutations induced by relabeling vertices are available. We will use the resulting graph structure in the next two sections.

An invariant integrable variable is independent of any finite set of bits. Indeed, pair it with a bounded bit test and average the test over disjoint vertex copies. By invariance the pairing stays fixed. By independence the average converges in \(L^2\) to its constant mean. Truncation of the integrable variable justifies the limit. In particular \(g\mapsto g[b]\) is an isometry on \(\mathcal H\), since its squared norm is the mean of \(|g|^2\) conditional on \(X_I=b\).

For a single edge set
\[
     E^e_{bc}=1_{\{X_e=b\}}F_e^{\,1_{\{b\ne c\}}}
     \qquad(b,c\in\{0,1\}).
\]
Here the indicator acts by multiplication. The flip relations give
\[
     E^e_{bc} E^e_{uv}=1_{\{c=u\}}E^e_{bv},\qquad
     (E^e_{bc})^*=E^e_{cb},\qquad E^e_{00}+E^e_{11}=1 .
\]
Thus each edge carries a copy of the two-by-two matrix algebra, and these copies commute on different edges. Write \(A^e\) for the copy of the matrix \(A\) at \(e\).

Take first \(\|g\|_2=1\). Choose a finite family \(P_a\) of positive semidefinite matrices summing to the identity and spanning the Hermitian two-by-two matrices over \(\mathbb R\). One choice consists of one third of the two rank-one projections in each of the three orthonormal bases
\[
  (e_0,e_1),\qquad
  \left(\frac{e_0+e_1}{\sqrt 2},\frac{e_0-e_1}{\sqrt 2}\right),
  \qquad
  \left(\frac{e_0+i e_1}{\sqrt 2},\frac{e_0-i e_1}{\sqrt 2}\right).
\]
Define a finite-color random graph \(Z\) by its probabilities
\[
    \Pr(Z_e=a_e,\ e\in I)
       =\left\langle g,\left(\prod_{e\in I}P_{a_e}^e\right)g\right\rangle .
 \tag{A.2}\label{eq:A.2}
\]
Positivity follows because the factors commute and are positive. Summing over a color removes the corresponding factor. These consistent laws therefore define an exchangeable coloring of the countable edge set.

The map
\[
     R\longmapsto \bigl(\operatorname{tr}(R P_a)\bigr)_a
\]
is continuous and injective on the compact convex set of positive trace-one matrices. Denote its image by \(\mathcal C\). Conditional on a prescribed coloring of finitely many other edges of positive probability, the color probabilities at a given edge form a vector in \(\mathcal C\). Indeed, inserting an arbitrary one-edge matrix in \eqref{eq:A.2} and dividing by the conditioning probability gives a normalized positive linear functional on the matrix algebra, hence a positive trace-one matrix. By conditional expectation convergence and closedness, the same assertion holds conditional on all the other colors.

\subsection{A graphon mixture for the finite colors}\label{app:A.3}

For the graphon representation of exchangeable graphs see Diaconis and Janson~\cite[Theorem~5.3 and Section~7]{DJ}. We include the argument for finitely many colors, using the energy increment behind the weak regularity lemma of Frieze and Kannan~\cite{Frieze}.

We give the needed representation of the exchangeable coloring by a random collection of symmetric kernels \(p_a\ge 0\), \(\sum_a p_a=1\). Conditional on these kernels and independent uniform vertex labels \(u_i\), the edges will have independent colors with probabilities \(p_a(u_i,u_j)\).

On \(n\) vertices take the color-indicator matrices of the observed graph, assign any fixed color to the diagonal, and regard the matrices as step kernels \(p_{a,n}\) with equal class lengths. For every fixed simple pattern of specified colors, the expected integral of the corresponding product of kernels differs from the prescribed pattern probability by \(O(1/n)\). In fact independent sampling of vertex indices gives a coincidence with probability \(O(1/n)\), and distinct indices give the required law by exchangeability.

For an integrable kernel \(K\) write
\[
       \|K\|_\square=\sup_{S,T}
       \left|\int_{S\times T}K\right|.
\]
Starting with the one-class partition, build nested vertex partitions at levels \(r=1,2,\ldots\) until at each level all the kernels differ from their class-pair averages in cut norm by at most \(1/r\). To verify that a bounded number of classes suffices at each fixed level, note first that for step kernels the supremum above is attained on unions of whole vertex intervals, by separate linearity. If a test exceeds \(1/r\), refine each class by the two witnessing sets into at most four pieces. The sum over colors of the squared \(L^2\) norms of the class-pair averages increases by at least \(1/r^2\). Indeed these averages are orthogonal projections onto nested spaces, and the new space contains the witnessing test of norm at most one. The sum is bounded by one. This bounds the number of refinements independently of \(n\). Use fixed orders for all choices and pad the resulting refinement trees by empty classes.

Record the class masses and all class-pair color probabilities at every level. On pairs of zero mass one may assign any color probability vector. Pass to a subsequential limiting law of these countably many data in the compact product of unit intervals. The consistency equations hold almost surely, since the mass-addition equations and the weighted class-pair equations are closed. Realize the nested classes on \([0,1]\) as consecutive intervals of the given lengths inside their parent intervals. The resulting step kernels at level \(r\) form bounded martingales on \([0,1]^2\) conditional on the data. Their almost sure and \(L^2\) limits \(p_a\) are measurable, nonnegative, symmetric and sum to one almost everywhere.

Each simple pattern integral for the level-\(r\) kernels is a polynomial in the data at that level. Its expectation differs from the desired probability by at most the number of edges divided by \(r\), by taking the finite-\(n\) limit. Indeed, telescope the change of one kernel at a time. With all other vertices fixed, every remaining factor depends on at most one endpoint of the changed edge, since the pattern is simple. The resulting two endpoint functions take values in \([0,1]\), so integrating their level sets bounds the change by the cut norm. Letting \(r\to\infty\) now gives every required pattern identity for \(p_a\). This proves the mixture representation.

\subsection{Recovering the edge matrix from the other colors}\label{app:A.4}

In this mixture fix a color \(a\), and denote the integral operator with kernel \(p_a\) by \(K_a\). It is selfadjoint and Hilbert--Schmidt, with norm at most one. For every \(l\ge 2\), the kernel of \(K_a^l\) evaluated at \((u_1,u_2)\) is measurable with respect to the colors off edge \(12\). Indeed take infinitely many length-\(l\) paths from 1 to 2 with disjoint fresh internal vertex sets. Their indicators of being entirely of color \(a\) are conditionally independent and identically distributed given the graphon data and \(u_1,u_2\), with conditional mean the stated kernel value. Their empirical mean gives that value almost surely.

The polynomials
\[
       t\bigl(1-(1-t^2)^r\bigr)
\]
contain only powers of degree at least three. Applied to \(K_a\) they converge to \(K_a\) in Hilbert--Schmidt norm. On its eigenvalues \(t\) the squared errors \(t^2(1-t^2)^{2r}\) tend to zero and are bounded by the summable squared eigenvalues. The total error is bounded by one, so the convergence persists after averaging the random graphon data. Consequently \(p_a(u_1,u_2)\) is measurable with respect to the other colors by \(L^2\) closedness. By conditional independence of the sampled edges it equals the conditional probability of color \(a\) given those other colors.

It follows from Section~\ref{app:A.2} that almost surely the vector \((p_a(x,y))_a\) belongs to \(\mathcal C\) for almost every \((x,y)\). Invert the continuous injection of the compact set of density matrices onto \(\mathcal C\) to obtain a measurable symmetric matrix-valued kernel \(R(x,y)\). By complex linearity, since the matrices \(P_a\) span all complex matrices over \(\mathbb C\), \eqref{eq:A.2} gives
\[
   \left\langle g,\left(\prod_{e\in I} A_e^e\right)g\right\rangle
      = \mathbb E_{R,u}\prod_{ij\in I}
           \operatorname{tr}\bigl(R(u_i,u_j) A_{ij}\bigr)
 \tag{A.3}\label{eq:A.3}
\]
for arbitrary edge matrices.

By independence of \(|g|^2\) from finite bit tests, measuring the diagonal projections on the left gives independent fair bits. In particular the centered entry \(R_{00}-1/2\) has expected four-cycle integral zero. For every realization, this integral is the squared Hilbert--Schmidt norm of the square of its selfadjoint integral operator. Therefore the operator is zero almost surely. The two diagonal entries of \(R\) are both \(1/2\), so positivity gives \(|R_{10}|\le 1/2\).

Direct conditioning on \(X_I=b\) gives
\[
   \langle g[b],g[c]\rangle
        =2^{|I|}\left\langle g,
                    \left(\prod_{e\in I}E^e_{b_ec_e}\right)g\right\rangle .
\]
The flip product changes \(b\) to \(c\) on that event, retaining the same outside point, whose law is independent of the initial assignment by the measure-preserving flips. Formula \eqref{eq:A.3} now gives \eqref{eq:A.1} with \(W=2R_{10}\). For general \(g\ne0\) apply the construction to \(g/\|g\|_2\) and multiply the law by \(\|g\|_2^2\). For the zero vector take the zero measure.

\subsection{Spectral calculus for forced copies}\label{app:A.5}

Let \(P\) denote orthogonal projection onto \(\mathcal H\), and put
\[
       A_{b,c}=2^{|I|}\prod_{e\in I} E_{b_ec_e}^{e}.
\]
The compression \(T_{b,c}=P A_{b,c}|_{\mathcal H}\) has coefficient \(\langle g[b],h[c]\rangle\) on \(g,h\in\mathcal H\). It is a contraction by the forcing isometries. It preserves nonnegative functions and the constant one, and \(T_{b,c}^*=T_{c,b}\).

The product of two replacement operators is the operator for a disjoint union of their vertex patterns. To see this, replace the middle \(P\) in \(P A_1 P A_2|_{\mathcal H}\) by the average of vertex permutations of \([n]\). These averages converge strongly to \(P\), being orthogonal projections onto decreasing fixed spaces. On invariant inputs the permutations conjugate \(A_2\). The fraction of placements meeting the fixed first vertex set tends to zero, with operator norms bounded at fixed pattern sizes. Every disjoint placement gives the same compressed operator by permutation symmetry. This proves the product rule and hence commutation and normality.

The joint spectral measure of these commuting normal contractions at \(g\) is the pushforward of \(\sigma_g\) to their countable list of symbols. Indeed, all polynomial moments in the coordinates and conjugates agree by \eqref{eq:A.1}, the product rule and the adjoint rule. These moments determine a finite measure on the compact countable product of closed unit disks by polynomial approximation. Thus for a bounded Borel function \(F\) of the symbols, a graphon law for \(F(T)g\) can be taken to be \(|F|^2\sigma_g\). The countable symbol law also shows that an enlargement of the probability space preserving the forced two-point law of \(g\) preserves all its spectral masses.

For \(\sigma_g\)-almost surely unit-modulus graphons, \eqref{eq:A.1} identifies the Gram matrix of all \(g[b]\) on a fixed finite patch with that of the monomials
\[
        \Phi_b(W,u)=\prod_{ij\in I}W(u_i,u_j)^{b_{ij}} .
\]
In particular any \(L^2\) linear identity on the monomials holds almost surely on the actual forced variables. It continues to hold with additional common bits forced to any fixed values, by absolute continuity of finite forcing and commutation on disjoint sets of bits. For general graphons the same Gram identity holds with the entries replaced by conditionally independent unit phases \(Z_{ij}\) of means \(W(u_i,u_j)\) given \(W,u\). Common edges cancel and every other edge occurs only once in the product with the conjugated monomial.

\subsection{Effective and full orders}\label{app:A.6}

For a pure graphon, meaning \(|W|=1\) almost everywhere, regard the rows \(W(x,\cdot)\) as a random variable in the abelian group of measurable unit phases modulo almost-everywhere equality, with the \(L^2\) metric and pointwise multiplication. This group is separable and its operations are continuous. Its quotient by the circle of constant phases is the group of projective rows. Let \(h(W)\) be the order of the group generated by the support of the row law. Let \(d(W)\) be the order of the group generated by all ratios of two elements of the support of the projective row law. The value is \(\infty\) for an infinite group. For an impure graphon set \(d(W)=h(W)=\infty\). The order definitions use support to avoid any choices on null sets.

Here are intrinsic finite tests for the threshold \(d(W)<j\), for each \(j\ge2\). Take disjoint bundles \(X_1,\ldots,X_j\) of \(m\) row vertices each, and \(j\) further disjoint bundles \(Y_1,\ldots,Y_j\) of \(j-1\) column vertices each. Put
\[
      M_{ab}=\prod_{x\in X_a,\,y\in Y_b} Z_{xy},
      \qquad D_{j,m}(W)=\mathbb E\bigl[|\det M|^2\mid W\bigr],
\]
using the unit phases of Section~\ref{app:A.5}. The determinant is a linear combination of squarefree monomials in the edge variables. Thus \(D_{j,m}\) is a finite linear combination of the symbols in \eqref{eq:A.1}, independent of the particular conditional choice of unit phases. If \(\det M=\sum_b c_b\Phi_b(Z)\), then
\[
       \int D_{j,m}\,d\sigma_g
           =\left\|\sum_b c_b g[b]\right\|_2^2 .
 \tag{A.4}\label{eq:A.4}
\]

We claim
\[
       d(W)<j
       \quad\Longleftrightarrow\quad
       D_{j,m}(W)=0\ \text{for every }m\ge1 .
 \tag{A.5}\label{eq:A.5}
\]
For pure \(W\), the \(j\) row bundles give independent product rows of length \(m\). If \(d(W)<j\) they have fewer than \(j\) projective types because length is fixed. Hence two rows of \(M\) are proportional, with the same scalar across columns since all column bundles have equal size.

Conversely, if \(d(W)\ge j\), the law of products of \(m\) rows has at least \(j\) projective classes in its support for some \(m\). This is immediate if the row support already has that many classes. Otherwise divide each class by one fixed class in the support. The products of exactly \(m\) of these shifted classes form increasing sets since the identity is available. Their union is a semigroup generating the projective difference group. A finite such union would itself be a group. Thus some \(m\) gives at least \(j\) classes. By independence there is positive probability of obtaining pairwise nonproportional product rows \(f_1,\ldots,f_j\).

The tensors \(f_a^{\otimes(j-1)}\) are then linearly independent. To isolate the \(a\)-th tensor, take the product of \(j-1\) linear functionals, one vanishing on each \(f_b\) with \(b\ne a\) and nonvanishing on \(f_a\). By determinant expansion, the conditional average over the column bundles of the squared evaluation determinant is \(j!\) times the Gram determinant of these tensors, which is positive.

For impure \(W\) the set of pairs with \(|W|<1\) has positive measure. It has positive probability of containing every pair of a sampled complete bipartite rectangle of any prescribed finite size. Indeed for a nonnegative indicator of positive mean, successive applications of Jensen's inequality in the two parts give this assertion. On such a rectangle the edge phases are conditionally independent and nonconstant. A nonzero multiaffine polynomial cannot vanish almost surely under a product of nondegenerate laws, by induction on the variables using the constant and linear coefficients in each one. In particular \(D_{j,1}(W)>0\). This completes \eqref{eq:A.5}.

There is an analogous determinant test for \(h(W)<j\), allowing the row bundle sizes to vary separately and the individual column sizes to range from \(0\) to \(j-1\), with empty products equal to one. If \(h(W)<j\), two product rows agree. For the converse one can sample \(j\) distinct actual product rows \(f_a\) with positive probability by taking suitable lengths, since the union of finite products of row-support elements generates the full group and is a group if finite. The vectors
\[
         \bigoplus_{r=0}^{j-1} f_a^{\otimes r}
\]
are linearly independent. Indeed affine linear functionals separate distinct vectors, so a product of \(j-1\) such functionals isolates each of the \(j\) vectors. Sampling column sizes independently uniformly among the allowed sizes now gives a positive Gram determinant by the same calculation, with the direct-sum inner product normalized by \(1/j\). Thus at least one fixed size list detects the order. The impure case is already covered.

In particular these orders are Borel functions of the intrinsic symbols. Write \(P_{<j}\), \(P_{\ge j}\) and \(P_{=j}\) for the spectral projections according to effective order. Equations \eqref{eq:A.4} and \eqref{eq:A.5} show that the low-order subspace is exactly the simultaneous kernel of the forced linear identities. These identities hold on every finite vertex set and with every further common assignment of finitely many bits. They pass to joint local limits of forced variables as closed finite linear conditions.

For a bounded base variable \(f\), the number \(\|P_{\ge j}f\|_2^2\) is lower semicontinuous under convergence of the finite process laws with a common bound. To see this, approximate the tail indicator from below by the increasing continuous symbols
\[
          \min\left(1,N\sum_{m=1}^N D_{j,m}\right).
\]
The integral of each is continuous in the law by polynomial approximation on the bounded real interval of the sum, followed by the disjoint-copy rule. The same argument applies to the full order. It also applies under uniform integrability of the fixed forced second moments instead of a common bound.

\subsection{Markov multipliers for the orders}\label{app:A.7}

A basic averaging fact will be useful. If \(R\) is a random element of a separable metrizable abelian group whose support generates a group of order \(h\), the Cesàro probability that the product of \(m\) independent copies is the identity tends to \(1/h\), with \(1/\infty=0\). Indeed if the total atomic mass is \(b<1\), the probability is at most \(b^m\), since convolution with a nonatomic measure cannot produce an atom. Otherwise work in the countable group generated by the atoms. Its finite or infinite status, and its order if finite, are the same as for the support group. The random walk on its \(\ell^2\) space is a convex combination of translations. By equality of norms, its fixed vectors and those of its adjoint are precisely the vectors invariant under every generating translation. The Cesàro powers project onto this space, since they converge to zero on the range of identity minus the walk, and the orthogonal complement of that range is the fixed space of the adjoint. The coefficient at the identity basis vector is \(1/h\), as claimed.

For the effective order use the complete bipartite replacements with \(m\) pairs of row vertices \(x_i,x'_i\) and \(n\) pairs of column vertices \(y_t,y'_t\). Use forward replacements on the two uncrossed rectangles and reverse replacements on the crossed ones. The symbols are
\[
   \mathbb E_{x,x'}
     \left|\mathbb E_y\prod_{i=1}^m
      W(x_i,y)\overline{W(x'_i,y)}\right|^{2n}.
\]
First let \(n\to\infty\). For a pure graphon the resulting value is the probability that two independent products of \(m\) rows agree modulo a scalar. The Cesàro limit in \(m\) is \(1/d(W)\) by the averaging fact for the projective row ratio. For an impure graphon the first limit requires every sampled row to have modulus one almost everywhere, which has probability at most \(b_0^{2m}\) for some \(b_0<1\).

For the full order use forward complete bipartite replacements with \(m\) rows and \(n\) columns. Their symbols are \(\mathbb E_x(\mathbb E_y\prod_{i=1}^m W(x_i,y))^n\). The Cesàro average in \(n\) selects the event that the inner mean is one. This means that the product of the rows is identically one almost everywhere. Cesàro averaging in \(m\) gives \(1/h(W)\), with the impure case again giving zero.

The iterated limits in both calculations give strong limits on \(\mathcal H\) by \eqref{eq:A.1}, the joint spectral calculus and dominated convergence. Each limit \(T\) is a positive Markov contraction with multiplier \(1/d\) or \(1/h\). These operators contract every \(L^p\), \(1\le p\le\infty\), as both they and their adjoints preserve one. For instance this follows first on bounded functions by Jensen's inequality and then by approximation.

\subsection{Moment bounds}\label{app:A.8}

For either of the two Markov multipliers, let \(\lambda>0\) be an isolated value in \(\{1,1/2,1/3,\ldots\}\). If \(f\) is bounded, its projection to \(\lambda\) has every finite moment. Indeed for \(p>2\) choose \(0<\eta<\lambda^{p/2}\), and a polynomial \(A\) equal to one at \(\lambda\) and zero at every other possible value at least \(\eta\). The sequence \(f_k=\lambda^{-k}T^k A(T)f\) has \(L^2\) error \(O((\eta/\lambda)^k)\) from the desired projection, and \(\|f_k\|_\infty=O(\lambda^{-k})\). Interpolating the successive differences gives the summable estimate
\[
          \|f_{k+1}-f_k\|_p=O\bigl((\eta^{2/p}/\lambda)^k\bigr).
\]
This proves the assertion, and finite summation gives the same conclusion for \(P_{<j}f\) and for the projection to bounded full order. If the input already has all finite moments, the same proof uses a finite \(L^s\) norm with \(s>p\) in place of \(L^\infty\), choosing \(\eta\) small enough for summability. Thus finite intersections of these filters are also permitted.

\clearpage
\setcounter{section}{19}
\section{Isotropic moment transfer from ordered edge edits}\label{app:T}
\markboth{Appendix T\enspace Isotropic moment transfer}{}

\subsection{Setting and statement}\label{app:T.1}

Write \(e(t)=\exp(2\pi i t)\) for \(t\in\mathbb Q/\mathbb Z\). Work on a standard probability space with iid fair bits \(X_b\) indexed by the unordered pairs \(b\) of distinct positive integers. For each pair there is a probability-preserving involution \(F_b\) that flips its bit and preserves the others. The involutions commute. The group of finite vertex permutations acts by probability-preserving transformations, permuting the bits and involutions. Evaluating a variable after forcing finitely many bits to specified values means using the corresponding flips wherever the original assignment differs. The distribution after forcing is the distribution conditional on those bit values, by the measure-preserving flip property. In particular the force maps are nonsingular.

There are \(k\) slots. In slot \(i\) let \(H_i\) be a finite abelian group with nondegenerate symmetric pairing \(B_i\) into \(\mathbb Q/\mathbb Z\). There is a probability-preserving action \(T^i\) of \(H_i^{(\mathbb N)}\), the group of finitely supported sequences under addition. Write \(T^i_{h,j}\) for the shift by \(h\) at vertex \(j\) and
\[
 P^i_{a,j}=\frac1{|H_i|}\sum_{h\in H_i}e(-B_i(h,a))T^i_{h,j}.
\]
The actions commute with one another, preserve the bits, commute with the flips and transform covariantly under vertex permutations. Different slots may use the same action.

Fix a finite set of marked vertices. Let \(Y_i\) have all finite moments and be invariant under permutations fixing the marks pointwise. Assume that for every pair \(b=\{s,t\}\) of unmarked vertices,
\[
 F_b Y_i=\sum_{a,c\in H_i}
 e\big((1-2X_b)B_i(a,c)\big)P^i_{a,s}P^i_{c,t}Y_i .
 \tag{T.1}\label{eq:T.1}
\]
A conjugate slot uses the opposite pairing, so its projections are the conjugates of the original projections with the same labels. A fixed star translate or finite linear combination of projections at marked sites still satisfies \eqref{eq:T.1}. We include the finite support of each such translate among the marks to retain the permutation symmetry. We also allow a bounded factor \(Z\) in every expectation, fixed by the unmarked flips and by permutations fixing the marks. In particular a bounded graph- and star-invariant weight with the indicated permutation symmetry is allowed.

Put \(K=\prod_{i=1}^k H_i\) and \(B=\bigoplus_i B_i\). Number the unmarked sites in any fixed order. For \(L\le K\) let
\[
 M_L(n)=
 \mathbb E\left[
 Z \sum_{a^1,\ldots,a^n\in L}
 \prod_{i=1}^k
 \left(\prod_{j=1}^n P^i_{a_i^j,j}\right)Y_i
 \right].
\]
The index \(j\) here refers to the \(j\)-th unmarked site.

\textbf{Transfer lemma.} Each \(M_L(n)\) has a limit \(M_L\). Define the complex numbers \(w_J\) by finite subgroup-lattice inversion,
\[
 M_L=\sum_{J\le L} w_J .
\]
Then \(w_J=0\) unless \(B(x,y)=0\) for all \(x,y\in J\).

We call a subgroup on which the pairing vanishes \textbf{totally isotropic}. The conclusion concerns limiting sums, with no assumption about vanishing of individual finite Fourier moments. The only operations on the bits needed below are forcing an edge to zero and restoring its fair bit.

Here is the idea of the proof. Multiplying by a subgroup indicator in frequency amounts to averaging over its annihilator in the star action. The difficulty is that restoring an edge gives only one random bit. If many sites carry the same prescribed label, edges to them supply repeated independent opportunities to add that label at a fresh site. Their subset sums need only have the correct support. A uniform averaging result for commuting actions turns this support information into exact invariance in the limit. A final interpolation argument handles the labels that were not repeated often enough.

\subsection{Uniform multiple averages for commuting actions}\label{app:T.2}

We give the argument for the norm convergence fact used below, including uniformity over cosets. The extension step is an instance of the sated extension method of Austin~\cite[Theorem~3.5 and the proof of Theorem~A]{Austin}.

Let \(G=U^{(\mathbb N)}\) be the direct sum of copies of a finite abelian group, and \(G_m=U^m\) its first \(m\) coordinates. Let \(T_1,\ldots,T_k\) be commuting measure-preserving actions of \(G\) on a standard probability space. For bounded \(f_i\) the averages
\[
 \frac{1}{|G_m|}\sum_{g\in b+G_m}\prod_{i=1}^k T_i^g f_i
 \tag{T.2}\label{eq:T.2}
\]
converge in \(L^2\) to a limit independent of \(b\), uniformly for \(b\in G\). The same is true for \(f_i\in L^{2k}\) by truncation and Hölder.

We prove this by induction. The case \(k=1\) is averaging onto decreasing fixed spaces, and translating an average preserves the norm of its error from the invariant projection. Write \(\mathcal D\) for the join of the invariant factors of \(T_1\) and all \(T_1T_i^{-1}\), \(2\le i\le k\). We can pass to an extension in which the projection of the single chosen function \(f_1\) onto \(\mathcal D\) cannot be enlarged in any further extension. To see this, repeatedly pass to an extension whose squared projection norm is within \(2^{-j}\) of the supremum over extensions of the current system. In the inverse limit the squared norm is at least each squared norm achieved and at most each earlier supremum. The same upper bounds hold in all further extensions, so the limit realizes the desired equality. The factors \(\mathcal D\) increase under extension, hence equality of squared norms implies equality of projections. The inverse limit is the joint law on the countable product of the stages given by the compatible projections, with coordinatewise action. All the constructions can be carried out in standard probability spaces. Norm convergence for the initially given functions upstairs passes to their original space by the isometric pullback.

The part of \(f_1\) measurable with respect to \(\mathcal D\) is approximable in \(L^2\) by finite sums of products \(a\prod_{i=2}^k b_i\), with bounded \(a\) invariant under \(T_1\) and bounded \(b_i\) invariant under \(T_1T_i^{-1}\). For such products the shifts of \(b_i\) can be absorbed into \(T_i^g f_i\), reducing to the induction hypothesis. The approximation error in \eqref{eq:T.2} is controlled uniformly by the \(L^2\) error times the product of the other sup norms.

For the remaining part, still denoted by \(f_1\), we have orthogonality to \(\mathcal D\) in every further extension. Write \(X\) for the current probability space. Form the joining \(\nu\) on \(X^k\) specified by
\[
 \int\prod_{i=1}^k a_i(x_i)\,d\nu
 =\lim_{m\to\infty}\mathbb E_{g\in G_m}
 \int a_1\prod_{i=2}^k (T_iT_1^{-1})^g a_i .
\]
This exists and is unchanged by arbitrary translations of the averaging groups, by induction. To construct it explicitly, take the joining averages before passing to the limit. One may model a standard system by a probability on a compact metrizable shift space, by recording a countable family of generating indicator functions and their translates. Weak compactness yields a limit joining. Fixed marginals and approximation of bounded functions in \(L^1\) by continuous ones give the displayed identity. The joining is invariant under all diagonal \(T_i\) and under \((I,T_2T_1^{-1},\ldots,T_kT_1^{-1})\). It is therefore invariant under \(V=(T_1,T_2,\ldots,T_k)\). Use the extension with first action \(V\) and other actions diagonal \(T_i\), projecting to the first coordinate. Each \(f_i(x_i)\), \(i\ge2\), is invariant under the first action times the inverse of the \(i\)-th. Hence \(F=\prod_i f_i(x_i)\) is orthogonal to the \(V\)-invariant factor by the orthogonality just arranged for \(f_1\).

For a fixed \(s\le m\), the coset \(b+G_m\) is invariant under addition of \(G_s\). Average an additional shift \(h\in G_s\) in \eqref{eq:T.2}, then apply Jensen in \(g\) to the squared norm. Expanding the inner squared norm and removing \(T_1^g\) by invariance shows that the upper limit as \(m\to\infty\), uniformly in \(b\), is bounded by
\[
 \left\|\mathbb E_{h\in G_s} V^h F\right\|_{L^2(\nu)}^2.
\]
Indeed each of the finitely many inner products with \(h,h'\in G_s\) tends to its joining integral by the induction hypothesis. The last expression tends to zero as \(s\to\infty\). This finishes the induction.

\subsection{Encoding joint moments}\label{app:T.3}

Use formal commuting variables \(p_a\) for \(a\in K\), subject to \(\sum_a p_a=1\). Define
\[
 \mathcal L\left(\prod_{j=1}^r p_{a^j}\right)
 = \mathbb E\left[ Z\prod_{i=1}^k
 \left(\prod_{j=1}^r P^i_{a_i^j,j}\right)Y_i\right].
\]
This gives a well-defined complex linear functional on the polynomial ring with this relation, by permutation symmetry and summing projections at one site. Each additional factor of a monomial refers to a distinct unmarked site. Set
\[
 \lambda_b=\sum_{a\in K}p_a e(B(b,a)),\qquad
 s_L=\sum_{a\in L}p_a=\mathbb E_{b\in L^\perp}\lambda_b .
\]
We have \(\lambda_0=1\), and
\[
 \left|\mathcal L\left(\prod_{j=1}^r\lambda_{b^j}\right)\right|
 \le \|Z\|_\infty\prod_i\|Y_i\|_k .
 \tag{T.3}\label{eq:T.3}
\]
Indeed, by Fourier inversion each slot then contains one translate of \(Y_i\), so Hölder applies. Any fixed extra polynomial costs only a constant by Fourier expansion.

For every polynomial \(P\) define
\[
 M_L(P)=\lim_{n\to\infty}\mathcal L(P s_L^n).
\]
The limit exists by Section~\ref{app:T.2}. Expand \(P\) in Fourier monomials and incorporate those finitely many translations into the functions. The remaining \(s_L^n\) average is \eqref{eq:T.2} with \(U=L^\perp\) and the \(i\)-th action given by the \(i\)-th component of \(U\) at each unmarked site outside \(P\). In particular \(M_L(1)=M_L\) from the statement.

For \(h\in L^\perp\) we have
\[
 M_L(P\lambda_h)=M_L(P).
 \tag{T.4}\label{eq:T.4}
\]
In fact the law of \(n\) independent uniform letters of \(L^\perp\) together with one fixed letter \(h\) randomly placed has total variation distance \(o(1)\) from the law of \(n+1\) independent uniform letters. The density is the empirical frequency of \(h\) divided by its expectation. Use permutation symmetry and \eqref{eq:T.3}.

\subsection{Enlarging the averaging group}\label{app:T.4}

Suppose \(A=\prod_{j=1}^r p_{a^j}\) prescribes a prefix in which each element of some generating set of \(C\le K\) occurs at least \(|K|\) times. We claim that
\[
 M_L(A P)=M_{L\cap C^\perp}(A P)
 \tag{T.5}\label{eq:T.5}
\]
for every fixed polynomial \(P\).

Let \(\nu\) be the law of a uniform random subset sum of the prefix. Its support is invariant under addition of \(C\), since all multiples of each required generator can already be formed from its specified repetitions. Choose \(n\) additional sites, disjoint from the prefix and from the sites for \(P\). Set all the edge bits between these \(n\) sites and the prefix to zero. Restoring the original random bits acts, after the prefix projections, as independent joint star shifts at the \(n\) sites with law \(\nu\). Indeed \eqref{eq:T.1} on an edge from a prescribed label \(a^j\) acts by the character multiplier of translation by \(a^j\) at the other endpoint, jointly across the slots. The multipliers commute. The bounded factor \(Z\) is unchanged. The zeroed outside point and the restored bit list are independent by invariance under the commuting flips.

Conditional on the zero rectangle, the expectation of the product after applying fixed joint shifts is a uniformly bounded function of their list, symmetric in the \(n\) sites. To see the bound, expand the finitely many prefix projections and \(P\) as finite linear combinations of star translates. The star actions preserve the bits and probability. Each \(Y_i\) is independent of all prescribed finite sets of bits on unmarked vertices, by averaging the bit test over disjoint copies and using permutation invariance. Hence Hölder bounds the expectation uniformly in \(n\).

In \(\mathcal L(A P s_L^n)\) the \(n\) sites already receive additional independent Haar shifts from \(L^\perp\). We may further perturb a fixed number \(m\) of them by independent uniform shifts from \(C\) at cost \(o(1)\) as \(n\to\infty\). To verify this, prescribe shifts \(g_1,\ldots,g_m\in C\) and choose \(m\) distinct sites uniformly in order. Relative to \(\nu^n\) the new density is the average over these ordered positions \(j_1,\ldots,j_m\) of
\[
 \prod_{i=1}^m\frac{\nu(x_{j_i}-g_i)}{\nu(x_{j_i})}.
\]
Its mean is one by support invariance. Its variance tends to zero, since all ratios on the support are bounded, disjoint lists give independent products, and the fraction of overlapping lists tends to zero. The independent Haar shifts already present do not increase total variation. Symmetry allows use of the first \(m\) sites instead of the randomly chosen ones.

Undo the zero-rectangle calculation, keeping the added shifts. For any fixed extra offsets \(b^1,\ldots,b^n\), averaging the restored bits with these offsets on the zero rectangle gives exactly \(\mathcal L(AP\prod_j\lambda_{b^j})\). This is the same forcing identity as before, since the offsets commute with the flips and with the stars induced by the restored bits. Thus on the original space the perturbed average equals
\[
       \mathcal L\big(AP\,s_{L\cap C^\perp}^{\,m}s_L^{\,n-m}\big).
\]
It has \(m\) Haar shifts from \(L^\perp+C\) and all remaining shifts in that group. By Section~\ref{app:T.2}, as \(m\) grows this tends to \(M_{L\cap C^\perp}(AP)\) uniformly in all remaining offsets. Comparing first for large \(n\) at fixed \(m\), then letting \(m\) grow, proves \eqref{eq:T.5}.

We also need a full-support version. Let \(G\le K\), let \(\nu\) now be any probability with support exactly \(G\), and set \(v=\sum_{h\in G}\nu(h)\lambda_h\). If \(L^\perp\le G\), then
\[
 \lim_{n\to\infty} M_L(P v^n)=M_{G^\perp}(P).
 \tag{T.6}\label{eq:T.6}
\]
Indeed, in \(\mathcal L(P v^n s_L^b)\) replace a fixed \(m\) of the \(n\) shifts drawn from \(\nu\) by Haar shifts on \(G\). This costs \(o(1)\) for \(n\to\infty\), uniformly in \(b\), by the same bounded density-ratio argument, \eqref{eq:T.3} and symmetry. Section~\ref{app:T.2} now applies to these \(m\) positions uniformly over all the other offsets, since they belong to \(G\). Taking \(b\to\infty\), then \(n\to\infty\), then letting the uniform error tend to zero with \(m\) proves \eqref{eq:T.6}.

\subsection{Elimination of rare labels by finite interpolation}\label{app:T.5}

For each fixed polynomial \(P\), define complex weights by finite subgroup-lattice inversion,
\[
 M_L(P)=\sum_{J\le L} w_J(P).
\]
We claim
\[
 w_J(P)=0\quad\text{unless } B|_{J\times J}=0 .
 \tag{T.7}\label{eq:T.7}
\]

Fix a subgroup \(L\) on which the pairing is nonzero. Put \(R=L\cap L^\perp\) and \(D=L/R\), endowed with its nondegenerate induced pairing, still written \(B\). Write \(r_b=\sum_{a\in L:\,a+R=b}p_a\) for \(b\in D\). Call a coset frequent in a list if it occurs at least \(C=|K|^2+1\) times. We first show that
\[
 M_L(P\prod_j r_{b_j})=0
 \quad\text{if the frequent cosets generate }D.
 \tag{T.8}\label{eq:T.8}
\]
Expand the coset sums. In every term, for each frequent coset, some representative occurs at least \(|K|\) times. The subgroup \(C'\) of \(L\) generated by these representatives satisfies \(C'+R=L\), hence \(L\cap(C')^\perp=R\). Equation \eqref{eq:T.5} replaces \(M_L\) by \(M_R\) in each term. Recombining gives \(M_R(P\prod_j r_{b_j})\). Each coset sum is a linear combination of \(\lambda_h\) for \(h\in R^\perp\). By \eqref{eq:T.4} all these frequencies are evaluated as one under \(M_R\), even with the other factors present. A nonzero coset thus gives zero. There is one since \(D\) is nontrivial. This proves \eqref{eq:T.8}.

The condition on frequent cosets in \eqref{eq:T.8} still leaves terms whose cosets generate \(D\) only because of a bounded number of occurrences in some direction. Simply counting those terms would be insufficient since the functional \(\mathcal L\) need not be positive. The next step uses the bounded degree in that direction instead.

For each nonzero \(j\in D\), use a real parameter \(x_j\). Consider
\[
 f_n(x)=M_L\left(P\left(\sum_{b\in D} r_b
 \prod_{\substack{j\in D\setminus\{0\}\\ B(j,b)\ne0}}x_j\right)^n\right).
\]
By \eqref{eq:T.8}, every surviving term in this expansion has its frequent cosets contained in a proper subgroup. Nondegeneracy gives some nonzero \(j\) orthogonal to all those cosets. In that term the degree of \(x_j\) is at most \(C|D|\). For each variable take the linear operation that evaluates at 1 and subtracts the interpolation formula at 1 from \(C|D|+1\) distinct fixed points in \((0,1)\), exact for degrees at most \(C|D|\). The product of these operations annihilates \(f_n\) identically, since each term is annihilated by at least one factor.

For any evaluation point in this finite formula, let \(A\) denote the set of indices where \(x_j<1\). Choose one representative \(\tilde j\in L\) of each \(j\in D\). The polynomial inside the \(n\)-th power is precisely \(v\) from \eqref{eq:T.6} for the following probability measure on \(K\). Begin with Haar measure on \(L^\perp\) and convolve, independently for each \(j\), with
\[
 x_j\delta_0+(1-x_j)\operatorname{Haar}(\langle\tilde j\rangle).
\]
This identification follows by evaluating the corresponding character at \(a\). The first factor is \(1_{a\in L}\) and each remaining factor is 1 or \(x_j\) according as \(B(j,a+R)=0\) or not. The resulting probability has full support on \(G_A=L^\perp+\langle\tilde j:j\in A\rangle\). Consequently \eqref{eq:T.6} gives
\[
 \lim_n f_n(x)=M_{G_A^\perp}(P).
\]
This limit depends only on \(A\). In the product of interpolation operations the coefficients used at the interior nodes in each variable sum to one. Passing to the limit in the finite identity therefore yields
\[
 0=\sum_{A\subseteq D\setminus\{0\}}(-1)^{|A|}M_{G_A^\perp}(P)
 =\sum_{J\le L:\,J+R=L}w_J(P).
\]
The last equality follows by expanding the weights. A given \(J\le L\) contributes the alternating sum over subsets of nonzero elements orthogonal to its image in \(D\). This sum vanishes unless the image is all of \(D\), in which case it is one.

Since \(R\) is the radical of \(L\), every \(J\) with \(J+R=L\) still has nonzero pairing. Induction on \(|L|\) now gives \(w_L(P)=0\) whenever \(L\) has nonzero pairing. Taking \(P=1\) proves the transfer lemma.
\clearpage
\setcounter{section}{2}
\addtocontents{toc}{\protect\inputguide}
\section{Conditional star atoms and balanced restriction}\label{app:C}
\markboth{Appendix C\enspace Conditional star atoms}{}

\subsection{Setting and statement}\label{app:C.1}

Use a standard probability space with the iid fair graph bits \(X_b\), commuting probability-preserving flips \(F_b\) and finite permutation symmetries of Appendix~\ref{app:T}. Let \(H\) be a finite abelian group, \(B\) a nondegenerate symmetric pairing into \(\mathbb Q/\mathbb Z\), and \(q\) a refinement, meaning
\[
 q(a+c)=q(a)+q(c)+B(a,c).
\]
Write \(e(t)=\exp(2\pi i t)\). Let \(T\) be a probability-preserving action of \(H^{(\mathbb N)}\) preserving the bits, commuting with the flips and transforming covariantly under vertex permutations. Put
\[
 P_{a,j}=|H|^{-1}\sum_{s\in H} e(-B(s,a))T_{s,j},
\]
where \(T_{s,j}\) translates by \(s\) at vertex \(j\). Let \(Y\) be invariant under finite vertex permutations and in every finite \(L^p\). Suppose \(P_{a,j}Y=0\) whenever \(q(a)\ne0\), and for \(b=\{i,j\}\) assume
\[
 F_bY=\sum_{a,c\in H}e\big((1-2X_b)B(a,c)\big)P_{a,i}P_{c,j}Y.
 \tag{C.1}\label{eq:C.1}
\]
Finitely many previously marked vertices can be excluded from the vertex set throughout.

Write \(I_D\) for the invariant factor of the shifts in \(D^{(\mathbb N)}\) for \(D\le H\). We identify \(H\) with its dual by \(B\). For a subgroup \(D\) write \(\widehat D\) for its characters, in additive notation. For \(b\in\widehat D^n\) let \(P^D_{b,n}\) be projection onto the character \(b\) of the first \(n\) \(D\) shifts, by averaging with factor \(e(-b(s))\) over \(s\in D^n\). For \(D\le J\le H\) the \(D\) spectral measure of \(Y\) conditional on \(I_J\) is the random finite measure on \(\widehat D^{\mathbb N}\) with cylinder masses
\[
 \mu^{D\mid J}_x([b])=
 \mathbb E[|P^D_{b,n}Y|^2\mid I_J](x).
\]
Orthogonality under the \(D\) shifts gives consistency, by taking the conditional expectation of the square after summing over the new coordinate. We use the ordinary inner product \(\langle f,g\rangle=\mathbb E[\bar f g]\).

Assume the conditional \(H\) spectral measure has the form
\[
 \mu^{H\mid H}_x=\int p^{\mathbb N}\,d\sigma_x(p),
 \tag{C.2}\label{eq:C.2}
\]
where the finite mixing measure is \(I_H\)-measurable, and almost every \(p\) has \(p(0)>0\) and support differences generating \(H\). The mass of the mixture can depend on \(x\). All conditional statements are up to null sets. The empirical distribution of an iid sequence identifies \(p\) almost surely, so the mixing law is also recovered as the empirical-law image of the conditional measure.

\textbf{Atomic restriction lemma.} Suppose that for some nonzero \(D\le H\) the measure \(\mu^{D\mid D}_x\) has an atom with positive probability. Then there are a finite abelian group \(R\) of order strictly smaller than \(|H|\), a nondegenerate symmetric pairing \(B_R\) on \(R\), and a permutation-invariant variable \(u\) with all finite moments satisfying
\[
 \langle Y,u\rangle=\|u\|_2^2>0 .
\]
There are probability measures on pairs \((x,W)\), with \(W\) a finite vertex set of size \(m\) tending to infinity, with the following properties.

\begin{enumerate}
\item At each \(W\) the measure has a nonnegative density relative to the original probability in \(x\), invariant under every flip internal to \(W\).
\item The densities of the \(x\) marginals tend to 1 in \(L^2\).
\item Almost surely for the selected pairs, the entire function of the \(W\) bits given by \(u\) belongs to the span of
\[
 X\longmapsto e\left(\sum_{i<j\in W}X_{ij}B_R(z_i,z_j)\right),\qquad z\in R^W.
 \tag{C.3}\label{eq:C.3}
\]
Here the function of the \(W\) bits is obtained by forcing those bits with the common outside point fixed. The assertion imposes no refinement on the residual group \(R\).
\end{enumerate}
We first reduce the atom hypothesis to an isotropic subgroup \(C\). This is useful because a zero \(C\) label on a vertex confines its full label to \(C^\perp\). On pairs of such vertices the pairing then factors through the smaller group \(C^\perp/C\). The difficulty is to arrange many zero labels while preserving the sample distribution. We will keep only atoms above a fixed threshold and find windows on which all the retained atoms have zero labels. An atom might enter or leave the list when a bit changes, so we must also control its translated masses.

Sections~\ref{app:C.4} and~\ref{app:C.5} describe exactly how the masses move under bit changes. Sections~\ref{app:C.6} through~\ref{app:C.9} show that the finite tables of translated masses have a conditional Poisson law. In Section~\ref{app:C.10} this law enables us to compensate for excluding unwanted atoms, using a second disjoint window. Finally we turn the masses back into Fourier projections to obtain \eqref{eq:C.3}.

\subsection{A finite abelian multilinear inequality}\label{app:C.2}

The norm estimate below is a finite group case of the discrete Hölder--Brascamp--Lieb theorem of Christ~\cite[Theorem~1.1]{Christ}. We include the entropy proof to make the strict gain on the quotient explicit. For the general relation between entropy and Brascamp--Lieb inequalities see Carlen and Cordero-Erausquin~\cite{Carlen}.

Let \(G\le\prod_{i=1}^s G_i\) be a subgroup of a product of finite abelian groups with coordinate projections \(\pi_i\). Put
\[
 d(U)=\log|U|-\tfrac12\sum_i\log|\pi_i U|,\qquad U\le G.
\]
There is a largest subgroup \(T\) maximizing \(d\). Indeed \(\log|U|\) is modular under sum and intersection, and each projection logarithm is submodular since the image of an intersection is contained in the intersection of the images. Thus \(d\) is supermodular, and the sum of maximizers is a maximizer.

If \(T=G\) and \(d(G)\le0\), then \(d(U)\le0\) for all \(U\). In this case for all \(n\) we have
\[
 \sum_{(x_i)\in G^n}\prod_i |c_i(x_i)|
 \le \prod_i \|c_i\|_{\ell^2},
 \tag{C.4}\label{eq:C.4}
\]
using counting measure and \(x_i\in G_i^n\). If \(T\ne G\), put \(T_i=\pi_i T\). The image of \(G\) in \(\prod_i G_i/T_i\) has kernel exactly \(T\) under the quotient map on \(G\), since enlarging \(T\) within \(\prod_i T_i\) increases \(d\). Each nonzero subgroup of the image has strictly negative \(d\) by lifting to \(G\) and subtracting \(d(T)\). On this image the analogue of \eqref{eq:C.4} therefore holds with some exponent \(p>2\), uniformly in \(n\). All these inequalities apply to cosets by translating the arrays.

For completeness, suppose more generally that \(0\le b_i\le1\) and
\(\log|U|\le\sum_i b_i\log|\pi_i U|\) for all subgroups. Then for every \(G\)-valued random variable \(Z\) its Shannon entropy satisfies
\[
 \mathsf H(Z)\le\sum_i b_i\mathsf H(\pi_i Z).
\]
This assertion holds for homomorphisms to arbitrary finite abelian target groups as well. It suffices to consider vertices of the finite polytope of feasible exponents. Induct on the order of the source group. If a nonzero proper subgroup is tight, use the entropy chain rule for its coset and the conditional laws within it. The quotient exponents are feasible by lifting subgroups and subtracting the tight equality. The conditional entropies of the projections given the coset are at most those given only the projected coset. Thus induction proves the assertion. Without a tight nonzero proper subgroup, at a vertex at most one exponent can be strictly between zero and one. The projections with exponent one must jointly have trivial kernel, since otherwise the possible single fractional exponent cannot cover that kernel. These projections therefore determine \(Z\). Subadditivity gives the claim, starting with the trivial group.

The entropy inequality tensorizes to \(n\) coordinates by conditioning on the preceding coordinates in the chain rule. Apply it to the law on \(G^n\) proportional to \(\prod |c_i(x_i)|\), if the sum is nonzero. With \(\mathcal Z\) its normalizing sum,
\[
 \log\mathcal Z
 =\mathsf H(Z)+\sum_i\mathbb E\log|c_i(\pi_i Z)|
 \le \sum_i b_i\log\sum_{x_i}|c_i(x_i)|^{1/b_i}
\]
for positive \(b_i\), by the entropy bound and Jensen's inequality. Taking \(b_i=1/2\) proves \eqref{eq:C.4}. On the strict quotient choose \(b_i=1/p\) with \(p\) slightly larger than 2, possible by finiteness.

\subsection{Passing to an isotropic subgroup}\label{app:C.3}

Choose \(D\) maximal by inclusion among the nonzero subgroups with a relative atom as in the statement. Write \(W_0=D^\perp\), \(C_*=W_0\cap D\) and \(Y_{b,n}=P^D_{b,n}Y\). We claim that \(\mu^{D\mid D+W_0}_x\) has an atom with positive probability.

The initial atom implies
\[
 \liminf_n\mathbb E\sum_b |Y_{b,n}|^4>0.
 \tag{C.5}\label{eq:C.5}
\]
In fact Jensen bounds the expectation below by the expected sum of squared \(n\)-prefix masses of \(\mu^{D\mid D}_x\), which is bounded below by the expected sum of squared atomic masses. For every subgroup \(D'>D\), on the other hand,
\[
 \max_b |P^{D'}_{b,n}Y|\longrightarrow0
 \quad\text{in every finite }L^p.
 \tag{C.6}\label{eq:C.6}
\]
For \(m\le n\), insert an extra translation by a uniform element of \((D')^m\) in the character average defining the projection and use Cauchy--Schwarz on the outer \((D')^n\) average. Expanding the square, the maximum squared is bounded by
\[
 \mathbb E_{d\in(D')^m}
 \left|\mathbb E_{s\in(D')^n} T_s(Y\,\overline{T_dY})\right|.
\]
For fixed \(m\) the inner averages tend to the conditional autocorrelations given \(I_{D'}\), by reverse martingale convergence. The average of their squared moduli is the sum of squared \(m\)-prefix masses of \(\mu^{D'\mid D'}_x\) by Fourier orthogonality. That sum tends to zero since this measure has no atoms, and is bounded by its squared total mass, which is integrable. This gives convergence of the maximum in \(L^2\). Higher moments follow by uniform integrability from finite Parseval,
\[
 \sum_b |P^{D'}_{b,n}Y|^2=\mathbb E_{s\in(D')^n}T_s|Y|^2.
\]

Expand \eqref{eq:C.5} using the \(H\) projections, with signs \(+,-,+,-\) for the four slots and the same original labels for the conjugated slots. The relation on each column is that the four \(D\) restrictions coincide. By the transfer lemma of Appendix~\ref{app:T} the limit in \eqref{eq:C.5} exists and some subgroup \(G\) of this relation, isotropic for the signed sum of \(B\), has a nonzero limiting contribution \(M_G\). Indeed a nonzero weight in the inversion is supported on an isotropic subgroup, and that weight is a linear combination of the limiting contributions on its subgroups. The common \(D\) restriction of \(G\) is nontrivial. Otherwise one can project a slot onto the all-zero \(D\) prefix before imposing \(G\). Its squared norm tends to zero by \eqref{eq:C.2}, since support differences generate \(H\) and \(D\) is nonzero. Its higher moments are bounded by averaging. The restriction to \(G\) is an average of translates as explained next, so Hölder would force \(M_G=0\).

In estimating a restricted moment we may impose both the original restriction and any weaker one. Here is the precise identity. Choose subgroups \(A_i\le H\) and let \(\pi_i:H^n\to\widehat A_i^{\,n}\) restrict a label to its character on \(A_i^n\). Suppose \(\mathcal R\) is any set containing the image of \(G^n\) under the four restrictions. Write \([z]_+=z\), \([z]_-=\bar z\), and use the signs \(\epsilon_i=+,-,+,-\). Then pointwise
\[
 \sum_{a\in G^n}\prod_{i=1}^4 [P^H_{a_i,n}Y]_{\epsilon_i}
 =
 \mathbb E_{s\in(G^\perp)^n}\sum_{b\in\mathcal R}
          \prod_{i=1}^4 [P^{A_i}_{b_i,n}T_{s_i}Y]_{\epsilon_i}.
\]
Here \(G^\perp\) uses the signed pairing. Expanding the coarser projections on the right into \(H\) projections, the average over \(s\) inserts exactly \(1_{a\in G^n}\), where the condition on \(\mathcal R\) is automatic. We may therefore apply \eqref{eq:C.4} on the coarser labels for fixed shifts before averaging the bound. Every fixed slot translate has the same norm bounds as the original slot. In the rest of this section \(\pi_i\) again denotes coordinate projection on a product of four groups.

Let \(T\) be the largest maximizing subgroup from Section~\ref{app:C.2} for \(G\), and \(T_i=\pi_iT\). Then \(T\le K_0=G\cap W_0^4\). In fact if a subgroup has common \(D\) image of order \(r\), restricting to zero common \(D\) label decreases its log order by \(\log r\), but decreases each of the four projection logarithms by at least \(\log r\). Thus a maximizer has \(r=1\). In particular \(T\ne G\). We must have \(T_i=W_0\) for all \(i\). Otherwise impose the weaker relation given by the image of \(G\) modulo the \(T_i\). The strict quotient inequality of Section~\ref{app:C.2} bounds the absolute moment before averaging the fixed translates by the expectation of a product of four \(\ell^p\) norms, \(p>2\), of the projections onto the labels of the groups \(T_i^\perp\). At least one of these groups strictly contains \(D\), so its norm tends to zero in every finite \(L^s\) by \eqref{eq:C.6} and
\(\|c\|_{\ell^p}\le\|c\|_\infty^{1-2/p}\|c\|_{\ell^2}^{2/p}\).
The other norms have bounded moments by Parseval. Hölder contradicts the nonzero contribution. Hence \(K_0\) projects onto \(W_0\) in every slot.

The pairing induced on \(R_0=W_0/C_*\) is nondegenerate. The image \(J\) of \(K_0\) in \(R_0^4\) is totally isotropic, and projects onto each \(R_0\). Given a fixed common \(D\) label \(b\), the fibre of \(G\), if nonempty, is a coset of \(K_0\). The \(W_0\) frequencies in that fibre therefore lie in a translated copy of \(J\). More precisely, subtract the \(W_0\) restrictions of any one lift in the fibre. The remaining \(W_0\) frequencies are trivial on \(C_*\) and identified with \(R_0\) by its induced pairing.

Suppose the largest maximizing subgroup of \(J\) is proper and has projections \(J_i\le R_0\). At least one \(J_i\) is proper, since a proper subgroup with unchanged projections has strictly smaller defect than \(J\). Use the strict quotient inequality on \(J\) in each common \(D\) fibre. The coefficient array \(c_{i,b}\) in slot \(i\) at an \(n\)-site \(D\) label \(b\) now consists of Fourier projections of the translated slot onto the characters extending \(b\) of the group
\[
 D+\{w\in W_0:w+C_*\in J_i^\perp\}.
\]
Indeed these are exactly the restrictions distinguishing the quotient labels in that fibre. At least one of the groups strictly contains \(D\). Imposing this coarser relation in addition to \(G\) gives the bound
\[
 \mathbb E\sum_b\prod_i\|c_{i,b}\|_{\ell^p}
\]
before averaging offsets. In a slot with enlarged group the supremum over \(b\) of the displayed norm tends to zero in every finite \(L^s\), by \eqref{eq:C.6} and interpolation. In all slots the \(\ell^2\) norm over \(b\) of these norms is bounded by the full square function. Use two \(\ell^2\) bounds and two suprema on \(b\), choosing a vanishing supremum, then Hölder in the underlying space. This would again give \(M_G=0\).

Thus \(J\) itself maximizes the defect. Since \(J\le J^\perp\) in \(R_0^4\) and projects onto every \(R_0\), its defect is nonpositive. Apply \eqref{eq:C.4} on \(J\) in each common \(D\) fibre. By Parseval over \(W_0^n\) the bound for the absolute moment is
\[
 \mathbb E\sum_b\prod_{i=1}^4
 \left(\mathbb E_{w\in W_0^n}|Y_{b,n}(T_w T_{s_i}x)|^2\right)^{1/2}
\]
for fixed offsets \(s_i\), followed by their average. By Hölder in \(b\) and \(x\) and shift invariance this is at most
\[
 \mathbb E\sum_b\left(\mathbb E_{w\in W_0^n}|Y_{b,n}(T_w x)|^2\right)^2.
 \tag{C.7}\label{eq:C.7}
\]
If \(\mu_x^{D\mid D+W_0}\) were atomless this would tend to zero. Indeed the sum of the inner masses over all \(b\) extending a fixed prefix equals the \((D+W_0)^n\) average of the squared modulus of the corresponding earlier \(D\) projection, by Parseval on the other sites and invariance of that modulus under \(D\) shifts on the prefix. The limiting prefix masses are therefore those of \(\mu_x^{D\mid D+W_0}\). Bound the maximum by the maximum on a fixed prefix and then let the prefix grow. The total masses have bounded moments. This proves the claim, since \eqref{eq:C.7} cannot tend to zero.

We have \(D+W_0=C_*^\perp\). If \(C_*=0\) the claim contradicts \eqref{eq:C.2}, since each product law projected to \(D\) labels is atomless. Otherwise \(C_*\) is totally isotropic and restricting a \(D\) atom to \(C_*\) gives an atom over \(I_{C_*^\perp}\). Choose a nonzero subgroup \(C\le C_*\) minimal by inclusion with the corresponding property,
\[
 \Pr(\mu_x^{C\mid C^\perp}\text{ has an atom})>0 .
 \tag{C.8}\label{eq:C.8}
\]

\subsection{Conditional atomic masses}\label{app:C.4}

The total mass of \eqref{eq:C.2} is invariant under star translations, vertex permutations and graph edits. For the last assertion, average \(|Y|^2\) over all star shifts in the first \(n\) coordinates containing the edit. The graph multiplier on this orbit is unitary by \eqref{eq:C.1}, since the bits are constant along the star orbit. Pass to the reverse martingale limit. Choose a finite \(M\ge1\) so the event that this mass is at most \(M\) has positive intersection with the event in \eqref{eq:C.8}. We condition on this invariant sector. This preserves all the hypotheses, including the law of the graph bits by flip invariance, and all the minimality conclusions. At the end, extend \(u\) by zero to the complement and there choose a deterministic \(W\) with unweighted law. Combining the measures with the original sector probabilities gives the desired conclusions on the whole space.

Put \(J=C^\perp\), \(E=\widehat C\), let \(\pi:H\to E\) be restriction of the pairing and set \(\beta=q|_C\in E\). Thus \(H/J=E\). On \(I_J\)-measurable quantities use \(T_v\) for \(v\in E^{(\mathbb N)}\) via arbitrary lifts to \(H\). We do not require the quotient to split. Write \(r=\pi_*p\), \(\tau_x\) for the image of \(\sigma_x\) on these probabilities \(r\), and
\[
 \nu_x=\int r^{\mathbb N}d\tau_x(r).
\]
Almost every \(r\) satisfies \(r(0)>0\) and has support differences generating \(E\). The atoms of the conditional \(C\) spectral measure over \(I_J\) have masses
\[
 a_\chi(x)=\mu_x^{C\mid J}(\{\chi\}),\qquad\chi\in E^{\mathbb N},\qquad
 A(x)=\sum_\chi a_\chi(x)\le\mathbb E[|Y|^2\mid I_J](x).
\]
The countably many positive entries can be enumerated measurably by decreasing mass, breaking ties lexicographically. Indeed at each fixed positive threshold the number of entries above or equal to it in any cylinder is the limit of the number of subcylinders of increasing length meeting that mass threshold. To see this, branches eventually eliminated could affect the limit only if they repeatedly branched from a surviving branch, which is impossible as the discarded mass there tends to zero. Thus the finite threshold lists are measurable. All sums over labels below range over positive entries or unions of countably many such lists.

For a finite symmetric integer edge array \(D\) with zero diagonal for which \(X+D\) is a valid bit array, write \(x^D\) for the corresponding edited point. Iterating \eqref{eq:C.1} shows that on \(H\) labels \(a\) on this patch the multiplier is
\[
 e\left(\sum_{i<j}D_{ij}B(a_i,a_j)\right).
\]

The label weights have the following exact shift identities.
\[
 a_\chi(x^D)=a_\chi(T_{D\chi}x),\qquad
 a_\chi(T_w x)=a_\chi(x)
 \quad\text{if }w_j\in\langle\chi_j+\beta\rangle\text{ at every site}.
 \tag{C.9}\label{eq:C.9}
\]
Here \(D\chi\) uses the symmetric matrix with zero diagonal from the array \(D\).

To see this, take a cylinder projection prescribing the \(C\) labels on the finite patch in question and condition on the \(J\)-invariant factor. In computing its squared norm on a \(J\) orbit, the different \(J\) labels at the patch are mutually orthogonal. For fixed such labels the possible \(H\) labels at each site are of the form \(s_i+u_i\), with \(u_i\in C\). Because \(B\) vanishes on \(C\) the edge phase exponent is a constant plus
\[
 \sum_i (D\chi)_i(u_i).
\]
This is the effect of star translation by a lift of \(D\chi\), up to a constant on each \(J\)-label sector. Similarly the equation \(q(s_i+u_i)=0\) fixes the value of \((\chi_i+\beta)(u_i)\). Translating by an integer multiple of this character therefore preserves each squared norm. The argument applies to every cylinder extending the prescribed patch. Taking decreasing cylinders proves the identities simultaneously for the countable lists. For actual bit changes the conditional norms can be computed by \(J\) translations on each side, since bit replacement commutes with these translations and the finite force maps are nonsingular.

Second, for every fixed prefix condition \(P\) on \(\chi\),
\[
 \mathbb E\left[\sum_{\chi\in P}a_\chi\ \middle|\ I_H\right]\le \nu_x(P).
 \tag{C.10}\label{eq:C.10}
\]
This follows by the tower property and the conditional spectral hypothesis. By monotone classes the domination holds simultaneously as a measure inequality for almost every \(x\). It holds also for each fixed translate of the field, since conditioning is on \(I_H\).

Third, for any nonzero proper subgroup \(L\) of \(E\), let \(D=L^\perp\le C\) under ordinary duality. Then
\[
 \max_z \mathbb E_{w\in L^n}\sum_{\chi\bmod L=z}a_\chi(T_w x)\longrightarrow0
 \quad\text{in every finite }L^p.
 \tag{C.11}\label{eq:C.11}
\]
For the full group we instead have
\[
 \max_\chi \mathbb E_{w\in E^n}a_\chi(T_w x)\longrightarrow0.
 \tag{C.12}\label{eq:C.12}
\]
Indeed for \(0<L<E\), project \(\mu_x^{C\mid J}\) onto \(D\) labels. Its average over these \(L\) shifts converges on every fixed cylinder to the conditional \(D\) spectral measure given \(I_{D^\perp}\), by the tower property and mean ergodic convergence, since \(\pi^{-1}(L)=D^\perp\). This measure has no atoms by minimality. Bound the maximum by the maximum on a fixed prefix, then let the prefix grow. For \eqref{eq:C.12} do not project the labels. The limiting measure is \(\nu_x\), which has no atoms as almost every \(r\) has at least two support points. Uniform integrability follows by the all-moment bound for \(A\). The same arguments apply if the maximum only fixes labels outside any fixed finite set \(S\), even when shifts in the averages are restricted to vertices outside \(S\). Indeed the missing finite set of averaging coordinates costs a fixed factor at most \(|E|^{|S|}\) in the bound by positivity after restoring them. Finite sums of translated fields satisfy the same estimates.

\subsection{A finite-bit randomization estimate}\label{app:C.5}

Let \(\chi_1,\dots,\chi_k\) be \(E\)-label strings on \(n\) sites. Write \(c_j=(\chi_{1j},\ldots,\chi_{kj})\in E^k\), and let \(L\) be a subgroup of \(E^k\) containing the diagonal \(\Delta E\) and all these columns. For independent Haar \(v\in E^n\) and a uniform symmetric zero-diagonal bit matrix \(X\), consider
\[
 z=(v+X\chi_1,\dots,v+X\chi_k)\in L^n.
\]
If a set of column types, each appearing at least \(cn\) times, generates \(L\) modulo \(\Delta E\), the law of \(z\) is bounded by \(O_{c,E,k}(1)\) times Haar on \(L^n\).

Here is the proof. Put \(G=L/\Delta E\). In Fourier inversion only strings \(t_j\in\widehat G\) survive the \(v\) average. Writing \(d_j=c_j\bmod\Delta E\), the absolute value of the \(X\) factor is
\[
 \prod_{j<l}\left|\frac{1+e(t_j(d_l)+t_l(d_j))}{2}\right|,\qquad e(u)=\exp(2\pi i u).
\]
Each nonunit factor is at most a fixed \(\theta<1\) depending only on \(E\) and \(k\). For each chosen frequent generator type take a most common value of \(t\) there, of multiplicity at least \(cn/|G|\). After these finitely many choices, a site \(j\) has at most one canonical character satisfying the zero-phase equations against all the chosen most common values, since the types generate \(G\). At each noncanonical site at least \(cn/|G|-1\) edges give nonunit factors, counted at most twice in total. The sum of the resulting bounds over all \(t\) is at most a constant times
\[
 (1+|G|\theta^{(cn/|G|-1)/2})^n=1+o(1).
\]
Finitely many small \(n\) may be absorbed into the constant.

In the full case \(L=E^k\), if every column in a Cartesian product \(S_1\times\cdots\times S_k\) occurs at least \(cn\) times and each \(S_i-S_i\) generates \(E\), we get a stronger assertion after adding independent uniform shifts to each entry \(z_{ij}\) from \(\langle\chi_{ij}+\beta\rangle\). The resulting measure has density \(1+o(1)\) uniformly with respect to Haar. Indeed the noncanonical strings contribute \(o(1)\), and the remaining ones must have \(t\) constant on each of the indicated frequent column types. Their characters satisfy
\[
 t(c)(d)+t(d)(c)=0,
 \qquad t_i(c)(c_i+\beta)=0
\]
on these types, with \(t\) read as a character of \(E^k\) annihilating the diagonal. The first statement also uses edges between two occurrences of a common type. Any nonzero phase here would incur \(\Omega_c(n^2)\) nonunit factors. The first equations extend \(c\mapsto t(c)\) to an additive map on \(E^k\). Indeed any relation among the frequent columns gives the same relation among their characters by pairing with all the frequent columns, which generate. In the second equations fix \(c_i\) and vary any other coordinate. Support differences generate \(E\), and \(S_i+\beta\) generates \(E\) as well. Thus every off-diagonal block is zero. An additive diagonal-block map with output annihilating the diagonal is zero. The zero character is then the only canonical survivor at every site. This proves the uniform assertion. This estimate is why independent fair bits suffice even for nonbinary groups.

\subsection{A noise estimate and uniqueness of labels on finite patches}\label{app:C.6}

We give a short proof of the hypercontractive estimate used twice below. For the classical product space argument see Bonami~\cite{Bonami} and O'Donnell~\cite[Chapter~9]{ODonnell}. On a finite abelian group \(D\) let \(R\) be convolution by a probability whose Fourier coefficients all have modulus strictly less than one except at the trivial character. For some \(1<p<2\), the tensor powers satisfy
\[
 \|R^{\otimes n}f\|_2\le\|f\|_p
\]
for normalized counting measure, uniformly in \(n\). It suffices to prove this for nonnegative \(f\) at one site. Off a neighborhood of the constants, on the compact set \(\|f\|_2=1\), strict contraction in the 2-norm suffices by continuity. Near constants write \(f=1+u\), with mean \(u\) zero, by rescaling. The squared \(p\)-norm is \(1+(p-1)\|u\|_2^2+O(\|u\|_\infty\|u\|_2^2)\), uniformly for \(p\) near 2. The squared norm after convolution is at most \(1+\rho^2\|u\|_2^2\), where \(\rho<1\) is the largest nontrivial Fourier modulus. This proves the one-site assertion. Tensorize by induction using Minkowski's inequality in the form \(\|f\|_{L^2_y L^p_x}\le\|f\|_{L^p_x L^2_y}\). The same estimate holds for the square root Fourier multiplier of a positive semidefinite convolution with the stated strict spectral inequality, even if the square root kernel is signed. For this, take \(\rho<1\) at least the largest nontrivial Fourier modulus of the square root. Factor it through the positive noise operator \(\rho I+(1-\rho)\mathbb E\) followed by a contraction in the \(2\)-norm on Fourier coefficients. This gives a uniform choice of \(p\) for a fixed finite group and a fixed upper bound \(\rho<1\).

A useful consequence is as follows. Let \(f_\lambda\ge0\) be a countable list on a finite uniform orbit, with \(\|\sum f_\lambda\|_q\) bounded for large \(q\) and \(\max_\lambda\|f_\lambda\|_1\) small. Then
\[
 \sum_\lambda\|f_\lambda\|_p^2=o(1).
 \tag{C.13}\label{eq:C.13}
\]
To verify this choose \(q>2\) and \(0<\eta<1\) with \(1/p=\eta+(1-\eta)/q\). Interpolation bounds each summand by \(m_\lambda^{2\eta}d_\lambda^{2(1-\eta)/q}\) with \(m_\lambda=\mathbb E f_\lambda\), \(d_\lambda=\mathbb E f_\lambda^q\). Extract \((\max m_\lambda)^{2/p-1}\), and sum the remaining products by Hölder, using \(\sum m_\lambda\le \mathbb E\sum f_\lambda\) and \(\sum d_\lambda\le \mathbb E(\sum f_\lambda)^q\). The remaining exponents are nonnegative and sum to one. This proof also gives convergence in expectation over random orbits under the all-moment bounds above. Even without small masses, \(\sum\|f_\lambda\|_2^2\le \mathbb E(\sum f_\lambda)^2\).

Fix a finite vertex set \(S\). For a tail label \(\lambda\in E^{S^c}\) and \(b\in E^S\), put
\[
 B_{\lambda,b}(x)=\sum_{u\in E^S}a_{(b,\lambda)}(T_u x).
\]
We claim that almost surely there is at most one \(b\) with \(B_{\lambda,b}>0\) for each \(\lambda\). Take distinct \(b,d\), choose \(s\in S\) with \(b_s\ne d_s\), and let \(L=\langle d_s-b_s\rangle\). Reset the \(n\) bits joining \(s\) to \(n\) tail vertices, using a list \(X\) of independent bits and common zero-base point \(x_0\). By \eqref{eq:C.9},
\[
 B_{\lambda,b}(x_X)=B_{\lambda,b}(T_{X b_s}x_0).
\]
The extra shift at \(s\) has been absorbed into the sum over \(u\). Applying also a uniform translation on the \(n\) tail sites and recentering it, the expectation of \(\sum_\lambda B_{\lambda,b}B_{\lambda,d}\) becomes the average of
\[
 \mathbb E_{v\in E^n,X}\sum_\lambda
 B_{\lambda,b}(T_v x_0)\,
 B_{\lambda,d}(T_{v+X(d_s-b_s)}x_0).
 \tag{C.14}\label{eq:C.14}
\]
On each coset of \(L^n\), the second factor is convolved by independent shifts uniform on \(\{0,d_s-b_s\}\). This one-site law has all nontrivial Fourier moduli strictly less than one on \(L\). The noise estimate and Cauchy--Schwarz on the coset and the labels bound \eqref{eq:C.14} by the geometric mean of the following two quantities, averaged separately over the cosets,
\[
 \sum_\lambda\|B_{\lambda,b}\|_2^2,\qquad
 \sum_\lambda\|B_{\lambda,d}\|_p^2.
\]
For each of these averaged quantities we may restore random \(X\) before integrating, because translating the cosets by \(X b_s\) or \(X d_s\) leaves their uniform average unchanged. Hence the first term is bounded after integration and the second tends to zero by \eqref{eq:C.13} and \eqref{eq:C.11} or \eqref{eq:C.12}, applied on \(L^n\) orbits. This proves the claim. All assertions hold simultaneously on finite shifts and force maps by countability and nonsingularity.

Consequently the distinct labels in any finite family of lists seen at translations supported on \(S\) remain distinct on deleting the coordinates \(S\). We can therefore use ordinary full labels in all tables, without identifying different finite-prefix labels. On enlarging \(S\) the same conclusion applies.

\subsection{Trajectories and randomization}\label{app:C.7}

For fixed \(S\) and threshold \(\epsilon>0\), use the finite tables
\[
 (a_\chi(T_t x): t\in E^S)
\]
with at least one entry \(\ge\epsilon\). Let \(b_\chi\) denote the indicator that the table is used. Their count is bounded by
\[
 K_S(x)=\epsilon^{-1}\sum_{t\in E^S} A(T_t x),
\]
which has every finite moment. A test \(g_\chi(x)\in[0,1]\) is any fixed measurable function of this table, \(\chi|_S\) and the limiting empirical distribution \(r_\chi\) of the label sequence, zero on the omitted tables, and may be different for different factors. The empirical distribution exists for all the labels in question almost surely, by \eqref{eq:C.10} and the iid strong law, and can be assigned a dummy value where it fails to exist. Each table is shifted coherently by \eqref{eq:C.9}. The fields are exchangeable off \(S\). Estimates \eqref{eq:C.11}, \eqref{eq:C.12} apply with \(b_\chi\) in place of masses by the bound just given, summing only over the prescribed label set.

Write \(M_g=\mathbb E[\sum_\chi g_\chi\mid I_H]\). These means are invariant under every finite graph edit. Indeed over a full star average that includes a given patch, each \(\chi\) reindexes its own summands by \(D\chi\). Pass to the limit in the averages. Products and bounded functions of these means can therefore be inserted into the randomization arguments below. In particular we may work conditionally on the sigma field they generate. We only need countable lists of tests. Compare \eqref{eq:C.10}, which also gives, for every cylinder condition \(P\),
\[
 \mathbb E\left[\sum_{\chi\in P}b_\chi\mid I_H\right]\le |E|^{|S|}\epsilon^{-1}\nu_x(P).
 \tag{C.15}\label{eq:C.15}
\]

We will show the Poisson factorial identity
\[
 \mathbb E\left[\sum_{\chi_1,\dots,\chi_k\ \mathrm{distinct}}\prod_i g_{i,\chi_i}\ \middle|\ (M_g)_g\right]
 =\prod_i M_{g_i}.
 \tag{C.16}\label{eq:C.16}
\]
In checking this identity we can condition additionally on any bounded variable invariant under all star translations and finite edits. If exchangeability of this extra multiplier is absent, first bound all negligible errors without it using its sup norm.

The following convention will be used repeatedly. On \(n\) sites apply a common uniform \(E\) translation \(v\) and reset the internal bits from zero to an independent bit matrix \(X\). Fix the sample \(x_0\) with the bits reset to zero and take the union of all the labels with active tables on the finitely many shifts there. This is a finite list almost surely. By \eqref{eq:C.9} every label active after any restoration of the bits and any of these shifts belongs to this list. Write \(x_X\) for the restored sample. For any fixed tuple from the list the expression to average is
\[
 \prod_i g_{i,\chi_i}(T_v x_X)
       =\prod_i g_{i,\chi_i}(T_{v+X\chi_i}x_0).
\]
Here \(X\chi_i\) uses just the \(n\) sites. Section~\ref{app:C.5} permits comparison with the Haar average over \(L^n\) when its conditions hold. In this Haar expression, for the same fixed tuple,
\[
 \mathbb E_{(w_i)\in L^n}\prod_i g_{i,\chi_i}(T_{w_i}x_0)
 =
 \mathbb E_{(w_i)\in L^n}\prod_i g_{i,\chi_i}(T_{w_i}x_X),
\]
since \((X\chi_i)_i\in L^n\). Thus we can restore the random bits before taking expectation and recover the original law. Label restrictions defining \(L\) or frequencies are held fixed throughout this comparison and reindexing. Bounds obtained by dropping restrictions will be used only afterwards. These steps require only Boolean edge edits.

\subsection{No dependent tuples}\label{app:C.8}

Take a tuple of distinct labels with \(b_{\chi_i}(x)=1\). Let \(L\) be generated in \(E^k\) by \(\Delta E\) and the columns \((\chi_{1j},\ldots,\chi_{kj})\) at all sites outside \(S\). We claim \(L=E^k\) almost surely for every such tuple.

In the finite measure counting ordered tuples, the tail is exchangeable. Thus almost surely every occurring tail column type has positive limiting frequency. For example, empirical frequencies converge in \(L^2\) and almost surely by averaging over the first \(n\) permutation groups, and an event of zero limiting frequency is permutation invariant, so its intersection with the event of seeing the type at any specified tail site has measure zero. It is enough to bound the portion for which frequent types of counts at least \(cn\) generate \(L\) modulo the diagonal on the first \(n\) tail sites, first for fixed \(c\) and \(n\to\infty\), then for a sequence \(c\downarrow0\).

Proceed by induction on \(k\), starting with \(k=1\), when the diagonal is the whole group. By induction \(L\) projects onto all coordinates except any chosen one. Its kernel in the last coordinate is a subgroup \(L_k\le E\). If \(L\) is proper, \(L_k\ne E\). By Section~\ref{app:C.5} and the convention in Section~\ref{app:C.7}, the portion in question is bounded by a constant times the expectation after Haar shifts in \(L^n\). The first \(k-1\) shifts are independent Haar shifts \(v_i\in E^n\). The last is uniform in a coset of \(L_k^n\) given these.

If \(0<L_k<E\), the final label on the tail modulo \(L_k\) is determined by the first \(k-1\) labels, since all tail columns lie in \(L\). We may bound the sum over final labels by the maximum in \eqref{eq:C.11} applied to the \(b\) field on the tail, evaluated at a translate determined by the previous shifts. The coset representative can be chosen as a function of the shifts alone. For every fixed choice of the shifts, the translated sample has the original law. The other label sums are bounded by the counts \(K_S(T_{v_i}x)\), so Hölder gives a vanishing result.

If \(L_k=0\), then \(|L|=|E|^{k-1}\). The kernels in all the other coordinates must likewise vanish and the defining relation is
\[
 \chi_k|_{S^c}=\sum_{i<k}A_i\chi_i|_{S^c}
\]
for automorphisms \(A_i:E\to E\) summing to the identity. Here invertibility follows from projection onto the coordinates omitting \(i\) and the sum identity follows from the diagonal. For \(k=2\) this gives identical tail labels, excluded in Section~\ref{app:C.6}. Assume \(k\ge3\). The shifts obey \(v_k=\sum_{i<k}A_i v_i\).

Fix the first \(m\) tail sites, \(m\le n\). In the Haar expression keep the label relation and replace \(v_1\) by \(v_1+w\), averaging \(w\) independently at these \(m\) sites in \(\langle\chi_{1j}+\beta\rangle\), and zero elsewhere. This is legitimate for each fixed tuple in the sum. The factor \(b_{\chi_1}(T_{v_1}x)\) is unchanged by \eqref{eq:C.9}. Only the last factor is altered, by the further shift \(A_1w\). Write \(B_\lambda=\sum_{\chi|_{S^c}=\lambda} b_\chi\), and put
\[
 D_m(s,y)=\max_\lambda \mathbb E_{w_j\in\langle s_j+\beta\rangle,\ j\le m}
 B_\lambda(T_{A_1 w}y),\qquad s\in E^m.
\]
After summing in the last label, this maximum bounds the result with \(s\) the first \(m\) entries of the tail of \(\chi_1\), and \(y=T_{v_k}x\). Drop all remaining label constraints. By Cauchy--Schwarz and the moment bounds for the other counts it suffices to prove that
\[
 \mathbb E_{x,v_1,\dots,v_{k-1}}\sum_{\chi_1}
 b_{\chi_1}(T_{v_1}x)\ D_m(s,T_{v_k}x)^2
 \tag{C.17}\label{eq:C.17}
\]
tends to zero, first as \(n\to\infty\), then \(m\to\infty\). In fact the complementary Cauchy--Schwarz factor is bounded using the expectation of \(K_S(T_{v_1}x)\prod_{2\le i<k} K_S(T_{v_i}x)^2\).

Here \(v_k\) and \(v_1\) are independent uniform shifts on the \(n\) tail sites because \(A_2\) is invertible. For fixed \(m\), the average over \(v_1\) of the sum of the \(b\) weights at a prescribed \(s\) converges in every finite \(L^p\) to a function bounded above by
\[
 C_S\int r^{\otimes m}(s)\,d\tau_x(r),\qquad C_S=|E|^{2|S|}/\epsilon .
\]
Indeed add the missing \(S\) shifts to the averages at a cost at most \(|E|^{|S|}\) by nonnegativity and use \eqref{eq:C.15}. The other factor has uniformly bounded moments. Thus the upper limit of \eqref{eq:C.17} is at most
\[
 C_S \mathbb E_x\int \mathbb E_{s\sim r^{\otimes m}}D_m(s,x)^2\,d\tau_x(r).
\]
Here the mixing measures are invariant under all star translations, so we can absorb the \(v_k\) shift.

To see this last bound tends to zero, replace the maximum squared by the sum of squares, run over a full \(E^m\) orbit in \(x\) and average over the independent \(s\). For one site the average of the subgroup projections in question is convolution by
\[
 P=\mathbb E_{u\sim r}\operatorname{Haar}(\langle A_1(u+\beta)\rangle).
\]
Each subgroup average is an orthogonal projection, so the average of the squared norms on the orbit is exactly the squared norm after the multiplier \((P^{1/2})^{\otimes m}\). Its nontrivial one-site Fourier moduli are strictly below one for almost every \(r\), since the displayed subgroups jointly generate \(E\). On the set where these moduli are all \(\le1-\eta\), Section~\ref{app:C.6} bounds the sum over \(\lambda\) by \(\sum_\lambda\|B_\lambda\|_p^2\) on this orbit for a uniform \(p<2\) depending on \(\eta>0\). It vanishes after integration by \eqref{eq:C.13} and \eqref{eq:C.12}. On the discarded set use the trivial bound with \(p=2\), dominated after integration by the integral of \(K_S^2\) times the discarded mixing mass, tending to zero by dominated convergence as \(\eta\downarrow0\). This completes the induction.

\subsection{Independent factorial moments}\label{app:C.9}

First consider separately translated tables, with independent uniform shifts \(v_i\in E^n\) on the first \(n\) sites, now including \(S\). Given \(x\), the label weights of table \(i\) become the measure
\[
 \nu_{i,n}^x(\chi)= \mathbb E_{v_i} g_{i,\chi}(T_{v_i}x).
\]
Its total tends to \(M_{g_i}\) in all finite \(L^p\), and every fixed prefix mass has a limit bounded by \eqref{eq:C.15}. The unrestricted product measure on \(k\) labels thus contributes \(\prod_i M_{g_i}\) in the limit. Call a tuple \(c\)-rich if the columns in some product \(S_1\times\cdots\times S_k\) each occur at least \(cn\) times, with \(S_i-S_i\) generating \(E\). The separately shifted product contribution from tuples which are not \(c\)-rich has upper limit tending to zero as \(c\downarrow0\). Here is a detailed verification for the \(b\) fields, which dominate the \(g\) fields.

Let \(d(P)\) for a probability \(P\) on \(E^k\) be the maximum, over the specified products, of the smallest \(P\) mass on that product. This is Lipschitz in the largest single-coordinate error. For empirical frequencies on the first \(n\) sites, compare these values with frequencies on a fixed \(m\) sites outside \(S\). The integrated product measure is exchangeable on the \(n\) sites off \(S\). Uniform subsampling without replacement has expected squared frequency error \(O(1/m)\) at each type, and the contribution of \(S\) vanishes for large \(n\). Thus the integrated mass of \(d(P_n)<c\) is at most the mass of \(d(P_m)<2c\) plus \(O(1/(mc^2))+o_n(1)\), with constants fixed by \(k\), \(E\) and the count moments. For fixed \(m\), the latter mass in the limit is bounded by a fixed multiple of its value for \(m\) independent columns of law
\(r_1\otimes\cdots\otimes r_k\), integrated over \(\tau_x^{\otimes k}\) and \(x\), by \eqref{eq:C.15}. Almost surely \(d(r_1\otimes\cdots\otimes r_k)>0\). Let \(m\) grow, then \(c\downarrow0\), to prove the assertion. In particular repeated labels are negligible.

For the unshifted tables, Section~\ref{app:C.8} ensures every tuple of distinct active labels has full \(L\) on the tail. Fix \(c_0>0\) and restrict to tuples where types of count at least \(c_0 n\) generate \(L\) modulo the diagonal on the \(n\) sites. By the first estimate of Section~\ref{app:C.5}, now on the full \(n\) sites including \(S\), the expected contribution of the tuples failing \(c\)-richness on this restriction is at most a fixed constant depending on \(c_0\) times the separately shifted product contribution for the \(b\) fields. The latter is negligible as shown above, taking the upper limit in \(n\) and then \(c\downarrow0\). Finally let \(c_0\downarrow0\) using Section~\ref{app:C.8} and the existence of the tail frequencies. Thus failure of \(c\)-richness is negligible in the required double limit for both computations.

On \(c\)-rich tuples the second estimate of Section~\ref{app:C.5} applies because each table factor is invariant under the extra masked shifts by \eqref{eq:C.9}. There are finitely many possible products in the richness test. The density comparison \(1+o(1)\) therefore identifies the two contributions at fixed \(c\), with asymptotic equality also after inserting a bounded multiplier as in Section~\ref{app:C.7}. Let \(c\) decrease to zero to obtain \eqref{eq:C.16}.

We spell out how the factorial moments give the Poisson product formula in this conditional setting. For the usual formula and factorial measures see Last and Penrose~\cite[Chapters~3--4]{Poisson}. For any finite partition of the included tables by their values and prefix labels, the category counts are consequently conditionally independent Poisson variables, with means given by the corresponding \(M_g\). To see the uniqueness directly, compute the conditional expectation of \(\prod_i(1+t_i)^{N_i}\) for nonnegative \(t_i\) by the binomial series and monotone convergence. It is \(\exp(\sum_i t_i M_i)\). This gives finite exponential moments and the probability generating function then identifies the law. In particular any bounded nonnegative factor \(L\) on the tables, equal to 1 on omitted tables, satisfies
\[
 \mathbb E\left[\prod_\chi L_\chi\ \middle|\ (M_g)_g\right]
   =\exp\left(\mathbb E\left[\sum_\chi (L_\chi-1)\mid I_H\right]\right).
 \tag{C.18}\label{eq:C.18}
\]
The same statement holds for products of finitely many such factors, using a common finite \(S\). The products are almost surely finite after omitting the factors equal to 1. For general bounded factors approximate by simple ones, using the conditional exponential moments to pass to limits.

\subsection{Balanced restriction}\label{app:C.10}

Choose \(\delta,\epsilon>0\) so that the list
\[
 \mathcal A(x)=\{\chi:a_\chi(x)\ge\epsilon,\quad r_\chi(0)\ge\delta\}
\]
is nonempty with positive probability. This is possible by \eqref{eq:C.8} and \eqref{eq:C.10}, since almost every \(r\) has \(r(0)>0\). Retain for testing only labels with \(r_\chi(0)\ge\delta\). For fixed \(m\), call a label good on an \(m\)-set \(W\) if all its entries on \(W\) are zero. Write \(G_W(\chi)\) for the indicator and put
\[
 \theta(\chi)=r_\chi(0)^m,\qquad U_W(\chi)=G_W(\chi)/\theta(\chi)
\]
on retained labels, with \(U_W=0\) elsewhere. By \eqref{eq:C.9} every graph edit inside \(W\) preserves the entire table of a good label at every finite set of shifts.

Define
\[
 D_W(\chi,x)=1_{\{r_\chi(0)\ge\delta\}}(1-G_W(\chi))\,1_{\{\exists\,t\in E^W:\ a_\chi(T_t x)\ge\epsilon\}} .
\]
This indicator is invariant under \(W\) edits because the full \(E^W\) orbit is permuted. For disjoint \(m\)-sets \(W,V\) define the nonnegative factors
\[
 L_{W,V}(\chi,x)=1-D_W(\chi,x)+U_W(\chi)D_V(\chi,x),
 \quad
 Z_{W,V}(x)=\prod_\chi L_{W,V}(\chi,x).
 \tag{C.19}\label{eq:C.19}
\]
The product is finite almost surely after discarding unit factors. It is invariant under \(W\) edits. Wherever it is positive, the entire list \((\chi,a_\chi(x))\) of retained entries at least \(\epsilon\) is unchanged under \(W\) edits, and every label on this list is good on \(W\). Indeed no retained bad label attains the threshold anywhere on its \(W\) orbit.

We claim there are choices of many ordered disjoint pairs \(W_i,V_i\), measurable with respect to the graph-invariant means \(M_g\), such that
\[
 \frac1l\sum_{i=1}^l Z_{W_i,V_i}\longrightarrow1\quad\text{in }L^2
 \tag{C.20}\label{eq:C.20}
\]
at fixed \(m,\epsilon,\delta\). Here the selected blocks can avoid any previously fixed finite set. The following selection proof allows the conditional means to depend on the underlying sample.

Start with a long predetermined sequence of disjoint \(m\)-blocks. For a product of one or two factors \(D\) on distinct blocks and up to two further factors \(U\) on distinct other blocks, use the shorthand
\[
 \Lambda(\prod D\prod U)=
 \mathbb E\left[\sum_\chi\prod D(\chi,x)\prod U(\chi)\ \middle|\ I_H\right].
\]
All these quantities are graph-invariant conditional means. They are bounded by \(MC_1\) with \(C_1=|E|^m\epsilon^{-1}\delta^{-2m}\) from the bound using any one \(D\). In fact the sharper bound \(C_1\nu_x(P)\) holds when restricting the label to any measurable set \(P\), by \eqref{eq:C.10}. Apply Ramsey's theorem~\cite{Ramsey} to select an arbitrarily long subsequence on which every such quantity varies by at most \(\tau\) between tuples of the same ordered pattern. This uses only finitely many colors, by binning the bounded quantities, and all choices can be made by taking the first qualifying finite subsequence. Thus the selections are graph-invariant and measurable in the means. For completeness the finite homogeneous-subsequence assertion follows from the infinite one by the finitely branching tree of counterexamples. The infinite assertion follows by induction on tuple length, making all tuples with each successive first point monochromatic in the remaining positions on a nested infinite subsequence, then thinning by the first-point color. Apply successively to the finitely many lengths here.

Use the selected blocks in order, separated from one another and the ends by at least \(R\) unused selected blocks. Each \(U\) factor in any such expression can now be replaced, up to error at most \(\tau+MC_1\delta^{-m}/\sqrt R\), by the constant 1. Indeed move its block through \(R\) unused positions preserving the order pattern, at cost at most \(\tau\). Under \(r^{\mathbb N}\) with \(r(0)\ge\delta\) the empirical law almost surely equals \(r\), so the average of the \(U\) factors on these disjoint blocks has mean 1 and variance at most \(\delta^{-2m}/R\). Under a product law with \(r(0)<\delta\) the remaining \(D\) factor vanishes by the retention criterion. Integrate over \(\tau_x\) and use the domination just noted and Cauchy--Schwarz. For two \(U\) factors, do this one at a time. These estimates hold also for blocks chosen measurably from the means, since the relevant conditional inequalities hold simultaneously for all deterministic finite lists of indices.

Write \(H_i=L_{W_i,V_i}-1\) and use the same \(\Lambda\) notation by linearity. Then \(\Lambda(H_i)=o(1)\) and \(\Lambda(H_iH_j)=o(1)\) for \(i\ne j\), uniformly as \(R\to\infty,\tau\to0\), at fixed \(m\) and \(\epsilon,\delta\). In the first expression the terms reduce to \(-\Lambda(D_{W_i})+\Lambda(D_{V_i})\) up to vanishing errors. In the second, after replacing each \(U\) by 1, the four terms have two signs of each kind and the same two-\(D\) value up to \(\tau\). By \eqref{eq:C.18} the conditional means of \(Z_i\) and of \(Z_i Z_j\) for \(i\ne j\) are therefore \(1+o(1)\). The conditional second moments of \(Z_i\) are bounded by a constant depending only on \(m,\delta,M,C_1\), again by \eqref{eq:C.18}, since \(L_i^2-1\) is bounded and supported on \(D_{W_i}\) or \(D_{V_i}\). Letting \(l\) tend to infinity, with \(R\to\infty\) and \(\tau\to0\), proves \eqref{eq:C.20}.

Writing \(Z_i=Z_{W_i,V_i}\), the measure on \((x,W)\) obtained by summing over \(i\) with weights \(Z_i/\sum_j\mathbb E Z_j\) and putting \(W=W_i\) is a probability measure. For fixed \(W\) its density is invariant under edits in \(W\) because all block selections are graph-invariant and \eqref{eq:C.19} is \(W\)-invariant. Its \(x\) marginal density tends to 1 in \(L^2\) by \eqref{eq:C.20}. Choose such a measure with marginal error at most \(1/m\) for each \(m\).

\subsection{The lower order probe}\label{app:C.11}

Consider the list \(\mathcal A(x)\) from Section~\ref{app:C.10}. This finite list is \(I_J\)-measurable, with count \(N\) bounded by \(\epsilon^{-1}\mathbb E[|Y|^2\mid I_J]\). For a selected \(\chi\) put
\[
 u_\chi(x)=\lim_{n\to\infty}
 |C|^{-n}\sum_{t\in C^n} e(-\chi(t))\,T_t Y(x).
 \tag{C.21}\label{eq:C.21}
\]
These limits exist almost surely and in \(L^2\) on each selected entry. For example enumerate the list measurably by decreasing masses, breaking ties lexicographically, and extend the label on its missing-entry set by zero. Since the label is \(I_J\)-measurable, hence \(I_C\)-measurable, the finite averages are orthogonal projections onto the corresponding eigenspaces for \(C^n\), which decrease in \(n\). To check almost sure convergence, one can pass to the product with a uniform circle variable \(z\) and lift each \(C\) shift by \(z\mapsto z e(-\chi(t))\). The reverse martingale convergence of the averages of \(z Y\) gives the assertion. Multiplying the projections by any \(I_J\)-measurable bounded test commutes with them. Consequently at the selected entry
\[
 \mathbb E[|u_\chi|^2\mid I_J]=a_\chi,\qquad
 \mathbb E[Y\overline{u_\chi}\mid I_J]=a_\chi.
\]
This follows also by decreasing the corresponding prefix masses. Distinct entries are conditionally orthogonal over \(I_J\) and over \(I_C\), since their eigencharacters differ wherever both entries are present. All statements involving an entry are restricted to its presence event.

Put \(u=\sum_{\chi\in\mathcal A}u_\chi\). Conditional Bessel gives the pointwise bound
\[
 \sum_{\chi\in\mathcal A}|u_\chi(x)|^2\le \mathbb E[|Y|^2\mid I_C](x).
\]
Indeed \(|u_\chi|^2\) is \(I_C\)-measurable. First apply the conditional projection inequality to a finite initial segment, then pass to the limit. Hence \(|u|^2\le N \mathbb E[|Y|^2\mid I_C]\), and \(u\) has all finite moments. In particular
\[
 \langle Y,u\rangle=\|u\|_2^2=\mathbb E\sum_{\chi\in\mathcal A}a_\chi>0 .
\]
The sum is permutation invariant because the whole selected list is covariant. This does not require the tie-breaking order to be equivariant.

Let \(R=J/C\) and let \(B_R\) be the nondegenerate descended pairing. On the support of the measures constructed in Section~\ref{app:C.10} the list and its masses are unchanged by all internal \(W\) edits and every selected label is zero on \(W\). For any allowed bit change \(D\) inside \(W\), at every selected entry on this support we have
\[
 u_\chi(x^D)=
 \sum_{(z_i)\in R^W}
 e\left(\sum_{i<j\in W}D_{ij}B_R(z_i,z_j)\right)
 \left(\prod_{i\in W}P^{J}_{z_i,i}\right)u_\chi(x).
 \tag{C.22}\label{eq:C.22}
\]
Here \(P^J_{z,i}\) denotes projection for the \(J\) shifts onto the character \(B(a,\cdot)|_J\) with \(a\in J\) any lift of \(z\in R\). To prove \eqref{eq:C.22}, first use the finite averages in \eqref{eq:C.21} with \(n\) containing \(W\) and evaluate the same selected label at \(x\) and the edited point. These averages only retain \(H\) labels \(a_i\in J\) at \(W\) because the selected \(C\) labels are zero there. The original multiplier on these labels depends only on their images in \(R\). Those images are exactly distinguished by the stated \(J\) shifts, and the finite averages commute with \(J\) shifts because the selected labels are \(I_J\)-measurable. Pass to the limit along \eqref{eq:C.21}. All force maps are nonsingular, so the formula holds simultaneously for all finite \(W\) and bit changes and may then be used with the selected measures.

Summing \eqref{eq:C.22}, the entire \(W\)-patch function of \(u\) belongs to the span of the Boolean product phases
\[
 X\longmapsto e\left(\sum_{i<j\in W}X_{ij}B_R(z_i,z_j)\right),\qquad z\in R^W .
\]
The residual projective group order is at most \(|R|=|H|/|C|^2<|H|\). This conclusion concerns the graph template only. In particular if \(q|_C\ne0\), the argument requires no descent of \(q\) to \(R\).

Extending the probe and weights off the bounded-mass sector as specified at the start of Section~\ref{app:C.4} proves the atomic restriction lemma.
\clearpage
\setcounter{section}{6}
\section{Gaussian reduction for diffuse profiles}\label{app:G}
\markboth{Appendix G\enspace Gaussian reduction}{}

\subsection{Setting and result}\label{app:G.1}

Write \(e(t)=\exp(2\pi i t)\). Let \(H\) be a nontrivial finite abelian group with a nondegenerate symmetric pairing
\[
 B:H\times H\longrightarrow \mathbb Q/\mathbb Z.
\]
Let \(q\) be a refinement, so that \(q(x+y)=q(x)+q(y)+B(x,y)\). We do not require homogeneity of \(q\).

On a standard probability space \((\Omega,\mathbb P)\) suppose we have independent fair bits \(X_e\) on the pairs of \(\mathbb N\), commuting measure-preserving involutions \(F_e\) flipping their respective bits and preserving the others, and a probability-preserving star action \(T\) of \(H^{(\mathbb N)}\), the direct sum of copies of \(H\). The star action preserves the bits and commutes with the flips. Finite vertex permutations act by measure-preserving transformations relabeling the bits, flips and star coordinates. We write \(T_h g\) and \(F_e g\) for functions evaluated at the transformed sample.

For a subgroup \(C\le H\), write \(\mathcal I_C\) for the invariant factor of the \(C^{(\mathbb N)}\) shifts. For a finite set \(J\) of sites, \(C^J\) denotes the shifts supported there. In particular \(\mathcal I_{C^J}\) denotes the invariant factor of this finite group. When \(A\le H\) is nondegenerate, we identify its characters with elements of \(A\) using \(B\), and use
\[
 c^g_J(a)=P^A_{a,J}g
   =\mathbb E_{h\in A^J} e\big(-B(h,a)\big)T_hg,\qquad a\in A^J .
\]
The pairing on strings is the sum over sites. A finite group average is uniform, and vector \(\ell^2\) norms use counting measure. With this convention
\[
 g=\sum_{a\in A^J} c^g_J(a),\qquad
 \|c^g_J\|_2^2=\mathbb E[|g|^2\mid\mathcal I_{A^J}].
\]
For a possibly degenerate subgroup use its ordinary character group in the definition of the projections.

The conditional spectral measure of \(g\) for the \(C\) shifts over \(\mathcal I_C\) assigns to a character cylinder \([\chi]_J\) the mass
\(\mathbb E[|P^C_{\chi,J}g|^2\mid\mathcal I_C]\). Consistency follows by orthogonality on finite shift orbits.

\textbf{Gaussian restriction lemma.} Suppose \(Y\) is invariant under finite vertex permutations and belongs to every finite \(L^p\). Assume the following properties.

\begin{enumerate}
\item For \(e=ij\), the flip \(F_e\) acts on \(Y\) by the star Fourier multiplier
   \[
   F_eY=\sum_{a\in H^{\{i,j\}}}
     e\big((1-2X_e)B(a_i,a_j)\big) P^H_{a,\{i,j\}}Y .
   \tag{G.1}\label{eq:G.1}
   \]
\item For each nonzero cyclic subgroup \(C\le H\), the conditional spectral measure of \(Y\) for the \(C\) shifts over \(\mathcal I_C\) is nonatomic almost surely.
\item The conditional \(H\) spectral measure over \(\mathcal I_H\) is almost surely
   \[
      \nu_\omega=\int p^{\mathbb N}\,d\sigma_\omega(p),
   \tag{G.2}\label{eq:G.2}
   \]
   with \(\sigma_\omega\) a finite measure on the simplex of probabilities on \(H\). Almost every \(p\) in this mixture satisfies \(p(0)>0\), its support generates \(H\), and \(q\) vanishes on its support.
\end{enumerate}
There is an extension preserving all the actions on which, for each \(m\), one can choose a probability measure \(\rho_m\) on samples and \(m\)-element sets \(W\subset\mathbb N\), and a complex probe \(U_m(\omega,W)\), with the following properties. We continue to write \(\mathbb P\) for the extended probability.

\begin{itemize}
\item The measures are supported on finitely many choices of \(W\) for each \(m\), with densities
  \[
       d\rho_m(\omega,W)=Z_{m,W}(\omega)\,d\mathbb P(\omega).
  \]
  For every \(e\subset W\) both \(Z_{m,W}\) and \(U_m(\cdot,W)\) are invariant under \(F_e\).
\item The marginal densities and approximation errors satisfy
  \[
    \left\|\sum_W Z_{m,W}-1\right\|_{L^2(\mathbb P)}\longrightarrow 0,
    \qquad
    \int |Y-U_m|^2\,d\rho_m\longrightarrow 0 .
    \tag{G.3}\label{eq:G.3}
  \]
\end{itemize}
In particular the entire restriction of the probe to an internal Boolean cube is constant there. No invariance of the weights under the star action is required.

The proof has two parts. We first obtain a representation on an extension by conditionally Gaussian variables and coefficients invariant under every graph edit. We then make a finite-rank change of Gaussian covariance on a window. These changes preserve enough of the original Gaussian law for their densities to average to one.

Here is the route to the representation. Appendix~\ref{app:T} expresses joint moments using totally isotropic subgroups of products of the label groups. The absence of atoms rules out most such subgroups. A fourth moment estimate, derived from the refinement condition, rules out all survivors except those built from pairs. A single variable may still contribute different orthogonal pieces of its group to different pairs. Sections~\ref{app:G.7} and~\ref{app:G.8} isolate the part for which this splitting is impossible, so that the Gaussian moment formula holds. Section~\ref{app:G.9} then decomposes the remaining part into products of variables for smaller groups. This explains why we will need estimates that are preserved under taking factors and splitting groups.

\subsection{A fourth moment of Weyl coefficients}\label{app:G.2}

We will use variables on arbitrary nontrivial nondegenerate subgroups \(A\le H\). Such a variable \(g\) is required to be invariant under \(A^\perp\) shifts and finite permutations, to belong to all finite \(L^p\), and to satisfy \eqref{eq:G.1} using \(A\) and its restricted pairing. We call it a \textbf{profile} when it also satisfies assumption 2 for nonzero cyclic subgroups of \(A\) and condition \eqref{eq:G.4} below. Since \(H=A\oplus A^\perp\), its conditional \(A\) spectral measure over \(\mathcal I_A\) is the same as over \(\mathcal I_H\), by finite orbit averaging. All the profiles in this proof use the same ambient \(H\) action.

Fix \(0\ne Q\le A\) nondegenerate. Complements inside \(A\) in the following calculations are taken relative to \(A\). On a window of \(n\) sites let \(M=|Q|^n\) and identify a coefficient vector \(c\) with its matrix of rows indexed by \(Q^n\) and columns by \((Q^\perp)^n\). Put \(\rho_Q(c)=cc^*\), the unnormalized reduced matrix on \(Q^n\). On this row space the Weyl operators are
\[
 (W_{u,v}b)(x)=e(B(v,x))b(x+u),\qquad u,v\in Q^n .
\]
For a positive semidefinite matrix \(\rho\) set
\[
 \mathcal U(\rho)=\frac{1}{M}\sum_{u,v\in Q^n}
           |\operatorname{tr}(\rho W_{u,v})|^4,
 \qquad U_Q(c)=\mathcal U(\rho_Q(c)).
\]
For a pure state on qubits the analogous fourth power sum occurs in the stabilizer Rényi entropy of Leone, Oliviero and Hamma~\cite{Leone}. Here we need the statistic on every nondegenerate factor, with no normalization of the reduced matrix. The required condition, for \(c_n=c^g_{[n]}\), is
\[
             \mathbb E U_Q(c_n)\longrightarrow 0
           \quad\text{for every nonzero nondegenerate }Q\le A .
 \tag{G.4}\label{eq:G.4}
\]

We verify this first for \(Y\). Expanding the fourth power and summing the modulation variable \(v\) expresses \(U_Q(c)\) as a sum of products of eight entries or conjugate entries of \(c\). In four pairs \((x_j,y_j)\) of labels the product is
\[
 \prod_{j=1}^2\overline{c(x_j)}c(y_j)
 \prod_{j=3}^4 c(x_j)\overline{c(y_j)} .
\]
The relations are
\[
     y_j=x_j+u\quad(1\le j\le4),\qquad u\in Q^n,
     \qquad \pi_Q(x_1+x_2-x_3-x_4)=0,
 \tag{G.5}\label{eq:G.5}
\]
with \(\pi_Q\) the projection to the \(Q\) summand.

The relation is a bijection from inputs \(x_1,x_2,x_3,y_4\) to outputs \(y_1,y_2,y_3,x_4\). On \(Q^\perp\) the corresponding coordinates agree. On \(Q\) the forward rule is \(x_4=x_1+x_2-x_3\), \(u=y_4-x_4\), \(y_j=x_j+u\). For the reverse rule use \(y_4=y_1+y_2-y_3\). Thus the sum of absolute products on this relation, allowing eight different vectors, is at most the product of their \(\ell^2\) norms by Cauchy--Schwarz.

Fix a prefix of length \(l\). Apply this bound to the remaining sites before summing over the prefix in \eqref{eq:G.5}. Each slot now has weights equal to the square roots of the sums of \(|c_n|^2\) over extensions of the prefix. At prefix \(a\) the sum of squares is the \(H^{[n]}\) average of \(|P^H_{a,[l]}Y|^2\), hence tends to \(\nu_\omega([a])\) by reverse martingale convergence. All necessary moments are bounded by Parseval and Jensen. Consequently the upper limit of \(\mathbb E U_Q(c_n)\) is bounded by the expectation of the absolute relation sum on \(l\) sites with each vector equal to the square root of the \(l\)-site marginal of \(\nu_\omega\).

Every \(p\) under consideration has support differences generating \(H\) and has no nonzero translation period. Indeed if \(b\) is a period, \(q(s+b)=q(s)=0\) on the support gives \(B(s,b)=-q(b)\) there. Thus \(b\) pairs trivially with all support differences and is zero.

For any eight one-site probabilities of this kind, the relation sum with their square roots as vectors is strictly less than one. Otherwise equality in Cauchy--Schwarz would mean that independent inputs are sent to independent outputs with the specified laws. Write \(U_j,V_j\) for the active and inactive coordinates in \(Q,Q^\perp\) of the \(j\)-th input, and \(U'_j,V_j\) for the output. Each \(U'_j\) is a signed sum of the other three \(U_i\), possibly with a term depending on \(U_j\) (the third output includes \(2U_3\)). For Shannon entropy \(\mathsf H\),
\[
 \mathsf H(U'_j\mid V_j)
 \ge \mathsf H(U'_j\mid V_j,U_j)
 \ge \max_{i\ne j}\mathsf H(U_i)
 \ge \tfrac13\sum_{i\ne j}\mathsf H(U_i).
\]
The second inequality uses concavity of entropy under convolution. The bijection and the two independence statements force equality throughout after summing in \(j\), because \(\sum_i\mathsf H(U_i)\ge\sum_i\mathsf H(U_i\mid V_i)\). Convolution with an independent law whose support differences generate \(Q\) preserves the first law's entropy only if that law is uniform, by strict concavity applied to its translates. All the \(Q\) input marginals must therefore be uniform, and the outputs have uniform \(Q\) coordinates independent of their inactive coordinates. This contradicts absence of translation periods.

For fixed \(\omega\), restrict the mixing measure to a compact set of such good probabilities with arbitrarily small discarded mass. On its eighth power the one-site sum is uniformly at most \(1-\delta\) for some \(\delta>0\), by continuity. For each empirical count vector of \(l\) letters choose a probability in the compact set maximizing the likelihood on that type. There are at most \((l+1)^{|H|}\) choices. The square root of the mixture mass on any string is bounded by the sum of the corresponding square root likelihoods times the square root of the total mixing mass.
For each eight choices the \(l\)-site sum factors, so the compactly restricted sum is bounded by
\[
 \sigma_\omega(\text{all})^4(l+1)^{8|H|}(1-\delta)^l .
\]
Removing this restriction costs arbitrarily little by the \(\ell^2\) bound and telescoping, since the square roots change in \(\ell^2\) by at most the square root of the discarded mass. This proves convergence to zero pointwise. The fourth power of the original mixing mass is integrable, which justifies passage to expectations. Thus \(Y\) is a profile.

\subsection{Stability}\label{app:G.3}

The Weyls form an orthogonal matrix basis of squared Hilbert--Schmidt norm \(M\), by the character orthogonality relations. In particular
\[
 \frac1M\sum_{u,v}|\operatorname{tr}(\rho W_{u,v})|^2
     =\operatorname{tr}(\rho^2),\qquad
 0\le\mathcal U(\rho)\le(\operatorname{tr}\rho)^4 .
\]
The functional \(\mathcal U\) is convex and is increasing in the positive semidefinite order. To see the latter, write it as the trace pairing of \(\rho\otimes\rho\otimes\overline\rho\otimes\overline\rho\) with
\[
 M^{-1}\sum_z W_z\otimes W_z\otimes\overline{W_z}\otimes\overline{W_z},
 \qquad z=(u,v).
\]
This sum is positive semidefinite because the scalar factors in Weyl multiplication cancel, so the group average is an orthogonal projection. Tensor products of positive semidefinite matrices preserve the order in each factor.

It follows that \eqref{eq:G.4} passes to finite linear combinations, using
\(\rho_Q(c+b)\le 2\rho_Q(c)+2\rho_Q(b)\).
It passes to conditional expectations onto any star-stable factor \(\mathcal F\), because the new coefficient vector is \(\mathbb E[c\mid\mathcal F]\) and its reduced matrix is bounded above by \(\mathbb E[\rho_Q(c)\mid\mathcal F]\).
It also passes to \(L^8\) limits. Indeed telescoping the eight slots in \eqref{eq:G.5} gives
\[
 |U_Q(c)-U_Q(b)|\le 8(\|c\|_2+\|b\|_2)^7\|c-b\|_2 ,
\]
so finite orbit Parseval, Jensen and Hölder give continuity in \(L^8\), uniformly in the window size.

Absence of conditional atoms for a cyclic direction \(C\) is equivalent to
\[
          \left\|\max_\chi |P^C_{\chi,[n]}g|\right\|_{L^2}
                    \longrightarrow 0 .
 \tag{G.6}\label{eq:G.6}
\]
Indeed a conditional atom on a set of positive measure can be chosen measurably on \(\mathcal I_C\) by selecting nested prefixes of mass at least some fixed \(\epsilon>0\) admitting such extensions to every length. The selected prefixes then give a positive lower bound in \eqref{eq:G.6}. Conversely, in the character average defining the projection insert an extra shift \(d\in C^{[l]}\), \(l\le n\), averaging with the corresponding character. Cauchy--Schwarz in the outer shift and expansion of the square give
\[
 \max_\chi |P^C_{\chi,[n]}g|^2
 \le \mathbb E_{d\in C^{[l]}}
       \left|\mathbb E_{b\in C^{[n]}} T_b(\overline g\,T_dg)\right|.
\]
After integration let \(n\to\infty\), using reverse martingale convergence. The right side becomes the integral of the average absolute conditional autocorrelation over \(C^{[l]}\). Its conditional mean square is the collision mass of the length-\(l\) prefixes of the conditional spectral measure, by Fourier orthogonality. It tends to zero for nonatomic measures. After taking square roots, \(\mathbb E[|g|^2\mid\mathcal I_C]\) gives an integrable bound. This proves \eqref{eq:G.6}.

By the triangle inequality and finite Parseval, \eqref{eq:G.6} passes to finite sums, \(L^2\) limits and conditional expectations onto star-stable factors. Both \eqref{eq:G.4} and \eqref{eq:G.6} are unchanged for old variables on extensions preserving the actions. We will also apply these estimates to translates and to fixed finite label projections, on windows outside a fixed finite marked set. This is valid by permutation invariance of the original variables, commutation with the star translations, and the finite linear combination statements just proved.

\subsection{The transfer input and elimination of overlapping directions}\label{app:G.4}

The sums over isotropic subgroups in the following calculation have a parallel in the description of Clifford group moments by Gross, Nezami and Walter~\cite{Gross}. Here the relations arise from averaging edge assignments as in Appendix~\ref{app:T}. We give the estimates for the finite abelian groups of this proof.

Consider finitely many slots \(i\in I\), each occupied by a profile on \(A_i\le H\), with repetitions allowed. A slot can be translated by a fixed star shift and can be conjugated. Write \(\epsilon_i=1\) in an ordinary slot and \(-1\) in a conjugated slot. In the latter keep the label of the unconjugated variable and conjugate its coefficient. Denote the slot variables by \(g_i\). We may insert a bounded weight \(Z\) invariant under all flips and star shifts and fixed by permutations outside a finite set. Mark a finite set of sites containing this set and all the shift supports. We may further prescribe exact slot labels at any marked sites by Fourier projection.

We use the transfer lemma and the uniform multiple averaging lemma of Appendix~\ref{app:T}, Sections~\ref{app:T.1} and~\ref{app:T.2}, in the following form. Put
\[
      K=\prod_{i\in I} A_i,\qquad B_K=\bigoplus_i\epsilon_i B|_{A_i}.
\]
Take the first \(n\) unmarked sites in a fixed enumeration. Let \(c_i\) be the slot's Fourier coefficients there, including the conjugation convention and any fixed marked projections. For \(L\le K\) write
\[
   \Lambda_L(n)=\sum_{a\in L^n}\prod_i c_i(a_i)
          =\mathbb E_{h\in(L^\perp)^n}\prod_i T_{h_i}g_i .
 \tag{G.7}\label{eq:G.7}
\]
Here the slot variables on the right include any prescribed marks. The second expression is Fourier inversion.

The limits \(M_L=\lim_n\mathbb E[Z\Lambda_L(n)]\) exist. The unique coefficients satisfying \(M_L=\sum_{J\le L}w_J\) vanish unless \(B_K\) vanishes on \(J\times J\). We will also use that the product averages in \eqref{eq:G.7}, for the finite-coordinate subgroups of any fixed shift group \(U^{(\mathbb N)}\), converge in \(L^2\) uniformly over cosets of the averaging subgroup to the same limit. In this last statement \(U\) is finite abelian, the shifts in the slots are commuting actions of that group of sequences, and the functions lie in \(L^{2|I|}\).

These inputs apply because the signed pairings give precisely the conjugated or unconjugated edit rules. On unmarked sites these rules are unaffected by the fixed projections and shifts. The slot actions are restrictions of the common star action. All slot functions have all finite moments and are invariant under permutations fixing the marks, and \(Z\) satisfies the stated invariances. We need only the assertion about the pairing from the transfer lemma, with no condition on refinements for the individual slots.

Suppose \(L\) is totally isotropic, and put \(C=L^\perp\supseteq L\). For any slot set \(S\), let \(C_S\) be the subgroup of vectors supported in \(S\). Choose \(i\in I\) and split \(I\setminus\{i\}=J\sqcup J'\). Write
\[
     D=\pi_i C_{J\cup\{i\}},\qquad E=\pi_i C_{J'\cup\{i\}},
\]
where \(\pi_i\) projects to the indicated slot. If \(D\cap E\) contains a nonzero cyclic subgroup \(R\), insert in the last average in \eqref{eq:G.7} two independent extra shifts \(u,v\). Take them uniformly in the \(n\)-fold products of the corresponding subgroups \(C_{J\cup\{i\}}, C_{J'\cup\{i\}}\), each restricted to have \(i\)-coordinate in \(R\). This does not change the average. The two \(i\)-coordinates are independent uniform on \(R^n\).

At a fixed sample and original shift \(h\), the other slots separate into a function of \(u\) and a function of \(v\). When these slots are bounded, conditioning on the \(i\)-coordinates and using the Fourier convolution bound on \(R^n\) bounds the absolute inner average by the largest \(R^n\) Fourier coefficient of \(T_{h_i}g_i\) times the product of the other sup norms. Indeed Fourier expansion of the \(i\)-th function at the sum of the two coordinates leaves a sum of products of the two other Fourier transforms, to which Cauchy--Schwarz applies. One can truncate the other slots with uniformly small integrated error by Hölder and shift invariance. Now \eqref{eq:G.6} gives \(M_L=0\).

If no such intersection exists for any cut, then
\[
        D^\perp=\pi_i L_{J'\cup\{i\}}\subseteq E .
\]
The equality follows by taking the annihilator of the intersection defining \(C_{J\cup\{i\}}\). Since \(D\cap E=0\) we have \(E=D^\perp\) and \(D\) is nondegenerate. Order the slots arbitrarily and take \(J,J'\) to be the predecessors and successors of \(i\). Multiplying the orders of \(D\) over \(i\) gives \(|C|\) by successive elimination, and the same holds for \(E\). Thus \(|C|^2=|K|\), so \(L=C\). All cut projections \(\pi_i L_S\) are nondegenerate. Inducting on subgroup order now shows that \(w_L\) vanishes for every isotropic \(L\) which is not self-dual. For self-dual \(L\), \(w_L=M_L\) because every proper subgroup inside \(L\) has already been eliminated.

\subsection{Weyl estimates and pair identification}\label{app:G.5}

We first give an estimate for nested nondegenerate subgroups \(F<D\le A\) in a single slot, allowing \(F=0\). Put \(Q=D\cap F^\perp\ne0\). Write \(\mathcal Z_D=(D\oplus D)^n\) for a Weyl index set, and similarly for other subgroups. For the coefficient vector \(c\) on the \(n\) sites set
\[
 t(z)=\operatorname{tr}(|c\rangle\langle c|W_z),\qquad
 V(z)^2=|F|^{-n}\sum_{y\in\mathcal Z_F}|t(z+y)|^2,\qquad z\in\mathcal Z_Q .
\]
Here the Weyls on the entire space use the slot's signed pairing. Condition \eqref{eq:G.4} for a conjugated slot is unchanged since the coefficient vector and the Weyls are both conjugated. We claim
\[
      |Q|^{-n}\sum_{z\in\mathcal Z_Q} V(z)^p
                 \longrightarrow 0
           \quad\text{in probability for every }p>2 .
 \tag{G.8}\label{eq:G.8}
\]

Let \(\sigma\) be the partial trace of \(|c\rangle\langle c|\) over \(F\), on the tensor factors indexed by \(Q\) and \(D^\perp\). Matrix Parseval gives
\[
     V(z)^2=\operatorname{tr}(\sigma W_z\sigma W_z^*),
 \tag{G.9}\label{eq:G.9}
\]
where \(W_z\) acts only on \(Q\). Explicitly, writing \(c=\sum_a e_a\otimes b_a\) along an orthonormal basis on the \(F\) factor, Parseval over the \(F\) Weyls gives \(\sum_{a,b}|\langle b_a,W_z b_b\rangle|^2\), which is \eqref{eq:G.9}. Consequently \(\sup V\le\|c\|_2^2\). A second application of Parseval, on \(D\), gives
\[
      |Q|^{-n}\sum_z V(z)^2\le \|c\|_2^4 .
\]

It suffices to prove the fourth-power estimate deterministically along sequences with bounded norms and \(U_Q(c)\to0\), by tightness and \eqref{eq:G.4}. Scale the bound to one. In the spectral expansion of \(\sigma\) discard eigenvalues below \(\epsilon\). Their terms in \eqref{eq:G.9} contribute at most \(2\epsilon\) pointwise by operator norm and trace. By the second-power bound this changes the normalized fourth sum by \(O(\epsilon)\). For every remaining eigenvector \(a\) with reduced matrix \(\rho_a\) on \(Q\), \(\epsilon\rho_a\le\rho_Q(c)\). Hence \(\mathcal U(\rho_a)\le\epsilon^{-4} U_Q(c)\). For any two such unit vectors \(a,b\),
\[
 \sum_z|\langle a,W_z b\rangle|^4
 \le
 \left(\sum_z|\langle a,W_z a\rangle|^4
       \sum_z|\langle b,W_z b\rangle|^4\right)^{1/2}.
\]
In fact the left side divided by the number of terms is the Hilbert--Schmidt pairing of the projectors on \(a\otimes a\) and \(b\otimes b\) after projecting both onto the invariants of conjugation by the \(W_z\otimes W_z\). This conjugation action is a representation, so Cauchy--Schwarz applies. Expanding \eqref{eq:G.9} in the eigenvectors and using convexity proves the fourth-power estimate after letting \(\epsilon\downarrow0\). Interpolation with the second-power and sup bounds proves \eqref{eq:G.8}.

Now take a self-dual \(L\) surviving Section~\ref{app:G.4}. The single-slot subgroups \(L_{\{i\}}\) vanish since each is totally isotropic and nondegenerate. Each \(L_{\{i,j\}}\) therefore identifies two nondegenerate subgroups by an anti-isometry of the signed pairings. At slot \(i\) the projections for different partners are mutually orthogonal by isotropy. Each pair relation splits off orthogonally from \(L\). Indeed the projection of any vector of \(L\) to those two subgroups is orthogonal to the pair relation, hence belongs to the same relation by its self-duality there.

Write \(L=P\oplus R\), where \(P\) is the sum of all these pair relations. Each cut \(L_S\) decomposes into \(P_S\oplus R_S\), since only pairs wholly within the cut can contribute. Thus every projection of \(R_S\) to a slot is nondegenerate as well. If \(R\ne0\), take a minimal nonempty support \(S\) of a nonzero element of \(R\). Then \(|S|\ge3\) and \(W=R_S\) projects injectively to each member of \(S\).

For any slot subset \(J\), put \(U=L_J\), taking its orthogonal complement inside the product of the groups in \(J\). The projection of \(L\) to \(J\) is \(U^\perp\) by self-duality. The two quotients \(U^\perp/U\) and \((L_{J^c})^\perp/L_{J^c}\) are identified bijectively by \(L\), from the definitions of its two kernels. By Cauchy--Schwarz on these matched cosets,
\[
 \begin{split}
 |\Lambda_L(n)|^2 &\le \mathcal Q_{L_S}\mathcal Q_{L_{S^c}},\\
 \mathcal Q_U
   &=\sum_{X\in(U^\perp/U)^n}
      \left|\sum_{x\in X}\prod_{i\in J} c_i(x_i)\right|^2\\
   &=|U|^{-n}\sum_{u,v\in U^n}\prod_{i\in J}t_i(u_i,v_i).
 \end{split}
 \tag{G.10}\label{eq:G.10}
\]
The last equality expands the square and inserts the character average enforcing \(x\in(U^\perp)^n\). Every \(\mathcal Q_U\) has uniformly bounded moments of each fixed order. Indeed its first expression expands as a sum over the subgroup of pairs \(x,x'\in(U^\perp)^n\) with \(x-x'\in U^n\). Fourier inversion as in \eqref{eq:G.7} writes it as a normalized average of products of translated variables, so Jensen and Hölder apply. The same moment bound holds for \(\Lambda_L(n)\).

We show that \(\mathcal Q_{L_S}\to0\) in probability. Write \(L_S=P_S\oplus W\) and fix the two \(W^n\) variables in the last expression of \eqref{eq:G.10}. Each variable in a pair summand of \(P_S\) occurs in exactly two slots. The sum of absolute products over all the pair variables is at most the product of the slot \(\ell^2\) norms in their incident variables. This follows by summing one variable at a time using Cauchy--Schwarz, replacing both incident factors by their \(\ell^2\) norms in that variable. The factor \(|P_S|^{-n}\) gives exactly the slot normalizations in \(V\) for
\[
   F_i=\pi_i P_S < D_i=\pi_i L_S,\qquad Q_i=\pi_i W .
\]
Thus the bound that remains is
\[
  |W|^{-n}\sum_{w,w'\in W^n}\prod_{i\in S} V_i(w_i,w'_i).
\]
Each map \(W\to Q_i\) is bijective. Apply Hölder with exponent \(|S|\) to this normalized sum and use \eqref{eq:G.8} to obtain convergence to zero in probability. Now \eqref{eq:G.10} and uniform integrability give \(M_L=0\). This proves that only orthogonal sums of pair relations can survive. In every such sum the pair subgroups exhaust each slot, by self-duality.

\subsection{Matching with a common action, including marked sites}\label{app:G.6}

The common \(H\) star action and invariance of \(Z\) force the signed sum of the labels in any unmarked column to be zero in \(H\). If this cuts down \(L\) to a proper subgroup, \(M_L\) equals the limit on that proper subgroup and vanishes by Section~\ref{app:G.4}. Thus on a surviving pair relation the two subgroups coincide as subgroups of \(H\) and their labels satisfy \(\epsilon_i a_i+\epsilon_j a_j=0\). Isotropy also guarantees cancellation of the two signed edit phases.

Each marked column must also belong to the same surviving \(L\). To prove this, prescribe exact labels at all marked sites, including a column \(b\notin L\). For a tuple of unmarked labels \(a^1,\ldots,a^n\in L\), average the \(n\) bits joining the site of \(b\) to these sites. Relative to the assignment with all those bits zero this introduces the factors
\[
             \prod_{j=1}^n \frac{1+e(B_K(b,a^j))}{2}.
\]
Indeed both endpoints' labels are prescribed, so the edit acts by a scalar on each slot projection. The absolute product and \(Z\) are unchanged by these flips. Terms with at least \(r\) columns not orthogonal to \(b\) therefore have total integrated contribution bounded in modulus by \(O(\theta^r)\), with some \(\theta<1\) since \(K\) is finite. Here we use that the sum of absolute products over \(L^n\) has uniformly bounded expectation by the pair-variable Cauchy--Schwarz inequality of Section~\ref{app:G.5} and the slot moment bounds. Among the remaining tuples the integrated absolute contribution of those with any nonorthogonal column among the first \(l\) is \(O(lr/n)\), by exchangeability of the \(n\) unmarked positions and the same absolute bound.

It follows by letting \(n\) and then \(r\) grow that \(M_L\) with this marked prescription is unchanged if the first \(l\) unmarked columns are restricted to \(L'=L\cap b^\perp\), for any fixed \(l\). As \(l\to\infty\) these mixed restricted averages tend to \(M_{L'}\) by the uniform multiple averaging statement of Section~\ref{app:G.4}. Indeed the shifts in the first \(l\) positions are Haar on \((L')^\perp\), and all remaining shifts belong to that group. Since \(L=L^\perp\) and \(b\notin L\), \(L'\) is a proper subgroup of \(L\), giving \(M_{L'}=0\).

Sum over the finitely many marked prescriptions. We conclude from \(M_K=\sum_{J\le K} w_J\) and \(w_L=M_L\) on surviving relations that
\(\mathbb E[Z\prod_i g_i]\) is the sum over the permissible pair relations \(L\) of the limits of \(\mathbb E[Z\Lambda_L]\) on full exhausting windows, now including the marked sites. In this statement the slots carry their original finite translates but no fixed label projections.

\subsection{Primitive profiles}\label{app:G.7}

Call a profile on \(A\) \textbf{primitive} if for every nontrivial orthogonal splitting \(A=D\oplus E\) the operator norm of its finite Fourier coefficient matrix with rows \(D^n\) and columns \(E^n\) tends to zero in probability. For every fixed star translate the same holds, since on all large windows translation amounts to separate diagonal unitary multiplication on these two factors.

Two consequences of the preceding calculation will be used. First, for any profile \(g\), primitive or not, and each integer \(k\ge1\),
\[
      \mathbb E|g|^{2k}
          \le C(A,k)\,\mathbb E\left[
                  \big(\mathbb E[|g|^2\mid\mathcal I_H]\big)^k
                              \right].
 \tag{G.11}\label{eq:G.11}
\]
For each of the finitely many relations in Section~\ref{app:G.6} the pair-variable inequality bounds the absolute contraction by \(\|c_n\|_2^{2k}\). Reverse martingale convergence and uniform integrability give \eqref{eq:G.11}.

Second, for primitive profiles only pairings of whole slots contribute. If a slot \(i\) has at least two partners, divide its partners into two nonempty sets. Hold all edges of the pairing graph not incident to \(i\) fixed. Summing over the incident variables is now bounded in modulus by the operator norm of \(c_i\) in the corresponding split times the product, over neighboring slots, of their \(\ell^2\) norms in the variables shared with \(i\). This is the definition of operator norm applied to the two tensor products of neighboring functions.
The pair-variable inequality on the remaining edges gives a bound by this small operator norm times the product of the other slots' full \(\ell^2\) norms. Uniform integrability follows since the operator norm is at most the slot \(\ell^2\) norm.

For any countable family of primitive profiles and all their star translates and conjugates, define
\[
 C_{ij}=
 \begin{cases}
   \mathbb E[g_i g_j\mid\mathcal I_H],
       &\text{if the whole-slot pair is permissible},\\
   0, &\text{otherwise}.
 \end{cases}
\]
Here permissibility means \(A_i=A_j\) and matching by \(\epsilon_i a_i+\epsilon_j a_j=0\) cancels the two signed pairings. Each permissible pair specifies a unique relation. Its contraction is the finite \(H^{[n]}\) average of the product by character orthogonality, and tends in every finite \(L^p\) to \(C_{ij}\).

Each such covariance is graph-invariant because on windows containing an edited edge the corresponding phases cancel term by term. It is star-invariant and fixed by permutations off the supports of the two translates. Let \(\mathcal D\) be generated by all these covariances and any additional countable collection of graph- and star-invariant variables each fixed by permutations off finite sets. We can include the permutation translates of these generators to make the factor permutation-stable. Bounded functions of finitely many generators are allowed as \(Z\) in the preceding calculation. Hence
\[
        \mathbb E\left[\prod_{i\in I}g_i\ \middle|\ \mathcal D\right]
           =\sum_{\mathcal P}\prod_{\{i,j\}\in\mathcal P} C_{ij},
 \tag{G.12}\label{eq:G.12}
\]
where \(\mathcal P\) runs over ordinary pairings of \(I\), with the sum zero for odd \(|I|\). In particular these are the conditional second moments for two slots. Passing to real and imaginary parts gives the centered Gaussian moment rule of Isserlis~\cite{Isserlis} with the actual conditional covariance matrix. Gaussian moment determinacy gives the joint conditional Gaussian law, simultaneously for the countably many finite lists.

\subsection{A primitive residual on an extension}\label{app:G.8}

We again use a maximization over extensions, as in the sated extension argument in Section~\ref{app:T.2}. This time we apply it to factors associated with orthogonal splittings.

Fix a profile \(g\) on \(A\le H\), and write \(A^\perp\) here for the complement in \(H\). For each nontrivial orthogonal splitting \(A=D\oplus E\), put
\[
 \mathcal F_{D,E}
    =\mathcal I_{E\oplus A^\perp}\vee\mathcal I_{D\oplus A^\perp},
 \qquad
 P_{D,E}=\mathbb E[\,\cdot\mid\mathcal F_{D,E}].
\]
The two factors in the join are relatively independent over \(\mathcal I_H\). Indeed averaging a product of a function from each over \(H^{[n]}\) separates into independent \(D^{[n]}\) and \(E^{[n]}\) averages, and passage to the limit gives the product of the conditional means. All these factors contain \(\mathcal I_H\) and are stable under all stars, flips and permutations.

Let \(\mathcal K_A\) be the closed linear span of the spaces \(L^2(\mathcal F_{D,E})\) over the finitely many splittings. Take an extension where the norm of the projection of \(g\) onto \(\mathcal K_A\) cannot increase on any further extension preserving the actions. Here and below the spaces in the definition are always formed in the current system. Such an extension exists by the following construction. At step \(j\) take an extension whose squared projection norm lies within \(2^{-j}\) of the supremum among extensions of the current system. In the inverse limit the squared norm is at least each earlier value, and every further extension of this limit obeys the same successive upper bounds. This proves the claim. The inverse limit can be formed using the joint law of countably many generating observables and their translates in all the stages, so a standard probability space suffices. Since the old subspaces pull back into the new ones, equality of the projection norms means equality of the projected vectors.

Consequently the residual \(r=g-P_{\mathcal K_A}g\) stays orthogonal to the corresponding space on every further extension. If there are no splittings take \(r=g\). Otherwise write \(P\) for the average of the \(P_{D,E}\). The vectors
\[
      r_j=(I-P)^j g
\]
tend in \(L^2\) to \(r\) by the spectral theorem, since \(P\) is a nonnegative selfadjoint contraction with kernel \(\mathcal K_A^\perp\). Each \(r_j\) is a profile. The projections commute with shifts, flips and permutations, and the bits lie in the factors, so \eqref{eq:G.1} passes through the projections. Conditions \eqref{eq:G.4} and \eqref{eq:G.6} pass by Section~\ref{app:G.3}. Also
\[
      \mathbb E[|r_j|^2\mid\mathcal I_H]
                \le\mathbb E[|g|^2\mid\mathcal I_H],
\]
because \(I-P\) is a contraction commuting with multiplication by bounded \(\mathcal I_H\)-measurable functions. By \eqref{eq:G.11} every finite moment of \(r_j\) is bounded uniformly in \(j\). Thus \(r_j\to r\) in every finite \(L^p\), and all profile assumptions hold for \(r\) too. The approximants
\[
          g-r_j=\sum_{l=0}^{j-1} P r_l
\]
are finite linear combinations of profiles \(P_{D,E}r_l\) lying in individual summand factors.

We claim \(r\) is primitive. Otherwise for some split the top singular value of its finite coefficient matrix \(c_n\) exceeds a fixed \(\epsilon>0\) with probability bounded below on a subsequence. For each \(n\) choose a top singular tensor \(u\otimes v\) with unit factors, with \(\langle c_n,u\otimes v\rangle=\sigma\) the nonnegative singular value. Choose \(u\) uniformly on the unit sphere of its left singular space and determine \(v\) by contraction. Set all three variables \(u,v,\sigma\) to zero below the cutoff.

This defines an extension for the actions on the first \(n\) sites. Each star shift on these sites and each internal graph flip acts on \(c_n\) by separate unitaries on its two factors. For the flips these are diagonal multipliers by \eqref{eq:G.1} and the orthogonality of \(D,E\). The permutations of these sites act by coordinate permutations. Transport \(u,v\) by those same two unitaries. The Haar choice is covariant. The operations satisfy the group laws, since the flip sign reverses on repetition, different flips commute, star modulations preserve the bits, and permutations relabel the operations. Complementary \(A^\perp\) shifts act trivially on the new variables.

Let \(U_n=\sum_a u(a)\), \(V_n=\sum_b v(b)\). The first is fixed by \(E\) shifts on these sites and the second by \(D\) shifts. The singular value is fixed by all the finite stars. Averaging over these stars gives by orthogonality
\[
           \mathbb E[\overline r\,\sigma U_n V_n]=\mathbb E\sigma^2 .
\]
There are uniform moment bounds of every finite order. Indeed on the cutoff the singular vector identity, Cauchy--Schwarz and Parseval yield
\[
 |U_n|\le\epsilon^{-1}\left(\sum_b\left|\sum_a c_n(a,b)\right|^2\right)^{1/2}
       =\epsilon^{-1}\left(\mathbb E_{t\in E^{[n]}}|T_t r|^2\right)^{1/2}.
\]
The corresponding estimate holds for \(V_n\), and \(\sigma\le\|c_n\|_2\).

Pass to a joint subsequential limit of these three scalar variables and their translates, together with the original system. In detail, the group generated by the flips, stars and finite permutations is an increasing union of the abstract finite groups on the first \(n\) sites. Record the coordinates indexed by these finite groups, filling unrepresented coordinates with zero. Include a countable family of generating observables of the original system and their translates. The laws are tight on the countable product by the moment bounds and the fixed original marginals.
Include \(r\) itself among these observables. In a subsequential distributional limit every finite group acts by coordinate shifts preserving the joint law. These actions agree on overlaps and project to the original ones. The displayed correlation passes to the limit by uniform integrability. The limiting product of the three variables is in \(L^2(\mathcal F_{D,E})\) by the invariances just proved, but has strictly positive correlation with \(r\). This contradicts the defining property of the extension, and proves primitiveness.

\subsection{Splitting the remaining profiles}\label{app:G.9}

For \(h=P_{D,E}r_l\) as above, disintegrate the two factors of the join over the base \(z\) in \(\mathcal I_H\). By relative independence, \(h\) is a Hilbert--Schmidt kernel \(h_z(a,b)\) on the product of the two conditional probability spaces. The first carries the \(D\) shifts and the second carries the \(E\) shifts. There is a measurable singular value decomposition
\[
        h_z(a,b)=\sum_j \sigma_j(z) u_j(z,a)v_j(z,b)
\]
in the conditional \(L^2\) spaces, with positive singular values in decreasing order with multiplicity and conditional orthonormal vectors on either side. To obtain measurable choices, start with countable dense simple functions from generating algebras on the two factors and apply Gram--Schmidt to their measurable conditional inner products. In these bases the compact matrix has measurable entries and its norm is a supremum over countably many unit test vectors. The top singular subspace projection, when the norm is positive, is obtained by iterating powers of the normalized positive square matrix. Choose a measurable orthonormal basis in that subspace, remove it and continue. The right vectors are determined by contraction against the left ones. At indices with no positive singular value take the variables to be zero.

A flip \(F_e\) sends the base \(z\) to another base \(z'\) and identifies the two conditional spaces with those over \(z'\) by its induced maps on the factors. Under these identifications \(h_{z'}\) equals \(h_z\) acted on by the separate unitary multipliers from \eqref{eq:G.1} on \(D,E\), with sign \(1-2X_e(z)\). This uses the orthogonality of the splitting and the fact that the bit is in the base. A finite permutation simply gives the corresponding relabeling of the conditional spaces. Thus the singular values are graph- and permutation-invariant, and the positive singular spaces are transported by the indicated unitaries followed by the factor identifications.

To give individual singular vectors the requisite covariance, adjoin over \(z\) independent Haar orthonormal frames in the finite-dimensional positive left singular eigenspaces. Conditional on \(z\) take these frames independently of the original sample. Determine the right frames by contraction.

Here are explicit transport maps. For a flip or a permutation \(\gamma\), let \(R^D_{\gamma,z}\) denote pullback from the first conditional space over \(\gamma z\) to the first space over \(z\), and use the superscript \(E\) for the second. Let \(U^D_{\gamma,z}\) be the Fourier multiplier on the first space for a flip, with sign at \(z\), and the identity for a permutation. Use \(U^E_{\gamma,z}\) analogously. We have
\[
 (R^D_{\gamma,z}\otimes R^E_{\gamma,z}) h_{\gamma z}
      =(U^D_{\gamma,z}\otimes U^E_{\gamma,z})h_z .
\]
Send each left frame vector to \((R^D_{\gamma,z})^{-1} U^D_{\gamma,z}u_j\). Its right vector is then transported by the corresponding map on the second space. These unitaries preserve the conditional Haar laws. For a flip the pullback intertwines the star projections at the two bases, so applying the flip twice cancels the two multipliers by the reversed sign. Distinct flips commute since they leave each other's signs unchanged and their multipliers commute. Permutations relabel the projections and the signs. The star shifts act within the old fibers and fix the frames, commuting with the extended flips. This verifies the action relations.

Evaluation of the chosen frames at the original arguments \(a,b\) gives well-defined random variables up to null sets by conditional independence of the frames and sample given \(z\). For example one may take conditional \(L^2\) limits of the finite expansions in the measurable bases above. The relations hold simultaneously because the transformations are countable. In particular each resulting \(u_j,v_j\) is invariant under finite permutations and obeys the edit identity for \(D,E\), respectively.

For fixed \(j\) restrict both variables to the cutoff \(\epsilon\le \sigma_j\le \epsilon^{-1}\), setting them to zero elsewhere. The cutoff is invariant under all actions. These variables have all finite moments since
\[
           |u_j(z,a)|^2\le \epsilon^{-2}\int |h_z(a,b)|^2\,db
\]
and likewise on the other side. Here we suppress the frame variable and use \(db\) for the conditional law of \(b\).
The same bound holds after applying any finite linear combination of \(D\) shifts to both \(u_j\) and \(h\), since the formula follows by contracting against \(v_j\). Taking the maximum over Fourier labels on each cyclic subgroup of \(D\) and integrating proves \eqref{eq:G.6} for \(u_j\).

For nonzero nondegenerate \(Q\le D\), apply the vector-valued version of this contraction inequality to all the \(D^{[n]}\) coefficients at once. The reduced matrix on \(Q^n\) for \(u_j\) is bounded in positive semidefinite order by \(\epsilon^{-2}\) times the \(b\)-average of the reduced matrix using the \(D^{[n]}\) coefficients of \(h\). Indeed the outer product inequality follows by testing against an arbitrary vector and applying Cauchy--Schwarz in \(b\), and the partial trace preserves it. This latter averaged matrix equals the \(b\)-average obtained using the full \(A^{[n]}\) coefficients of \(h\). This is entrywise Parseval in the \(E^{[n]}\) shifts, which preserve the conditional \(b\) law, since their frequency coordinate is traced out. By monotonicity and convexity,
\[
    \mathbb E U_Q(c^{u_j}_{[n]})\le
       \epsilon^{-8}\mathbb E U_Q(c^{h}_{[n]})\longrightarrow 0 .
\]
The same proof applies to \(v_j\). Thus the cutoff children are profiles. Conditional orthonormality and integrability of \(\sum_j\sigma_j^2\) show that \(h\) is the \(L^2\) limit of finite sums of products of these smaller profiles with bounded star-, graph- and permutation-invariant coefficients.

Apply Sections~\ref{app:G.8} and~\ref{app:G.9} first to \(Y\) and then to every smaller profile produced, using countably many cutoffs tending to zero. The depth is finite because each split strictly reduces the group orders. The countably many constructions can be performed by successive extensions and inverse limits, for instance one depth at a time. The previously proved properties of old variables are unchanged, since they depend only on their joint laws with translates.

Write \((G_i)\) for the countable family of primitive residuals and include the invariant coefficients in \(\mathcal D\) of Section~\ref{app:G.7}. Since an \(L^2\) limit of measurable functions is measurable up to null sets, \(Y\) is measurable in \(\mathcal D\) and the \(G_i\). By \eqref{eq:G.12} the \(G_i\) and their star translates are jointly centered Gaussian given \(\mathcal D\).

\subsection{Inheritance of iid mixtures}\label{app:G.10}

We verify that the conditional star spectral measure of each profile produced still has the form \eqref{eq:G.2}, with mixing types projected from the original ones. When an old variable is pulled to a larger system, its conditional measures pull back unchanged by reverse martingale convergence over the same finite shift orbits.

For \(r_j,r\) and \(P_{D,E}r_l\) in Section~\ref{app:G.8} the conditional spectral measures are dominated by that of their parent. Indeed the operators commute with the finite star projections and are contractive conditionally over \(\mathcal I_H\). For the cutoff \(u_j\) in Section~\ref{app:G.9}, using the conditional Cauchy--Schwarz inequality for each finite \(D\) label and integrating over \(a\) gives domination by \(\epsilon^{-2}\) times the projected parent measure. On the extension with frames this remains true conditionally on the base and the frames, which give its invariant factor for the full star action. In detail, denote the old sample by \(x\) and all the frames by \(\xi\). Star averages of a bounded product \(f(x)b(z,\xi)\) tend in \(L^2\) to \(\mathbb E[f\mid z]b(z,\xi)\), since the shifts fix \(z,\xi\). This is its conditional expectation given \(z,\xi\) by conditional independence, and such products have dense linear span. Thus the invariant factor is exactly \(\sigma(z,\xi)\) up to null sets. The analogous domination holds for \(v_j\).

We record why such domination suffices even when the invariant factor has a nontrivial permutation action. Suppose a random finite measure \(\mu_z\) on sequences is permutation-equivariant and dominated by a constant times \(\nu_z=\int p^{\mathbb N}\,d\sigma_z(p)\), with \(\sigma_z\) permutation-invariant and of integrable mass. The original \(\sigma_z\) is invariant by taking the image of \(\nu_z\) under the empirical-law map. All the conditional spectral measures are equivariant by permutation invariance of the variables.

The bounded density \(f(z,\lambda)=d\mu_z/d\nu_z(\lambda)\) is invariant under simultaneous permutations of \(z,\lambda\) on the finite measure space
\[
             d\mathbb P(z)\,d\sigma_z(p)\,dp^{\mathbb N}(\lambda).
\]
It depends only on \(z,p\) almost everywhere. To see this, approximate \(f\) in \(L^2\) by sums of bounded products \(a(z,p)b(\lambda)\) with \(b\) depending on finitely many sites. Subtract conditional expectation given \(z,p\) and average translates using many disjoint placements of all the sites in the approximation. The centered target remains unchanged. The average of the centered approximants tends to zero in \(L^2\) by independence of the disjoint samples conditional on \(z,p\) and boundedness of the translated coefficients \(a\). Let the approximation error shrink. This proves the assertion. Hence \(\mu_z\) is an iid mixture with a reweighted permutation-invariant mixing measure. The argument applies to complex measures dominated in variation as well.

The projected probabilities all give positive mass to zero and have generating support, since the projections are surjective homomorphisms. We have not needed a refinement condition for those probabilities after splitting. The hereditary condition used for that purpose was \eqref{eq:G.4}.

\subsection{Conditional Gaussian spectral coordinates}\label{app:G.11}

We describe the conditional Gaussian spaces explicitly so that the covariance change in the next section can be checked fiber by fiber. For background on Gaussian Hilbert spaces see Janson~\cite{Janson}.

Fix a finite list of the \(G_i\). Group them by their nondegenerate subgroup \(A\le H\). By \eqref{eq:G.12} the processes of star translates in different groups are conditionally independent given \(\mathcal D\). If \(2B|_{A\times A}=0\), use the real and imaginary parts as separate real Gaussian processes, since all corresponding star and edit phases are real. Otherwise all unconjugated covariances in this group vanish by the signed matching rule of Section~\ref{app:G.7}. Thus the processes in this case are jointly proper complex Gaussian, meaning that the moments of two unbarred centered coordinates are zero.

For one such group let \((\mu_{ij})\) be the conditional matrix spectral measure on \(A^{\mathbb N}\), so that
\[
 \mathbb E[T_hG_i\,\overline{T_kG_j}\mid\mathcal D]
         =\int e(B(\lambda,h-k))\,d\mu_{ij}(\lambda).
 \tag{G.13}\label{eq:G.13}
\]
In the real case the \(G_i\) in this formula are the separated real coordinates. In each case these covariances are the ones computed over \(\mathcal I_H\) by \eqref{eq:G.12}, since the matched conjugated pairs are permissible. The measures can thus be formed by conditional spectral projection on finite cylinders, giving a positive semidefinite matrix measure. The entries are \(\mathcal D\)-measurable by finite Fourier inversion, and are graph- and star-invariant and permutation-equivariant. Each off-diagonal variation is bounded by half the sum of its diagonal measures by positivity. Consequently the same argument as in Section~\ref{app:G.10} shows that the mixed entries are iid mixtures, also after taking real and imaginary parts in the real case.

Conditional on \(\mathcal D\), let \(\tau\) be the empirical-law image of the trace measure of the list. For a positive semidefinite matrix \(M(p)\) of trace one \(\tau\)-almost everywhere we have
\[
    \mu_{ij}(E)=\int M_{ij}(p)\,p^{\mathbb N}(E)\,d\tau(p).
 \tag{G.14}\label{eq:G.14}
\]
Indeed take the densities of the empirical-law images against \(\tau\) and use the mixture statement. In particular \(p\) is almost surely the empirical law of \(\lambda\) under this description. Zero trace gives no contribution.

For this conditional law use the Hilbert space \(\mathcal H\) of vector functions \(b(p,\lambda)\) with the inner product
\[
 \langle c,b\rangle
   = \int\sum_{i,j} b_i(p,\lambda)\overline{c_j(p,\lambda)}
                    M_{ij}(p)\,dp^{\mathbb N}(\lambda)\,d\tau(p),
\]
quotienting out null vectors and completing.
Equation \eqref{eq:G.13} realizes on the same probability space an isometric centered Gaussian family \(\mathcal G(b)\), linear over the reals or complex numbers as appropriate. In this convention \(\mathbb E[\mathcal G(b)\overline{\mathcal G(c)}\mid\mathcal D]=\langle c,b\rangle\). The constant coordinate vector \(b_i\) gives \(G_i\), and multiplying it by a character \(e(B(\lambda,h))\) gives \(T_hG_i\). These vectors span the label cylinders and hence are dense, since \(p\) is measurable in \(\lambda\). All uses of \(\mathcal D\)-dependent coordinates can be made measurable by conditional \(L^2\) approximation using the countable family of cylinders. More explicitly, one may apply Gram--Schmidt in their fixed order with \(\mathcal D\)-measurable inner products and take limits of the resulting finite expansions, localizing first to bounded conditional norms.

For a window \(W\) of \(m\) sites and a change from the observed assignment \(X\) to \(X'\) there, put
\[
      \phi_{X'-X}(\lambda)
      =e\left(\sum_{\{i,j\}\subset W}(X'_{ij}-X_{ij})B(\lambda_i,\lambda_j)\right).
\]
The change of \(\mathcal G(b)\) is precisely to \(\mathcal G(\phi_{X'-X} b)\), interpreted on each event specifying the initial assignment. This holds first on the generating star translates by \eqref{eq:G.1}, and then by approximation. The coefficients from \(\mathcal D\) are graph-invariant, and each fixed finite force map is nonsingular with bounded density, justifying the passage to the limit.

Retain only the spectral part \(p(0)\ge\delta\) for some \(\delta>0\), by restricting the functions to this event. It is orthogonal to the omitted part, and thus conditionally independent of it. Write \(\mathcal H\) from now on for the retained space. The omitted component of every \(G_i\) tends to zero in \(L^2\) as \(\delta\downarrow0\) by \eqref{eq:G.14}, integrability and \(p(0)>0\) almost everywhere. On the retained space use the same notation \(b_i\) for a constant coordinate vector.

\subsection{An invariant change of Gaussian covariance}\label{app:G.12}

We construct a weight for each \(W\), working first conditionally on \(\mathcal D\) within one group of the finite list. Let \(V\) be the isometric inclusion in \(\mathcal H\) of the space of functions \(b(p)\) independent of \(\lambda\) at fixed \(p\). Its adjoint is conditional iid averaging in \(\lambda\). Let \(P\) be the finite-rank orthogonal projection onto the span of the vectors
\[
                 b_i\,1_{\{\lambda_W=a\}},\qquad a\in A^W ,
\]
with no additional \(p\)-dependent factors. This space is invariant under every multiplication by \(\phi_{X'-X}\) and its inverse, so \(P\) commutes with these unitaries. Put
\[
 \mathcal M_W=\{\lambda_W=0\},\qquad
 Jb=\frac{1_{\mathcal M_W}\,b(p)}{p(0)^m},\qquad
 R=V^*PV .
\]
The map \(J\) from the same domain as \(V\) into \(\mathcal H\) is bounded since \(p(0)\ge\delta\). We have \(V^*J=I\). Every phase multiplication above is the identity on the range of \(J\).

For \(0<\epsilon<1\) define
\[
                T=I-(1-\epsilon)P+(1-\epsilon)JRJ^* .
 \tag{G.15}\label{eq:G.15}
\]
Here \(T\) denotes only this covariance operator. We have \(T\ge\epsilon I\), \(T-I\) has finite rank, and \(T\) commutes with all the phase multiplications. The compensation term gives the exact identity
\[
                         V^* T V= I .
 \tag{G.16}\label{eq:G.16}
\]

Change the conditional Gaussian covariance to \(T\), leaving the omitted part unchanged. This change is absolutely continuous. Diagonalize on the finite-dimensional range of \(T-I\). For every nontrivial eigenvalue \(t>0\) and corresponding orthonormal eigenvector \(u\) the density factor is
\[
  \begin{cases}
    t^{-1/2}\exp\!\left(\tfrac12(1-t^{-1})\mathcal G(u)^2\right)
       &\text{in the real case},\\[3pt]
    t^{-1}\exp\!\left((1-t^{-1})|\mathcal G(u)|^2\right)
       &\text{in the proper complex case}.
  \end{cases}
\]
These are the ordinary centered Gaussian density ratios for variance \(t\) against variance one. Orthogonal coordinates are independent in these two cases. The product of the factors is independent of the chosen orthonormal bases and measurable by the finite-rank construction. Take the product over all groups of the finite list and denote it by \(Z_W\). It is invariant under every flip inside \(W\), since the corresponding phase multiplication preserves each eigenspace of \(T\). By \eqref{eq:G.16},
\[
       \mathbb E[Z_W\mid\mathcal B]=1,
       \qquad \mathcal B=\sigma\big(\mathcal D,\ \mathcal G(Vb)
                              \text{ in all the retained groups}\big).
 \tag{G.17}\label{eq:G.17}
\]
One may take countably many dense test functions \(b\) of \(p\).

For a retained coordinate vector \(b_i\), the vector
\[
                        d=(\phi_{X'-X}-1)b_i
\]
belongs to \(\operatorname{ran}P\) and vanishes on \(\mathcal M_W\). Therefore \(J^* d=0\), \(Td=\epsilon d\). For each deterministic pair of assignments,
\[
          \mathbb E[Z_W|\mathcal G(d)|^2\mid\mathcal D]
                  =\epsilon\|d\|^2\le4\epsilon\|b_i\|^2 .
\]
Summing this bound over the finitely many possible initial assignments at fixed \(m\) controls the error in replacing the observed profile by the one with all internal bits forced to zero. In particular, writing a bracket \([0_W]\) for this forcing and \(G_{i,\delta}=\mathcal G(b_i)\) for the retained coordinate, we have
\[
  \mathbb E\left[Z_W |G_{i,\delta}-G_{i,\delta}[0_W]|^2\right]
       \le 4\cdot 2^{\binom m2}\epsilon\,\mathbb E|G_i|^2 .
 \tag{G.18}\label{eq:G.18}
\]
This step requires no independence of the observed bits from the Gaussian variables.

\subsection{Balancing disjoint windows and concluding the proof}\label{app:G.13}

For disjoint windows \(W\) the weights \(Z_W\) are conditionally independent over \(\mathcal B\). In fact the range of \(T-I\) consists of functions of \(p,\lambda_W\). After projecting off \(\operatorname{ran}V\), the spaces of such functions for disjoint windows are mutually orthogonal by the conditional independence of the coordinates of \(\lambda\) given \(p\) in \eqref{eq:G.14}. Conditional Gaussianity therefore gives the claimed independence. For fixed \(m,\delta,\epsilon\), these weights on equal-sized windows are also conditionally identically distributed, since relabeling the sites identifies the constructions and fixes \(\operatorname{ran}V\) pointwise.

They need not have finite second moments, so truncate at \(K>0\). For any disjoint \(m\)-sets \(W_i\), put
\[
    A_l=\frac1l\sum_{i=1}^l (Z_{W_i}\wedge K),\qquad
    a_K=\mathbb E[Z_{W_1}\wedge K\mid\mathcal B].
\]
The conditional variance bound gives \(A_l\to a_K\) in \(L^2\) as \(l\to\infty\). By \eqref{eq:G.17}, \(a_K\le1\) and \(a_K\uparrow1\) as \(K\to\infty\), also in \(L^2\).
In particular for every fixed integrable \(U\ge0\),
\[
                  \lim_{l\to\infty}\mathbb E[UA_l]
                       =\mathbb E[Ua_K]\le\mathbb E U .
 \tag{G.19}\label{eq:G.19}
\]
For this limit truncate \(U\) first, using the uniform bound \(A_l\le K\) with \(K\) fixed.

Fix an arbitrarily small tolerance. By the measurability established in Section~\ref{app:G.9}, \(Y\) can be approximated in \(L^2\) to that tolerance by a bounded function of \(\mathcal D\) and finitely many unshifted \(G_i\), uniformly Lipschitz in the latter variables. Indeed finite sums of products of bounded \(\mathcal D\)-measurable functions with bounded Lipschitz cylinder functions are dense by the monotone class theorem and bounded approximation on finite-dimensional Euclidean spaces. Choose that finite list and then \(\delta\) sufficiently small that the approximation remains valid, up to twice the tolerance, with \(G_i\) replaced by \(G_{i,\delta}\). Call the resulting variable \(L\), and put \(U_m(\omega,W)=L[0_W](\omega)\). This probe is invariant under every flip inside \(W\). The \(\mathcal D\) coefficients do not change upon forcing. Thus \eqref{eq:G.18} and the Lipschitz bound make
\[
                 \mathbb E[Z_W |L-U_m(\cdot,W)|^2]
\]
arbitrarily small, uniformly over \(m\)-sets \(W\), by choosing \(\epsilon\) small at the fixed \(m\).

Next take \(K\) large, then \(l\) large, so that \(\|A_l-1\|_2\) is arbitrarily small. At the same time use \eqref{eq:G.19} with \(U=|Y-L|^2\). The squared approximation error under the finite measure with weights \(l^{-1}(Z_{W_i}\wedge K)\) is bounded by
\[
        2\mathbb E[A_l|Y-L|^2]
           +\frac{2}{l}\sum_{i=1}^l
             \mathbb E[Z_{W_i}|L-U_m(\cdot,W_i)|^2].
\]
Both terms can be made arbitrarily small. The weights remain invariant under every flip in their own windows and have total mass \(\mathbb E A_l\) arbitrarily close to one. Normalize them to total mass one and let the tolerances tend to zero with \(m\). This gives \eqref{eq:G.3} and proves the Gaussian restriction lemma.
\clearpage
\phantomsection
\end{document}